\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}

\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1.09in,top=1.12in,bottom=1.07in,headheight=14pt]{geometry}
\usepackage{placeins}
\definecolor{sea}{HTML}{134B5E}
\definecolor{copper}{HTML}{913F21}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mathsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mathopsizes#1#2{\pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mathsizes{parenleft}{0028}\mathsizes{parenright}{0029}
\mathsizes{bracketleft}{005B}\mathsizes{bracketright}{005D}
\mathsizes{braceleft}{007B}\mathsizes{braceright}{007D}
\mathsizes{angbracketleft}{27E8}\mathsizes{angbracketright}{27E9}
\mathsizes{floorleft}{230A}\mathsizes{floorright}{230B}
\mathsizes{ceilingleft}{2308}\mathsizes{ceilingright}{2309}
\mathsizes{radical}{221A}\mathsizes{slash}{002F}
\mathopsizes{integral}{222B}\mathopsizes{summation}{2211}
\mathopsizes{product}{220F}\mathopsizes{union}{22C3}
\mathopsizes{logicaland}{22C0}\mathopsizes{circlemultiply}{2A02}
\pdfglyphtounicode{vextendsingle}{007C}\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{tildewide}{007E}\pdfglyphtounicode{tildewider}{007E}
\endgroup
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\makeatletter
\def\section{\@startsection{section}{1}\z@
  {1.25\linespacing\@plus.4\linespacing}{.52\linespacing}%
  {\normalfont\large\bfseries\color{sea}\raggedright}}
\def\subsection{\@startsection{subsection}{2}\z@
  {.85\linespacing\@plus.25\linespacing}{.26\linespacing}%
  {\normalfont\bfseries\raggedright}}
\def\subsubsection{\@startsection{subsubsection}{3}\z@
  {.54\linespacing\@plus.3\linespacing}{-.5em}%
  {\normalfont\itshape}}
\makeatother
\newcommand{\entryline}[2]{\noindent
  \makebox[1.85em][l]{\color{copper}\textsf{\textbf{\ref*{#1}}}}%
  \hyperref[#1]{#2}\nobreak\hspace{.55em}{\color{sea!42}\dotfill}\hspace{.55em}\pageref{#1}\par}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\renewcommand{\Pr}{\mathbb P}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\PP}{\mathbb P}

\newcommand{\tv}{d_{\mathrm{TV}}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\cT}{\mathcal T}

\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}

\definecolor{jade}{RGB}{0,105,111}
\definecolor{brick}{RGB}{177,63,26}
\definecolor{ink}{RGB}{39,59,86}
\newcommand{\rank}{\mathcal R}
\newcommand{\I}{\mathcal I}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Fr}{\mathrm F}
\newcommand{\cD}{\mathcal D}
\newcommand{\cO}{\mathcal O}

\newcommand{\Normal}{\mathcal N}

\newcommand{\cF}{\mathcal F}

\hypersetup{pdftitle={Permanent cuts in Luce permutations and the information in two split trees},pdfauthor={Adam Guetz}}
\title[Permanent cuts and shared clocks]{Permanent cuts in Luce permutations\\and the information in two split trees}
\author{Adam Guetz}
\thanks{Learned Response Labs.}
\date{December 19, 2026}
\begin{document}

\begin{abstract}
Two observers record how a line breaks into intervals. One watches
the line itself. The other folds it in half and waits for a cut
and its mirror to open together. How much evidence of a common
source survives if the observers lose the times, the order of
splits on disjoint branches or the precise positions of cuts?
For Luce rankings driven by fixed exponential clocks we find
a sharp uniform scale of $\sqrt{n/\log n}$ gaps for detecting
dependence in the two rankings. At this scale a weighted overlap
of the grids determines the testing distance. Under the joint likelihood
comparison, two unranked trees on aligned equal grids retain
$46.22\%$ of the score variance available from the rankings.
We also determine when independent exponential races describe
the split times themselves, a question with a much earlier transition.
\end{abstract}
\maketitle

Four probes leave three gaps, numbered from left to right.
Suppose the middle gap opens first. The two remaining gaps
can open in either order. A clock distinguishes the histories.
So does a list of ranks. A tree keeps only the first split
in each interval, so the two histories give the same tree.

\begin{figure}[h]
\centering
\begin{tikzpicture}[x=.93cm,y=.87cm,font=\small]
\foreach \x/\first/\last in {0/1/3,5.1/3/1}{
  \begin{scope}[xshift=\x cm]
    \node[anchor=west,sea,font=\sffamily\bfseries\small] at (-.16,2.83)
      {Order $2,\first,\last$};
    \foreach \u/\t in {1.95/2,1.1/\first,.25/\last}{
      \draw[ink!42,thick] (0,\u)--(3.6,\u);
      \foreach \i in {0,1,2,3}
        \fill[sea] ({1.2*\i},\u) circle (2.3pt);
      \draw[white,line width=5pt] ({1.2*\t-.6},\u-.21)--++(0,.42);
      \draw[copper,very thick] ({1.2*\t-.6},\u-.21)--++(0,.42);}
  \end{scope}}
\begin{scope}[shift={(10.23,0)}]
\node[anchor=west,sea,font=\sffamily\bfseries\small] at (-.18,2.83) {One tree};
\draw[sea,thick] (.48,1.15)--(1.65,2.04)--(2.82,1.15);
\foreach \i/\j in {0/.48,1.02/.48,2.28/2.82,3.3/2.82}{
  \draw[sea] (\i,.19)--(\j,1.15);
  \fill[sea] (\i,.19) circle(2.3pt);}
\foreach \x/\y/\lab in {.48/1.15/1,1.65/2.04/2,2.82/1.15/3}
  \node[circle,draw=copper,fill=white,copper,inner sep=1.6pt] at (\x,\y){$\lab$};
\end{scope}
\end{tikzpicture}
\caption{Read down the first two panels. Each bar marks the newly
opened gap. With four equally spaced probes in the limiting race,
each order has probability $1/6$. The balanced tree has probability
$1/3$, twice that of any other tree.}\label{fig:twoorders}
\end{figure}

The loss matters even when each observer has an excellent model
of the record in hand. Two rankings can each look uniform yet
reveal a common set of draws when compared. An early split on
the fold tells us where to look for an early split on the line.
The trees retain a test of this prediction because both observers
can still ask which gap opened first on any consecutive interval.
\clearpage

\section*{Two questions about the same data}\label{guide}
\noindent\textbf{Do the observations fit a race model?}\enspace
Place probes before collecting data. The first cut between consecutive
probes separates them. In elapsed time, a gap of width $g$ behaves
in the limit like an exponential clock of rate $g$.
This gives an ideal model even for the joint observations when
there are few probes. At higher resolution the times depart
from that model first.

\medskip
\noindent\textbf{Did the observers see the same draws?}\enspace
Now hold fixed the law of each entire record. Compare a shared
sample with one in which the two observers use independent samples.
The marginal errors of the race model play no part in this definition.
For aligned grids at the ranking transition even the full time lists
give the same limiting advantage for this question as the two rankings
(Theorem~\ref{mesh:profile}).

\begin{center}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lccp{6.05cm}@{}}
\toprule
Record & Line & Fold & What the observer can compare\\
\midrule
Times & $A$ & $C$ & First separation times within a list.\\
Ranking & $R$ & $S$ & Order of those separations.\\
Tree & $T$ & $U$ & First separation on each subinterval.\\
\bottomrule
\end{tabular}
\end{center}

These names refer to the records. Operators $\rank,\cT$ take a
list to its ranking or its tree. The tree keeps spatial order.
Comparing the lists never requires a common chronology.
On two equal aligned grids the score variance on trees is about
$46.22\%$ of that on rankings. Moving one grid by half a step
cuts the rank variance in half. The trees now retain $36.51\%$
of that smaller amount, about $18.25\%$ of the original. See
Theorem~\ref{projection:main} and Section~\ref{projection:designs}
for the likelihood hypothesis and geometry.

\medskip
\noindent\textbf{Reading route.}\enspace
For the dependence question, go from the cut rule in
Section~\ref{sec-1} to the aligned example in
Section~\ref{mesh:alignedlaw} and the four observations in
Section~\ref{projection:intro}. The appendices give the estimates
used in Sections~\ref{sec-2}--\ref{sec-5}.
For a finite test on adjacent groups of two layers see
\cite[Theorem~1.1]{prediction}. That test works at fixed width
and needs no limiting approximation.

\par\medskip
\begingroup\small
\noindent{\color{sea!55}\rule{\linewidth}{0.5pt}}\par\smallskip
\entryline{sec-1}{Permanent cuts and interval trees}
\entryline{sec-2}{Poisson windows and a race on the gaps}
\entryline{sec-3}{What can be learned from branch lengths?}
\entryline{sec-4}{Dependence between the two orders}
\entryline{sec-5}{From an aligned grid to arbitrary overlap}
\entryline{sec-6}{The likelihood on two unranked trees}
\entryline{sec-7}{Alignment, resolution and the cost of a test}
\entryline{sec-8}{Conditioning on a partial tree}
\entryline{sec-end}{Which comparisons matter?}
\smallskip\noindent{\color{sea!55}\rule{\linewidth}{0.5pt}}\par\endgroup
\clearpage

\section{Permanent cuts and interval trees}\label{sec-1}

\subsection{What a cut remembers}\label{mesh-s1}
Let $E_1,\ldots,E_n$ be independent unit exponentials and
$y_i=\log E_i$. Rank the scores
\[
                 y_i+i d,\qquad 1\le i\le n,
\]
from smallest to largest, breaking ties in increasing label order.
This is the exponential race for weights $e^{-id}$, with $i$ an
integer index. Write $\sigma_d(i)$ for the rank. For $d\ge0$
the dimensionless temperature parameter in \cite{Comp} is $\beta=nd$.
Here we also run $d$ through the negative half-line.

A gap $j$ is \emph{clean} if $\sigma_d([j])=[j]$. This happens
exactly for $d\ge b_j$, where
\begin{equation}\label{mesh:birth}
 b_j=\max_{i\le j<k}\frac{y_i-y_k}{k-i}.
\end{equation}
Every cross comparison has become permanent. Consequently the
intervals between clean cuts refine, and every cycle lies within
one interval. The cycles themselves can merge. For $y=(4,2,1/2)$
the finishing order changes from $321$ at zero to $231$ at $1.6$,
joining two cycles.

For observations beginning at zero define
\[
 B_j=\max(0,b_j)\quad(1\le j<n),\qquad
 D_j=\max(B_j,B_{n-j})\quad(1\le j<n/2).
\]
The fold pairs the two sites before taking a minimum over a
probe gap. If two layers have openings $(1,6)$ on one arm and
$(5,2)$ on the other, their paired times are $5,6$. The first
folded split is at $5$, even though each arm has seen a split by
time $2$. This order of operations is what couples the two records.

The map of signed times loses only a common translation of the
log clocks (Theorem~\ref{mesh:coordinates}). Starting at zero
can hide some of this information. Using only the first separation
in each gap hides its precise location as well. At fixed resolution
these first separations approach independent exponential waits
in the elapsed coordinates of Section~\ref{mesh:windows}.
Theorem~\ref{mesh:probe} gives the probabilities in
Figure~\ref{fig:twoorders}.

Theorem~\ref{mesh:growing} couples the entire list of separation times,
through the last split. Theorem~\ref{mesh:threshold} gives a sharp timing criterion
under a minimum spacing assumption. For example, with
$\lfloor(\log n)^3\rfloor$ equally spaced gaps in each system
the ordinary times are asymptotically distinguishable from the
exponential prediction with vanishing error, the reflected times
still agree in total variation, and both rankings still follow
the predicted races asymptotically.

Which parts of this discrepancy can an observer actually see?
Sections~\ref{mesh:directions}--\ref{mesh:alignment} compare four kinds of
data. Write $L=\log n$. The table gives the scales below which
the approximation holds in total variation for deterministic
interior probes with successive spacings at least $c/m_s$
for a fixed $c>0$ and $m_s$ gaps in list $s$. Each row compares
with independent races at the nominal spacings.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lcc@{}}
\hline
Observation & Ordinary & Reflected\\
\hline
All split times & $L^2$ & $L^4$\\
Tree with proper lengths & $L^2$ & $L^4$\\
Tree with its own unit forgotten & $L^4$ & $L^6$\\
Two within-list rankings together & \multicolumn{2}{c}{$\sqrt{n/L}$}\\
\hline
\end{tabular}
\end{center}
In the first three rows we give the limiting distance through
the transition, including unequal gap widths. The last row
is a worst-case threshold. Its obstruction uses two aligned
lists on the same sample. It concerns what is visible from
the pair of rankings without comparing their times.

Removing the origin of time leaves the first two thresholds
unchanged. Removing a \emph{separate} unit from each list gives
the third row. With a common unknown unit the ratio between
the scales of the two trees remains visible. Agreement then also
requires $\min(m_1,m_2)=o(L^2)$ (Theorem~\ref{mesh:scale}).
Section~\ref{mesh:overlap} measures how the placement of the
probes affects the last row.

\subsubsection*{Context and scope}
Pitman and Tang \cite{PT} study regeneration for random permutations.
The fixed-temperature calculation in \cite[Theorem 6.1]{Comp}
gives spatial Poisson cuts at a single point in either fragmentation
window. We include the estimates needed to mark their first times
and compare both windows on one noise field. This is a statement
about cuts. It does not identify a path of cycle partitions or
prove uniform agreement with the full positroid component process.

The limiting rule for splitting intervals is the one-dimensional
Mondrian process of Roy and Teh \cite[Section 3.1]{RT}. We study
how two copies arise from the same Luce draws after different
changes of time, and how many gap clocks can be coupled at once.

The tree interpretation uses the internal-edge orthants of
Billera, Holmes and Vogtmann \cite{BHV}. The relation of trees to
tropical geometry and of the positive rank-two fan to the
associahedron is classical \cite{SS,SW}. Our finite map starts
from cross-comparison times. The random priorities of a treap
\cite{SA}, exponential ranking \cite{Pl}, and the comb construction
of ultrametrics \cite{LU} supply familiar descriptions of the
limit. We distinguish the resulting growth bridge from Brownian
bridges in tree space \cite{WN}. The question for these constructions
is which law the original clocks induce on them.

\subsection{Finite coordinates}\label{mesh-s2}\label{mesh:finite}
Put $x_j=y_j-y_{j+1}$. Thus $b_j$ is the largest average of
a consecutive string of $x$ containing $j$.

\begin{theorem}\label{mesh:coordinates}
For $n\ge2$ the map $x\mapsto b$ is a piecewise linear
homeomorphism of $\R^{n-1}$. On an open chamber with unique
witnesses $(i_j,k_j)$ in \eqref{mesh:birth} and distinct times,
\[
 \left|\det\frac{\partial x}{\partial b}\right|
       =\prod_{j=1}^{n-1}(k_j-i_j).
\]
Every strict order of positive cut times has positive probability.
\end{theorem}
\begin{proof}
On any interval choose a gap $j$ of minimum prescribed time $t$.
Recursively reconstruct the two halves up to translation,
starting with singletons. Translate the right half uniquely so that
\[
 \max_{i\text{ on left}}(y_i+it)
     =\min_{k\text{ on right}}(y_k+kt).
\]
The largest cross slope is now $t$. All extra comparisons
contributed to any internal gap have slope at most $t$.
This constructs a preimage.

Conversely a solution must satisfy this equality. For an internal
gap with prescribed time greater than $t$, its maximum must be
attained internally. For an internal gap tied at $t$, suppose its
internal maximum were smaller. In the left half this would put
the entire prefix up to that gap strictly below the left maximum
at $t$, so no comparison with the right half could witness the
tie. In the right half the suffix would lie strictly above the
right minimum, giving the same contradiction. Thus both halves
must solve their own problems. Induction gives uniqueness,
including ties. The finitely many choices of minima and extrema
give linear formulas on closed polyhedral cones that agree on
overlaps. This proves continuity of the inverse.

Order the gaps with descendants before ancestors in this recursion.
At gap $j$ with distinct times the witness is internal to the
current interval. Hence
\[
 x_j=(k_j-i_j)b_j-\sum_{i_j\le v<k_j,\ v\ne j}x_v
\]
is triangular in this order. Distinct witness slopes tie only
on hyperplanes, and the times with ties lie in a finite union of
hyperplanes in $b$ space, whose inverse images are null by the
piecewise linear inverse. Full support follows from the positive
log-clock density and continuity.
\end{proof}

With $y_n=0$ in the reconstruction, the density at a regular $b$ is
\begin{equation}\label{mesh:density}
 (n-1)!\frac{\exp(\sum_i y_i)}{(\sum_i e^{y_i})^n}
                    \prod_j(k_j-i_j).
\end{equation}
Indeed the coordinates $(x,c)$ giving clocks $y_i+c$ have unit
absolute Jacobian, and integrating over $c$ gives the gamma integral.
For example $(3,0,1)$ gives $b=(3,1)$ with the second gap
witnessed by $(1,3)$. The inverse determinant is two.
Observing only $d\ge0$ replaces $b_j$ by $\max(0,b_j)$ and
can erase part of the hierarchy.

\subsubsection*{Two trees over a single polygon}
Use the fan from vertex zero of a convex $(n+2)$-gon, with
triangular tiles numbered consecutively. Its dual graph is a
fixed path. Cut its shared diagonals in order of increasing $b_j$.
A chord separates its current polygon and retains its endpoints on
both sides. Its sets of tiles, however, are disjoint. The resulting
binary history with leaves the tiles is a second tree, the Cartesian
tree of the minima with its external leaves. Every plane binary
bracketing occurs by Theorem~\ref{mesh:coordinates}. No choice rule
based on heights of a geometric lift is needed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.92cm,y=0.9cm,thick]
\definecolor{sea}{RGB}{0,105,105}
\definecolor{brick}{RGB}{170,65,28}
\fill[sea!10] (0,0)--(-1,1.5)--(0,2.6)--(1.8,2.6)--cycle;
\fill[brick!10] (0,0)--(1.8,2.6)--(3,1.6)--(2.6,0)--cycle;
\draw (0,0)--(-1,1.5)--(0,2.6)--(1.8,2.6)--(3,1.6)--(2.6,0)--cycle;
\draw[sea] (0,0)--(0,2.6);
\draw[brick] (0,0)--(3,1.6);
\draw[very thick] (0,0)--(1.8,2.6);
\node at (-.38,1.42){1}; \node at (.55,1.83){2};
\node at (1.68,1.42){3}; \node at (1.96,.51){4};
\node[below] at (0,0){$0$};
\begin{scope}[shift={(4.4,0)}]
\foreach \x/\a in {0/1,1/2,2/3,3/4}{
 \node[draw,circle,inner sep=2pt] (p\a) at (\x,1.35){\a};}
\draw[sea] (p1)--node[above]{$3$}(p2);
\draw (p2)--node[above]{$1$}(p3);
\draw[brick] (p3)--node[above]{$2$}(p4);
\end{scope}
\begin{scope}[shift={(9,0)}]
\draw[sea] (0,2.3)--(0,2)--(1,2)--(1,2.3);
\draw[brick] (2,2.3)--(2,1)--(3,1)--(3,2.3);
\draw[sea] (.5,2)--(.5,0);
\draw[brick] (2.5,1)--(2.5,0);
\draw (.5,0)--(2.5,0); \draw (1.5,0)--(1.5,-.4) node[below]{$0$};
\foreach \x/\a in {0/1,1/2,2/3,3/4}{\node[above] at (\x,2.35){\a};}
\end{scope}
\end{tikzpicture}
\caption{One fan, its tile path with gap times $(3,1,2)$,
and the history of cuts. The middle gap separates first.
The left pair then waits two units and the right pair one.}
\end{figure}

Root the history at its first split and attach an extra leaf $0$
there. Omit pendant lengths. For every proper internal block $I$
give its edge length $\ell_I=t_I-t_{\mathrm{par}(I)}$, the
difference between its split time and that of the block that
created it. Contract zero lengths. The result is in planar BHV
space on leaves $0,1,\ldots,n$ in this cyclic order: the splits
away from $0$ are compatible intervals, with nonnegative lengths,
glued by contraction. A binary orthant has dimension $n-2$.

\begin{corollary}\label{mesh-s2-2}
The signed clock map identifies $\R^n$ modulo affine functions
of the label with this planar tree space by a piecewise linear
homeomorphism.
\end{corollary}
\begin{proof}
Adding $c-iu$ to $y_i$ adds $u$ to every time. Conversely set
the root time to zero and add lengths along ancestral paths.
Give gap $j$ the time of the lowest common ancestor of $j,j+1$.
At a multifurcation the boundaries between consecutive children
all receive the same time. Splitting at these minima recovers
the tree. The formulas are linear on the finitely many order
cones and agree under contraction, giving continuous inverse
maps by Theorem~\ref{mesh:coordinates}.
\end{proof}

To obtain the density in a
binary orthant integrate \eqref{mesh:density} over the signed root
time $r$, setting $b_j=r$ plus the depth of its separating node.
This last coordinate change has unit absolute determinant by
ancestral order. The lengths determine the interleaving of cuts
except on ties. Restricting to $r>0$ gives the subprobability
with all cuts strictly in the observed positive range.

\FloatBarrier
\section{Poisson windows and a race on the gaps}\label{sec-2}

\subsection{Two windows on the same clocks}\label{mesh-s3}\label{mesh:windows}
On a bilateral sequence of clocks write $p(d)$ for the probability
of a clean cut at zero. For $d>0$ put $q=e^{-d}$ and
$\lambda=q/(1-q)$. Conditioning on the minimum right clock gives
\[
 p(d)=\int_0^\infty \lambda e^{-\lambda v}
          \prod_{k\ge0}(1-e^{-v e^{dk}})\dd v .
\]
Use $p(0)=0$. The two elapsed coordinates are
\[
        \tau_1(d)=np(d),\qquad \tau_2(d)=np(d)^2/2 .
\]
For the reverse order use $\sigma_d\circ r$ with $r(i)=n+1-i$.
Clean cuts of $\sigma_d$ at $a,n-a$ make the union of the two
outer intervals invariant under $\sigma_d\circ r$. Use the
position $2a/n$ of the boundary in the folded interval. If $n$
is even, $a=n/2$ is an endpoint and is excluded.

\begin{theorem}\label{mesh:poisson}
With the same $E_i$ in both measures, put
\begin{align*}
 \Xi_{1,n}&=\sum_{1\le j<n}\delta_{(j/n,\tau_1(B_j))},\\
 \Xi_{2,n}&=\sum_{1\le a<n/2}
   \delta_{(2a/n,\tau_2(D_a))} .
\end{align*}
On every bounded elapsed horizon they converge jointly to
independent Poisson random measures of intensity $\dd x\dd t$
on the unit interval times elapsed time.

More precisely, take $1\le T=T_n=o(\log n)$. On $[0,T]$ the
joint law is within $o(1)$ in total variation of independent
Poisson processes on the \emph{same spatial grids}, with time
intensity $(s/n)\dd t$ at each site of type $s=1,2$ respectively.
Only the fixed-horizon weak limit replaces the grids by a continuum.
\end{theorem}

Independence compares different slopes. At a common slope,
$\tau_2=\tau_1^2/(2n)$. The asymptotic
$-d\log p(d)\to\kappa\simeq1.1524$ of \cite[Proposition 3.1]{Comp}
locates the two windows near $\beta=s\kappa n/\log n$ for
$s=1,2$. Only bounds of exponential order are needed for this theorem.
Section~\ref{mesh:sharp} uses the value of the limit.

At a single slope $d>0$ on the positive integers the same
geometric weights arise by taking distinct labels in order of
first appearance in independent geometric draws with success
probability $p_0=1-e^{-d}$. Indeed, Poissonizing gives independent
first arrivals at rates $p_0(1-p_0)^{i-1}$. Cristali et al.\
\cite[Theorems 1 and 2]{CRS} proved that the first block length
$K$ satisfies $p_0\log K\to\kappa$ in probability as $p_0\downarrow0$.
Their constant is
$\log 2-\int_0^\infty\log(1-2^{-e^y})\,\dd y$.
Here we follow the birth locations and times on a finite line,
including simultaneous observations at reflected sites and the
dependence between slope windows.

\noindent The estimates separate the neighborhoods of the two
sites on the fold. They also control coincidences between
the ordinary and folded windows. See Appendix~\ref{proof:poisson} for the proof.

\begin{corollary}\label{mesh-s3-2}
The ordered spacing paths, padded on the right by zeros, converge
jointly in the Skorokhod $J_1$ topology with values in $\ell^1$
for each coordinate. The same holds after decreasing rearrangement.
In the limit an interval of length $x$ splits at rate $x$ at
a uniform position, independently of the other intervals.
\end{corollary}
\begin{proof}
On a fixed horizon the limiting atoms have distinct positions
and times and avoid the boundary almost surely. Match atoms in
time order, using one piecewise linear time change for both
lists. Between matched jumps the ordered lengths converge in
$\ell^1$, and sorting contracts that distance. The splitting
rule follows by Poisson restriction.
\end{proof}

Conditional on two nested cut configurations, the additional
locations have independent uniform birth times between observations
by Poisson disintegration. Another description puts a tooth of
height $e^{-t}$ at each atom $(x,t)$. Only finitely many teeth
exceed any positive height. On distinct non-tooth positions the
largest intervening height is the exponential of minus their
separation time, a comb ultrametric \cite{LU}. The next subsection
uses differences in elapsed time itself.

\subsection{A race whose competitors are gaps}\label{mesh-s4}
Choose $k\ge3$ probes at fixed $0<x_1<\dots<x_k<1$, using the
nearest labels or folded layers in the two systems. The following
times and lengths are in the respective elapsed coordinates.
For an interval $I=[l,r]$ of probe indices set
\[
 g_i=x_{i+1}-x_i,\qquad G_I=\sum_{l\le i<r}g_i=x_r-x_l .
\]
Write $O=[1,k]$ for the root block.

\begin{theorem}\label{mesh:probe}
In each system the first separation times of successive probes
converge jointly to independent $\Exp(g_i)$ variables, with rates
rather than means as parameters. The two limiting vectors are
independent. In either limit the probability of a planar binary
hierarchy $H$ with splitting gap $i(I)$ in each internal block is
\begin{equation}\label{mesh:shape}
 \Pr(H)=\prod_{I\ {\rm internal}}\frac{g_{i(I)}}{G_I}.
\end{equation}
Given $H$ the proper internal lengths are independent
$\Exp(G_I)$ variables. The invisible root wait $R$ is independent
of them and of $H$, of law $\Exp(G_O)$. The density including
the shape probability on the open orthant is
\begin{equation}\label{mesh:metric}
 \frac{\prod_i g_i}{G_O}
 \exp\left(-\sum_{I\ne O\ {\rm internal}}G_I\ell_I\right).
\end{equation}
\end{theorem}
\begin{proof}
Take the first atom in each successive open gap in
Theorem~\ref{mesh:poisson}. Rounding does not affect the limit by
diffuseness. At horizon $T$ the limiting probability of missing
a gap is bounded by $\sum_i e^{-g_i T}$, so let $T$ increase.
The first clock in a block has rate $G_I$ and its identity has
probabilities $g_i/G_I$, independently of the wait. The remaining
clocks restart independently by memorylessness. Recursing on
the children gives both \eqref{mesh:shape} and the conditional lengths.
Each gap wins once, so multiplication by the length densities
cancels every denominator except $G_O$.
\end{proof}

Deleting a probe takes the minimum of the two adjacent clocks,
adding their rates. This consistency is for separation times
before forgetting the root. In particular the limiting split order
is the Plackett--Luce ranking on the gaps. The unranked shape
is its treap, found by splitting recursively at the earliest
priority. For equal rates the middle gap among three wins with
probability $1/3$, and each of the two outside winners leaves
two equally likely subsequent choices. This gives the five
probabilities in the introduction. The formula does not require
independent gap times at finite $n$.

\begin{theorem}[Growing probe sets]\label{mesh:growing}
Choose deterministic ordered probes in each system, possibly
different in the two. Write $k$ for the larger count and let the
sum below include every successive gap in both lists. Suppose
there is a horizon $1\le T=o(\log n)$ such that
\[
       kT/n\longrightarrow0,\qquad
       \sum_i e^{-g_iT}\longrightarrow0.
\]
The joint law of both full vectors of elapsed first separation
times converges in total variation to the corresponding product
of exponential laws of rates $g_i$, with dimensions and rates
allowed to vary with $n$. In particular the entire ranked split
histories can be coupled to agree with probability tending to one.
For gaps at least $c/k$ with $c>0$ fixed it suffices that
$k\log k=o(\log n)$.
\end{theorem}
\begin{proof}
In type $s$, round probes to the nearest available sites of the
label or layer grid, breaking ties to the left. The hypotheses
force $\min_i g_i T\to\infty$, so these are eventually distinct.
For each gap collect the cut boundaries from the first rounded
index up to but excluding the second. Within a system these sets
are disjoint. Under the grid approximation of
Theorem~\ref{mesh:poisson}, their first marks are independent
exponentials censored at $T$, of rates $s/n$ times their
cardinalities. Rounding changes each rate from $g_i$ by $O(1/n)$,
including at the ends. Couple Poisson processes by their common
part on each gap. The probability of any discrepancy due to
rounding is $O(kT/n)$. The chance of an unfinished ideal list
is at most $\sum_i e^{-g_i T}$. On agreement and completion
the actual uncensored times are known exactly. This proves the
claim, including any deterministic ordering rule for finite ties.
For the last assertion take $T=2k\log k/c$ when $k\to\infty$,
or its maximum with $\sqrt{\log n}$ to cover bounded subsequences.
\end{proof}

\begin{corollary}[Gibbs law on the planar tree space]\label{mesh:gibbs}
Use Lebesgue measure in the proper internal lengths on each
maximal orthant, giving lower faces zero mass. If $a_i$ is the
depth from the first split to the split separating probes $i,i+1$,
then the energy and partition function are
\[
 \mathcal E_g=\sum_{I\ne O\ {\rm internal}} G_I\ell_I
             =\sum_i g_i a_i,\qquad
 Z_g=\sum_H\prod_{I\ne O\ {\rm internal\ in}\ H}G_I^{-1}
             =\frac{G_O}{\prod_i g_i}.
\]
The limiting tree has density $e^{-\mathcal E_g}/Z_g$.
\end{corollary}
\begin{proof}
The proper internal blocks containing both ends of gap $i$
contribute precisely the lengths on the path to their separating
split. Exchange the sums. Contracted edges contribute zero, so
the piecewise linear energy agrees on glued faces. Integrating
\eqref{mesh:metric} separately in each length gives the identity.
\end{proof}

The equilibrium law in Corollary~\ref{mesh:gibbs} also admits a
reversible diffusion on the space of all planar trees \cite{diffusion}.
Section~\ref{mesh:bridge} below instead studies the original splitting history.

\FloatBarrier
\section{What can be learned from branch lengths?}\label{sec-3}

The race description has two kinds of time information. Removing
the wait to the first split leaves the lengths of the proper
internal edges. Rescaling all these lengths in a tree removes a
second quantity, its unit of time. The first operation and the
second have different effects on the approximation error.

\subsection{Timing and ranking have different ranges}\label{mesh-s5}\label{mesh:sharp}
Theorem~\ref{mesh:growing} works with an arbitrary gap list and a
common horizon. With separated probes we can instead keep the
first arrival in each gap. Throughout this subsection reflected cuts
require both clean boundaries. Total variation is the supremum
over events.

\begin{theorem}[Separation times and orders]\label{mesh:threshold}
Write \(L=\log n\). For type \(s=1,2\) (ordinary, reflected) take \(m_s+1\)
deterministic interior probes, each successive gap \(g\ge c/m_s\) for a
fixed \(c>0\). Either list may be absent (\(m_s=0\)). Use nearest labels or
layers, ties left. Record first separations in the elapsed coordinates of
Section~\ref{mesh:windows} \(t=np(d)^s/s\). Write \(P_n\) for these vectors
together and \(Q_n\) for independent exponential times with the nominal gap
rates \(g\), independent also across lists. Let
\(\kappa=\lim_{d\downarrow0}-d\log p(d)>0\) as in \cite[Proposition
3.1]{Comp}. Then if \(m_s/L^{2s}\to c_s\in[0,\infty]\),

\[
 d_{\mathrm{TV}}(P_n,Q_n)\ \longrightarrow\
 2\Phi\!\left(\tfrac12\sqrt{\kappa^2 c_1+(2\kappa)^4 c_2}\right)-1.
\]

Here \(\Phi\) is the standard normal CDF, with value one at infinity. Thus
the necessary and sufficient little-oh scales for agreement of \emph{times}
are \(L^2,L^4\), respectively. This statement also applies to labelled split
histories retaining every time including the first. Corollary~\ref{mesh:rootloss} below
extends the same limit to the final tree alone.

For \emph{orders only}, if both counts are at most \(n^a\) for any fixed
\(0<a<1/3\), the joint law of the two within-list rankings is within
vanishing total variation of two independent Plackett--Luce races with their
respective nominal rates. A deterministic tie rule suffices. This does not
compare the interleaving between lists. This preliminary range comes
from a short argument needed for timing. Theorem~\ref{mesh:orderlimit}
gives the sharp uniform range for the two rankings.

\end{theorem}

The discrepancy comes from neighboring cuts already present when
a gap first separates. To first order they slow every gap in one
system by the same factor. The elapsed times detect the slowdown.
The rankings are invariant under a common change of clock.

\noindent The proof couples each list to a race run at
a corrected speed before comparing that speed with one. See Appendix~\ref{proof:clock} for the proof.

\subsection{Which clocks are visible in the tree?}\label{mesh-s6}\label{mesh:directions}

Giving the lengths of a tree need not give its age. Even if we
also forget the unit of length, the tree keeps more information
than the order. We quantify both losses under the spacing and
rounding hypotheses of Theorem~\ref{mesh:threshold}. All the observations
below keep the leaf labels and use the elapsed coordinates.

Write $\tau_i$ for the elapsed separation times in one list. The final tree with proper lengths determines and is determined by
\[
 \Delta_i=\tau_i-\min_j\tau_j.
\]
Indeed $\Delta_i$ is the sum of the proper lengths down to the split
at gap $i$. Conversely recursive minima recover the splits and
differences give the lengths. One can contract zero edges or adopt
a fixed planar resolution of ties. The useful measure of size is
\begin{equation}\label{mesh:size}
 \mathcal M=\sum_i g_i\Delta_i=\sum_{I\ne O\ {\rm internal}} G_I\ell_I .
\end{equation}
Each edge contributes to precisely the splits in its block.
For the ideal race, $\mathcal M$ has the law of a sum of $m-1$ independent
unit exponentials, independently of shape, by \eqref{mesh:metric}.
For $m>1$ their proportions are uniform on a simplex and independent
of the sum, by the change of variables to sum and proportions.

\begin{corollary}[Unknown age]\label{mesh:rootloss}
The two final trees with proper lengths have the very same
total variation limit as in Theorem~\ref{mesh:threshold}. For finite
$c_1,c_2$, just the two sizes in \eqref{mesh:size} attain that limit.
\end{corollary}
\begin{proof}
For bounded ratios the proof of Theorem~\ref{mesh:threshold} replaces the
actual clocks to $o(1)$ in total variation by a race of rates
$g_i(1-\delta_s)$, $\delta_s=(s\kappa/L)^s$. In each system
the first wait is independent of the tree under either comparison
law. Adding an independent wait of rate $G_O$ recovers the ideal
law exactly and the corrected law up to a distance tending to zero,
since the ratio of the two rates tends to one. In the two product
models the entire tree likelihood ratio depends only on the sizes,
by \eqref{mesh:metric}. If a ratio diverges, group consecutive gaps as
in Appendix~\ref{proof:clock}. Minima within groups commute with subtracting
the global minimum. Thus the projected observation still allows
the same lower bound from every fixed $A$.
\end{proof}

\subsubsection*{Unknown units}
Take either a single scale for the two trees together or a
separate scale for each. In each group sharing a scale, called a
pool, divide every length by the sum of the sizes in the pool.
Keep a zero observation when the divisor vanishes. This records
the class up to arbitrary multiplication by a positive constant
within a pool. In particular it does not require knowing the units
in which the data were collected. Put, omitting absent lists,
\[
 a_{s,i}=m_s g_{s,i},\quad
 \bar l_s=m_s^{-1}\sum_i\log a_{s,i},\quad
 v_s=m_s^{-1}\sum_i(\log a_{s,i}-\bar l_s)^2,\quad
 e_s=\frac{s(s\kappa)^s}{L^{s+1}}.
\]
Use zero for a term with no observations. The gap assumption gives
$a_{s,i}\ge c$ and $\sum_i a_{s,i}\le m_s$, hence uniform bounds
on every fixed empirical absolute moment of $\log a_{s,i}$.

\begin{theorem}[Relative lengths]\label{mesh:scale}
For the normalized trees the distance between the actual law
and the ideal race law is
\begin{equation}\label{mesh:normprofile}
 2\Phi\big(\sqrt{U+W}/2\big)-1+o(1),\qquad
 U=\sum_{s=1,2}m_s e_s^2\left(\frac{\pi^2}{6}+v_s\right).
\end{equation}
For separate units $W=0$. For one shared unit put
\[
 W=\frac{m_1m_2}{m_1+m_2}(\delta_1-\delta_2)^2
\]
when both lists are present, and zero otherwise. In particular,
separate normalization gives agreement precisely for
$m_1=o(L^4)$ and $m_2=o(L^6)$. With a shared unit one also needs
$\min(m_1,m_2)=o(L^2)$.
\end{theorem}

For example, take equally spaced gaps on each of two fixed spans.
If $m_1=m_2=\lfloor L^3\rfloor$, the common unit allows asymptotically
perfect discrimination and separate units allow none. Even for
one list the loss is limited. Normalization removes the main
slowdown, but late splits still suffer more delay than early ones.
The slope of that residual trend gives the two extra powers of $L$.

\noindent The calculation conditions on the normalized
lengths to remove the nuisance scale. See Appendix~\ref{proof:units} for the proof.

\FloatBarrier
\section{Dependence between the two orders}\label{sec-4}

\subsection{How many ranks can be compared?}\label{mesh-s7}\label{mesh:orders}

The two rankings can give away their common noise. The position
of an early reflected split tells us where to look for an unusually
early ordinary split. To bound the information in the two lists
we must account for the loss of the site index inside a probe gap.

\begin{theorem}[Uniform ranking threshold]\label{mesh:orderlimit}
Under the spacing and rounding assumptions of Theorem~\ref{mesh:threshold},
if $\max(m_1,m_2)=o(\sqrt{n/L})$, the joint law of the two
within-list rankings approaches the product of the two nominal
Plackett--Luce laws in total variation. This range is sharp for
a uniform guarantee. With $m$ gaps in both lists, there are
aligned grids giving a positive lower limit for the distance
if $\liminf m\sqrt{L/n}>0$, and distance tending to one if
$m\sqrt{L/n}\to\infty$ and $m\le n/4$.
\end{theorem}

Section~\ref{mesh:alignment} describes the example for the lower bound. Appendix~\ref{proof:orders} proves both bounds. A deletion argument which insists that
streams never arrive together loses information here. We allow
both ordinary and reflected arrivals inside a block, sum over
possible sites and square the resulting changes in density.
We also avoid charging every gap for the slowest split. Half
of each gap sets a random deadline for comparing the other half.

\subsection{Finding a common clock from two rankings}\label{mesh-s8}\label{mesh:alignment}

For the lower bound place $m$ ordinary gaps of equal length on
$[1/8,3/8]$ and $m$ reflected gaps on $[1/4,3/4]$ at twice the
ordinary coordinates. Put $w=1/4$. Both lists round to the same
partition into cells on the left half. Assume $m\le wn$ so that
the probes are distinct after rounding.

\begin{theorem}[Aligned ranks]\label{mesh:matchtest}
If $\liminf m\sqrt{L/n}>0$, the distance of the two rankings
from independent uniform permutations has positive lower limit.
If $m\sqrt{L/n}\to\infty$, the distance tends to one.
\end{theorem}

The test uses the first $K=\lfloor n^{1/12}\rfloor$ reflected
ranks. At reflected rank $k$ look up the corresponding cell in
the ordinary ranking. Give an early ordinary rank weight
$1/\sqrt k$. The accumulated signal grows like a harmonic sum,
as the hidden other half of the reflected maximum has a chance
of order $m/\sqrt{nk}$ to be early.

\noindent The aligned cells let us accumulate this advantage across ranks. See Appendix~\ref{proof:lower} for the proof.

\FloatBarrier
\section{From an aligned grid to arbitrary overlap}\label{sec-5}

A reflected winner can occur at a site that also competes in an
ordinary race. With aligned cells one can assign each such
contact to a single pair of cells. For arbitrary placements we
first divide the line into common pieces, then recover the
original competitions by taking minima. The overlap matrix
records the multiplicities that survive this operation.

\subsection{The information in an aligned pair of rankings}\label{mesh-s9}\label{mesh:alignedlaw}

We can compute the distance throughout the transition on the
aligned grids. Take an ordinary interval $[a,a+w]$ strictly
inside $(0,1/2)$, a reflected interval $[2a,2a+2w]$, and
divide both into $m$ equal gaps. Here $w>0$ is fixed.
Denote the ordinal ranks of cell $i$ in the two lists
by $R_i,S_i$, starting at one.

\begin{theorem}[Aligned profile]\label{mesh:profile}
If $m\sqrt{L/n}\to c\in(0,\infty)$, put $I=c^2/(8w)$.
The distance of the pair of rankings from independent uniform
rankings tends to
\begin{equation}\label{mesh:rankdistance}
                    2\Phi(\sqrt I/2)-1 .
\end{equation}
The same limit holds for the two lists of times compared
to independent lists with their \emph{actual} marginal laws.
In particular either ranking on its own approaches a uniform
permutation. For the span $w=1/4$ the argument of $\Phi$
is $c/(2\sqrt 2)$.
\end{theorem}

The comparison for times here tests dependence alone. Replacing
their marginal laws as well by the original nominal exponential
prediction gives distance tending to one by Theorem~\ref{mesh:threshold}.
For the dependence test let $b=\lfloor wn/m\rfloor$. An
asymptotically efficient test pairs functions of $R_i$ and $S_i$.
At ordinary fractional rank $r$ the first function is approximately
$1+\log(1-r)$. At small reflected fractional rank $s$ the second
is approximately $s^{-1/2}$. We give the precise truncations
below. The earliest reflected ranks alone do not carry the whole
discrepancy. It accumulates over a logarithmic range of ranks.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}[shift={(0,0.05)}]
\node[anchor=west,font=\footnotesize\bfseries] at (0,3.56) {Matching the same cell};
\foreach \y/\name in {2.72/left,1.6/right,0.23/pair} {
 \node[anchor=east] at (1.03,\y) {\name};
 \draw[gray] (1.14,\y)--(5.58,\y);
 \foreach \i in {0,1,2,3,4} {
    \draw[gray] ({1.14+1.11*\i},\y-.11)--({1.14+1.11*\i},\y+.11);
 }
}
\foreach \x in {1.49,2.95,3.78,4.94} {
  \fill[blue!65!black] (\x,2.72) circle (2.7pt);
}
\foreach \x in {1.91,2.95,4.19,5.24} {
  \fill[red!65!black] (\x,1.6) circle (2.7pt);
}
\draw[densely dotted,thick] (2.95,2.6)--(2.95,1.73);
\draw[densely dotted,thick,->] (2.95,1.48)--(2.95,.38);
\fill (2.95,.23) circle (2.7pt);
\node[anchor=west,font=\scriptsize] at (3.09,1) {shared site};
\node[font=\scriptsize] at (3.36,-.23) {four aligned gaps};
\end{scope}
\begin{scope}[shift={(7,0.28)},x=.735cm,y=2.85cm]
\node[anchor=west,font=\footnotesize\bfseries] at (0,1.17) {Limiting distance};
\draw[gray!40] (0,.5)--(8,.5) (0,1)--(8,1);
\draw[->] (0,0)--(8.47,0) node[right] {$c$};
\draw[->] (0,0)--(0,1.09);
\foreach \i in {0,2,4,6,8} \draw (\i,0)--(\i,-.022) node[below,font=\scriptsize] {\i};
\foreach \y in {0.5,1} \draw (0,\y)--(-.085,\y) node[left,font=\scriptsize]{\y};
\draw[blue!65!black,thick] plot coordinates {(0,0.0000000) (0.05,0.0141040) (0.1,0.0282036) (0.15,0.0422944) (0.2,0.0563720) (0.25,0.0704320) (0.3,0.0844700) (0.35,0.0984818) (0.4,0.1124629) (0.45,0.1264091) (0.5,0.1403162) (0.55,0.1541799) (0.6,0.1679960) (0.65,0.1817604) (0.7,0.1954689) (0.75,0.2091177) (0.8,0.2227026) (0.85,0.2362197) (0.9,0.2496653) (0.95,0.2630354) (1,0.2763264) (1.05,0.2895346) (1.1,0.3026563) (1.15,0.3156882) (1.2,0.3286268) (1.25,0.3414686) (1.3,0.3542106) (1.35,0.3668494) (1.4,0.3793821) (1.45,0.3918055) (1.5,0.4041169) (1.55,0.4163134) (1.6,0.4283924) (1.65,0.4403511) (1.7,0.4521872) (1.75,0.4638981) (1.8,0.4754817) (1.85,0.4869357) (1.9,0.4982581) (1.95,0.5094467) (2,0.5204999) (2.05,0.5314157) (2.1,0.5421926) (2.15,0.5528290) (2.2,0.5633234) (2.25,0.5736745) (2.3,0.5838810) (2.35,0.5939419) (2.4,0.6038561) (2.45,0.6136227) (2.5,0.6232409) (2.55,0.6327100) (2.6,0.6420293) (2.65,0.6511985) (2.7,0.6602170) (2.75,0.6690847) (2.8,0.6778012) (2.85,0.6863665) (2.9,0.6947806) (2.95,0.7030436) (3,0.7111556) (3.05,0.7191170) (3.1,0.7269280) (3.15,0.7345892) (3.2,0.7421010) (3.25,0.7494640) (3.3,0.7566790) (3.35,0.7637468) (3.4,0.7706681) (3.45,0.7774438) (3.5,0.7840751) (3.55,0.7905628) (3.6,0.7969082) (3.65,0.8031124) (3.7,0.8091767) (3.75,0.8151024) (3.8,0.8208908) (3.85,0.8265434) (3.9,0.8320615) (3.95,0.8374468) (4,0.8427008) (4.05,0.8478250) (4.1,0.8528212) (4.15,0.8576910) (4.2,0.8624361) (4.25,0.8670583) (4.3,0.8715593) (4.35,0.8759409) (4.4,0.8802051) (4.45,0.8843535) (4.5,0.8883882) (4.55,0.8923110) (4.6,0.8961238) (4.65,0.8998286) (4.7,0.9034272) (4.75,0.9069217) (4.8,0.9103140) (4.85,0.9136060) (4.9,0.9167997) (4.95,0.9198971) (5,0.9229001) (5.05,0.9258108) (5.1,0.9286310) (5.15,0.9313627) (5.2,0.9340079) (5.25,0.9365686) (5.3,0.9390465) (5.35,0.9414438) (5.4,0.9437622) (5.45,0.9460037) (5.5,0.9481701) (5.55,0.9502633) (5.6,0.9522851) (5.65,0.9542374) (5.7,0.9561220) (5.75,0.9579406) (5.8,0.9596950) (5.85,0.9613870) (5.9,0.9630182) (5.95,0.9645904) (6,0.9661051) (6.05,0.9675642) (6.1,0.9689691) (6.15,0.9703214) (6.2,0.9716227) (6.25,0.9728746) (6.3,0.9740785) (6.35,0.9752360) (6.4,0.9763484) (6.45,0.9774172) (6.5,0.9784437) (6.55,0.9794294) (6.6,0.9803756) (6.65,0.9812835) (6.7,0.9821545) (6.75,0.9829897) (6.8,0.9837905) (6.85,0.9845579) (6.9,0.9852931) (6.95,0.9859974) (7,0.9866717) (7.05,0.9873171) (7.1,0.9879347) (7.15,0.9885255) (7.2,0.9890905) (7.25,0.9896306) (7.3,0.9901468) (7.35,0.9906400) (7.4,0.9911110) (7.45,0.9915608) (7.5,0.9919901) (7.55,0.9923997) (7.6,0.9927904) (7.65,0.9931630) (7.7,0.9935183) (7.75,0.9938568) (7.8,0.9941793) (7.85,0.9944865) (7.9,0.9947790) (7.95,0.9950574) (8,0.9953223)};
\draw[red!65!black,dashed,thick] plot coordinates {(0,0.0000000) (0.05,0.0199450) (0.1,0.0398776) (0.15,0.0597853) (0.2,0.0796557) (0.25,0.0994764) (0.3,0.1192354) (0.35,0.1389204) (0.4,0.1585194) (0.45,0.1780207) (0.5,0.1974127) (0.55,0.2166838) (0.6,0.2358228) (0.65,0.2548189) (0.7,0.2736613) (0.75,0.2923395) (0.8,0.3108435) (0.85,0.3291633) (0.9,0.3472896) (0.95,0.3652130) (1,0.3829249) (1.05,0.4004168) (1.1,0.4176806) (1.15,0.4347087) (1.2,0.4514938) (1.25,0.4680289) (1.3,0.4843078) (1.35,0.5003242) (1.4,0.5160727) (1.45,0.5315480) (1.5,0.5467453) (1.55,0.5616603) (1.6,0.5762892) (1.65,0.5906284) (1.7,0.6046749) (1.75,0.6184261) (1.8,0.6318797) (1.85,0.6450341) (1.9,0.6578877) (1.95,0.6704397) (2,0.6826895) (2.05,0.6946368) (2.1,0.7062819) (2.15,0.7176253) (2.2,0.7286679) (2.25,0.7394110) (2.3,0.7498561) (2.35,0.7600053) (2.4,0.7698607) (2.45,0.7794248) (2.5,0.7887005) (2.55,0.7976908) (2.6,0.8063990) (2.65,0.8148288) (2.7,0.8229840) (2.75,0.8308686) (2.8,0.8384867) (2.85,0.8458428) (2.9,0.8529415) (2.95,0.8597875) (3,0.8663856) (3.05,0.8727409) (3.1,0.8788585) (3.15,0.8847436) (3.2,0.8904014) (3.25,0.8958374) (3.3,0.9010571) (3.35,0.9060658) (3.4,0.9108691) (3.45,0.9154725) (3.5,0.9198817) (3.55,0.9241021) (3.6,0.9281394) (3.65,0.9319990) (3.7,0.9356865) (3.75,0.9392073) (3.8,0.9425669) (3.85,0.9457706) (3.9,0.9488239) (3.95,0.9517319) (4,0.9544997) (4.05,0.9571326) (4.1,0.9596356) (4.15,0.9620135) (4.2,0.9642712) (4.25,0.9664134) (4.3,0.9684448) (4.35,0.9703699) (4.4,0.9721931) (4.45,0.9739188) (4.5,0.9755511) (4.55,0.9770941) (4.6,0.9785518) (4.65,0.9799280) (4.7,0.9812266) (4.75,0.9824510) (4.8,0.9836049) (4.85,0.9846916) (4.9,0.9857144) (4.95,0.9866764) (5,0.9875807) (5.05,0.9884302) (5.1,0.9892277) (5.15,0.9899760) (5.2,0.9906776) (5.25,0.9913351) (5.3,0.9919508) (5.35,0.9925271) (5.4,0.9930661) (5.45,0.9935699) (5.5,0.9940405) (5.55,0.9944798) (5.6,0.9948897) (5.65,0.9952719) (5.7,0.9956281) (5.75,0.9959597) (5.8,0.9962684) (5.85,0.9965554) (5.9,0.9968223) (5.95,0.9970701) (6,0.9973002) (6.05,0.9975137) (6.1,0.9977116) (6.15,0.9978950) (6.2,0.9980648) (6.25,0.9982219) (6.3,0.9983673) (6.35,0.9985016) (6.4,0.9986257) (6.45,0.9987403) (6.5,0.9988459) (6.55,0.9989434) (6.6,0.9990332) (6.65,0.9991158) (6.7,0.9991919) (6.75,0.9992618) (6.8,0.9993261) (6.85,0.9993852) (6.9,0.9994394) (6.95,0.9994891) (7,0.9995347) (7.05,0.9995765) (7.1,0.9996148) (7.15,0.9996498) (7.2,0.9996818) (7.25,0.9997110) (7.3,0.9997378) (7.35,0.9997622) (7.4,0.9997844) (7.45,0.9998047) (7.5,0.9998232) (7.55,0.9998400) (7.6,0.9998553) (7.65,0.9998692) (7.7,0.9998819) (7.75,0.9998934) (7.8,0.9999038) (7.85,0.9999133) (7.9,0.9999218) (7.95,0.9999296) (8,0.9999367)};
\node[anchor=west,blue!65!black,font=\scriptsize] at (3.9,.72) {$w=1/4$};
\node[anchor=west,red!65!black,font=\scriptsize] at (.32,.9) {$w=1/8$};
\end{scope}
\end{tikzpicture}
\caption{Left, a schematic of mirror partners indexed in the
same direction. Dots indicate early cuts on each side. An
early reflected mark requires both at one site. Right, the
prediction $\operatorname{erf}(c/(8\sqrt w))$ from
Theorem~\ref{mesh:profile}, where $c$ is the limit of
$m\sqrt{(\log n)/n}$. These are analytic curves.}
\label{mesh:profileplot}
\end{figure}

Appendix~\ref{proof:aligned} proves Theorem~\ref{mesh:profile}.
Here is the resulting test. Set $x_k=-\log(1-k/(m+1))$,
$\alpha_b=(\log b)^4/b$. Center each of the two arrays
\[
 1-x_k,\qquad x_k^{-1/2}\ind_{\{\alpha_b\le x_k\le1\}},
 \qquad k=1,\ldots,m,
\]
by its arithmetic mean and denote the results by $F_k,H_k$.
Multiply the two entries belonging to the same cell and sum,
\[
 Z_m=\frac1{2\sqrt b}\sum_{i=1}^m F_{R_i}H_{S_i}.
\]

\begin{corollary}[One explicit test]\label{mesh:singletest}
\[
 Z_m\ \Longrightarrow\
 \begin{cases}
 N(0,I) &\text{under independent uniform rankings},\\
 N(I,I) &\text{under the aligned rankings}.
 \end{cases}
\]
The rule $Z_m>I/2$ attains \eqref{mesh:rankdistance}.
\end{corollary}

The cutoff protects against the influence of a few early ranks.
The proof in Appendix~\ref{proof:aligned} removes the truncation on
the ordinary array while keeping this cutoff on the folded array.

\subsection{The geometry of two meshes}\label{mesh-s10}\label{mesh:overlap}

The dependence has a geometric formula for general deterministic
probes. Count sites after rounding. Write $a_i$ for the number
of ordinary sites in gap $i$ and $d_j$ for the number of reflected
sites in gap $j$. Let $r_{ij}$ count the sites in the ordinary gap
whose mirror index belongs to the reflected gap. Thus a reflected
site with both partners in $i$ contributes twice. Omit the central
unpaired site in computing $r_{ij}$. In particular,
\[
      \sum_j r_{ij}\le a_i,\qquad \sum_i r_{ij}\le 2d_j .
\]
For general overlap use the reference length and resolution
\[
              b=\lceil\sqrt{n\log n}\rceil,\qquad N=n/b .
\]
The earlier aligned calculation used the actual cell length
instead of this reference length.

\begin{theorem}[Overlap profile]\label{mesh:meshprofile}
Under the spacing and rounding hypotheses of Theorem~\ref{mesh:threshold}
let $m_1,m_2=O(N)$. Set
\begin{equation}\label{mesh:information}
 B_{ij}=\frac{r_{ij}}{2a_i\sqrt{d_j}},\qquad
 I_n=(\log b)\sum_{i,j}B_{ij}^2 .
\end{equation}
The distance of the two rankings from the product of the
two nominal Plackett--Luce laws is
\[
                      2\Phi(\sqrt{I_n}/2)-1+o(1).
\]
The same formula holds for the two time lists against the
product of their actual marginal laws. Either ranking
separately agrees in total variation up to $o(1)$ with its
nominal race. No convergence assumption on the overlap
table is needed.
\end{theorem}

For example, shift the reflected mesh in the aligned example
by a fraction $\theta\in[0,1]$ of one of its gaps.
Apart from the end effects the two overlaps in each row
have fractions $\theta$ and $1-\theta$. The information
$c^2/(8w)$ is therefore multiplied by
$\theta^2+(1-\theta)^2$. A half-step halves the information.
There is an asymmetry under refinement. Starting from alignment,
dividing every ordinary gap into $k$ equal parts multiplies the
information by $k$ for fixed $k$. Dividing just the reflected
gaps into $k$ equal parts leaves it unchanged. All these statements
concern dependence at the stated resolution. The two timing
laws still have their own much earlier transitions.

The proof begins in Appendix~\ref{proof:fragments} with cells of
comparable lengths. It finishes in Appendix~\ref{proof:merge} by
taking minima over collections of cells. Adding the information
from individual intersections would allow the observer to know
which intersection won.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\node[anchor=west] at (-4.1,4.47) {\textbf{Mesh change}};
\node[anchor=west,blue!60!black] at (0,4.47) {ordinary above};
\node[anchor=east,red!65!black] at (6.4,4.47) {reflected below};
\node[anchor=east] at (9.0,4.47) {\textbf{Information}};
\foreach \Y/\wA/\wB/\offset/\name/\amount in {
3.58/1.6/1.6/0/aligned/1,
2.46/1.6/1.6/-.8/half-step shift/{1/2},
1.34/.8/1.6/0/ordinary halved/2,
.22/1.6/.8/0/reflected halved/1} {
\begin{scope}[shift={(0,\Y)}]
\node[anchor=west] at (-4.1,0) {\name};
\node[anchor=east] at (8.56,0) {$\amount$};
\begin{scope}
\clip (0,-.39) rectangle (6.4,.39);
\foreach \i in {0,...,8} {
\pgfmathtruncatemacro\shadeA{mod(\i,2)*14+10}
\filldraw[fill=blue!\shadeA,draw=blue!65!black]
({\wA*\i},.03) rectangle ({\wA*(\i+1)},.36);
\filldraw[fill=red!\shadeA,draw=red!65!black]
({\wB*\i+\offset},-.36) rectangle ({\wB*(\i+1)+\offset},-.03);
}
\end{scope}
\end{scope}
}
\end{tikzpicture}
\caption{The same underlying interval with two grids.
The diagrams show interior cells, ignoring end effects.
The last column gives the ratio to aligned information in
\eqref{mesh:information}. Halving refers to the gap length.
The ratios apply to information, not directly to distance.}
\label{mesh:ratios}
\end{figure}

\subsection{A score for arbitrary meshes}\label{mesh-s11}\label{mesh:coarseproof}

In the proof we refine each
long gap into comparable ones and then take minima. This
operation must be performed on the likelihood, since the
observer no longer knows which small gap won. The two sides
of the table coarsen by different rules.

\subsubsection*{A reference experiment}
Let $Q$ be the product law of independent unit exponentials
$X_i,Y_j$. Race the $X_i/a_i$ and the $Y_j/d_j$ in separate lists.
Write $\mathsf{Ord}$ for the pair of orders. The subscript $T$ in the next display denotes a cutoff, held fixed as $n$ grows. For $T>2$ define
\[
 f_T(x)=1-\min(x,T+1)-\frac{\min((x-T-1)_+,1)}{1-e^{-1}},
 \qquad \alpha=\frac{(\log b)^4}{b}.
\]
For $u>0$ put $h_u(y)=\max(u,y)^{-1/2}-\E\max(u,Y)^{-1/2}$
with $Y\sim\Exp(1)$. Both scores are centered, the first by
memorylessness. Consider the likelihood relative to $Q$
\begin{equation}\label{mesh:rowlaw}
   \mathcal L_{B,T}=\prod_i
   \left(1+f_T(X_i)\sum_j B_{ij}h_\alpha(Y_j)\right).
\end{equation}
The factors are positive for large $n$ and fixed $T$ by
\eqref{mesh:opbounds}, and integrate to one conditionally on the
$Y_j$. The cutoff $\alpha$ uses the reference length $b$.
The separate aligned calculation in Section~\ref{mesh:alignedlaw}
uses the actual cell length and a different cutoff function.

\subsubsection*{What can be computed from ranks}

For an observed order $\pi$ and lengths $a_i$ define
\[
 \widehat X_{\pi(k)}
       =a_{\pi(k)}\sum_{l=1}^{k}
                \left(\sum_{r=l}^{m_1}a_{\pi(r)}\right)^{-1}.
\]
Similarly define $\widehat Y$ from the other order and $d_j$.
These are the conditional means of the standardized times
under the product law. Indeed conditional on the order,
successive spacings are independent exponentials of rates
equal to the sums of the remaining rates. The statistic
\begin{equation}\label{mesh:observable}
 \widehat S_n=\sum_{i,j} B_{ij}(1-\widehat X_i)
                    \E[h_\alpha(Y_j)\mid\text{reflected order}]
\end{equation}
has the limiting laws $N(0,I)$ and $N(I,I)$ under independence
and sharing respectively along subsequences with $I_n\to I$.
The proof is in Appendix~\ref{proof:merge}.
The remaining conditional mean in \eqref{mesh:observable} is a
one-variable integral against the law of a sum of independent
exponentials with these known rates, followed by the factor
$d_j$ in the argument. No observed time is required.

\begin{corollary}[A direct calculation from the two orders]\label{mesh:linear}
On any sequence with $I_n$ bounded away from zero, one can
replace the conditional expectation in \eqref{mesh:observable} by
either $h_\alpha(\widehat Y_j)$ or
$\widehat Y_j^{-1/2}-\sqrt{\pi}$ with no change in either
limiting test error along convergent subsequences. Once the gap counts and
orders are given, the score takes $O(m_1+m_2)$ arithmetic
operations, including the overlap calculation, with one
common scalar centering constant.
\end{corollary}

Appendix~\ref{proof:direct} justifies this substitution. It applies
to the statistic computed from the rankings. The likelihood still
uses a clipped function, and projecting from ranks to trees requires
conditional expectations of the scores.

\subsubsection*{The comparison before discarding ranks}
A comparison of optimal errors would leave open what happens
after a further observation. We need a statement about the two
laws themselves.

\begin{proposition}[Joint ranking law]\label{mesh:before}
Under the hypotheses of Theorem~\ref{mesh:meshprofile} let $P_n^R$
denote the actual joint ranking law. Use all rounded counts in
$\mathsf{Ord}$ and \eqref{mesh:rowlaw}. Then
\[
 \lim_{T\to\infty}\limsup_{n\to\infty}
  \tv\big(P_n^R,\mathsf{Ord}_\#(\mathcal L_{B,T}Q)\big)=0 .
\]
For the product of the actual marginals the distance to
$\mathsf{Ord}_\# Q$ tends to zero. The same upper bounds hold
after applying any common observation kernel to the two laws.
\end{proposition}

See Appendix~\ref{proof:joint}. Taking the population limit at
fixed truncation before removing that truncation is part of
the assertion. It is the input to the calculation on trees.

\FloatBarrier
\section{The likelihood on two unranked trees}\label{sec-6}

The score in Theorem~\ref{mesh:meshprofile} uses comparisons
across disjoint intervals of each list. Discard these comparisons.
For a given interval, the first gap to split is still observable
by descending a binary tree. Projecting the score onto these
interval winners affects its two factors in different ways.

\subsection{Two incomplete observations}\label{projection-s1}\label{projection:intro}

\subsubsection*{The two lists}
Use the deterministic interior probes and rounding convention
of Theorems~\ref{mesh:threshold} and~\ref{mesh:meshprofile}. In each list of
$m_s+1$ probes in the unit interval the successive spacings
are at least $c/m_s$ for a common fixed $c>0$. Use nearest
labels or layers, ties left, with ordinary cut positions $q/n$
and reflected positions $2l/n$. Consecutive rounded indices
$u<v$ specify sites $u,\ldots,v-1$. The split time of the gap
is the first birth there. Use a fixed order for ties. Either
list may be absent. Keep $L=\log n$ and write
\[
   b=\lceil\sqrt{n\log n}\rceil,\qquad {\ell_b}=\log b,\qquad
   N=n/b,\qquad m_1,m_2=O(N).
\]
Thus $N{\ell_b}/b\to1/2$. Denote the ordinary and reflected gap sizes
in sites by $a_i,d_j$. All are at least $\gamma b$ for some
fixed $\gamma>0$ and all the sizes together sum to at most $2n$.

In each list specify the \emph{type} of observation.
A rank list $\rank$ records the order of all gap winners in
that list. A tree $\cT$ records the winning gap and recursively
the winners on its left and right. It has fixed inorder labels.
Descend from the root to recover the first winner on any
consecutive interval. Neither observation includes an interleaving
between lists.

The null hypothesis uses two independent Plackett--Luce races,
meaning independent exponential priorities at rates proportional
to the gap sizes within each list. The alternative uses the
two lists of actual Luce splits. One can equivalently compare
the joint law with the product of its actual marginals,
up to $o(1)$ in total variation by Theorem~\ref{mesh:meshprofile}.
Rounding versus nominal spacings changes the independent laws by
$o(1)$, as detailed below. All results concern this deterministic
design regime.

\subsubsection*{Information}
Keep the counts $r_{ij}$ and the matrix $B$ of
\eqref{mesh:information}. A single subscript $B_j$ denotes
a cut time, and two subscripts $B_{ij}$ denote an overlap weight.
Let $I=I_n$ and put

\begin{equation}\label{projection:table}
 I={\ell_b}\sum_{i,j}B_{ij}^2,\qquad
 J={\ell_b}\sum_j \I_a(B_{\cdot j}).
\end{equation}
Here $\I_a(u)$ is the Fisher information in the ordinary tree
with rates $a_i e^{s u_i}$ at $s=0$. It is given explicitly
in Section~\ref{projection:ordinary}. Write
\begin{equation}\label{projection:rho}
  \rho=\frac1\pi\int_\R
      \frac{1-\exp(-x\coth(x/2))}{2\cosh(x/2)}\dd x
                   =0.924428320358\ldots
\end{equation}
with the integrand continued at zero.

\begin{theorem}[Two observations]\label{projection:main}
Assume the joint likelihood comparison of Proposition~\ref{mesh:before},
in the notation of Section~\ref{projection:proxy}.
Use ordinary type for the row and reflected type for the column
of the following table, and denote its entry by $V$.
\[
\begin{array}{c|cc}
       &\text{Fold ranking } S &\text{Fold tree } U\\\hline
  \text{Line ranking } R&I&\rho I\\
  \text{Line tree } T&J&\rho J
 \end{array}
\]
For each of the four experiments the distance between alternative
and null is
\begin{equation}\label{projection:profile}
                 2\Phi(\sqrt V/2)-1+o(1)
\end{equation}
in total variation, where $\Phi$ is the standard normal CDF.
On a sequence with $V\to v$ a projected score tends to
$\Normal(0,v)$ under the null and $\Normal(v,v)$ under the
alternative. At $v=0$ these denote a point mass at zero.
For $v>0$ the test that favors the alternative above $V/2$
attains \eqref{projection:profile}. There is a version with a data-based
threshold using $O(m_1+m_2)$ real operations and a fixed
fallback decision of vanishing probability.
\end{theorem}

The top left entry is the ranking result of Section~\ref{mesh-s10}.
A distance formula on rankings alone would not determine any
of the other three entries. We project a likelihood approximation
from its proof. The calculation of the score variances and the
projection of that likelihood in the independent race model are
separate from the approximation of dependent Luce marks.

\begin{theorem}[Range of the ordinary factor]\label{projection:bounds}
Under the geometric assumptions above, with constants depending
only on the spacing and count bounds,
\begin{equation}\label{projection:sandwich}
       c_1 (I-C_{\rm end}/N)_+^2\le J\le \tfrac23 I .
\end{equation}
The lower order is sharp even with fixed spacing and count bounds.
The upper constant is sharp over designs allowing different
fixed spacing bounds. If the entire ordinary interval lies on
one side of the fold and the reflected partition covers it
and refines it exactly, with no reflected cell extending across
its ends, then
\begin{equation}\label{projection:fine}
 I=\frac {\ell_b}4\sum_i\frac1{a_i},\qquad
 J=\frac {\ell_b}4\sum_{i<m_1}\frac1{a_i+a_{i+1}}\le I/2 .
\end{equation}
\end{theorem}

In particular the two unranked observations separate the
hypotheses with nonvanishing advantage whenever the two
rankings do. Their share of the ranking information need not
be bounded below as the signal goes to zero. All comparisons
of fractions below refer to the variances in the table.
Total variation is nonlinear in those entries.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\footnotesize,text=ink]

\node[anchor=west,font=\small\bfseries] at (-.08,4.04) {Two grids on the same sites};
\node[anchor=west,font=\small\bfseries] at (8.02,4.04) {Information in units of $I_{\rm al}$};
\draw[ink!20] (7.73,3.86)--(7.73,.04);

\node[anchor=west,text=ink,font=\footnotesize\bfseries] at (-.08,3.4800) {Aligned};
\node[anchor=east,text=jade] at (1.65,2.9) {ordinary};
\draw[draw=jade,fill=jade!6,line width=.6pt] (1.74,2.71) rectangle (2.74,3.09);
\draw[draw=jade,fill=jade!6,line width=.6pt] (2.74,2.71) rectangle (3.74,3.09);
\draw[draw=jade,fill=jade!23,line width=.6pt] (3.74,2.71) rectangle (4.74,3.09);
\draw[draw=jade,fill=jade!6,line width=.6pt] (4.74,2.71) rectangle (5.74,3.09);
\draw[draw=jade,fill=jade!6,line width=.6pt] (5.74,2.71) rectangle (6.74,3.09);
\node[anchor=east,text=brick] at (1.65,2.3) {reflected};
\draw[draw=brick,fill=brick!6,line width=.6pt] (1.74,2.11) rectangle (2.74,2.49);
\draw[draw=brick,fill=brick!6,line width=.6pt] (2.74,2.11) rectangle (3.74,2.49);
\draw[draw=brick,fill=brick!23,line width=.6pt] (3.74,2.11) rectangle (4.74,2.49);
\draw[draw=brick,fill=brick!6,line width=.6pt] (4.74,2.11) rectangle (5.74,2.49);
\draw[draw=brick,fill=brick!6,line width=.6pt] (5.74,2.11) rectangle (6.74,2.49);
\draw[ink,densely dotted] (3.74,2.04)--(3.74,3.15);
\draw[ink,densely dotted] (4.74,2.04)--(4.74,3.15);
\node[anchor=east] at (9.24,2.9) {ranks};
\fill[ink!7] (9.30,2.795) rectangle (13,3.005);
\fill[ink] (9.30,2.795) rectangle (13,3.005) node[anchor=west,text=ink,yshift=-3pt] {$1$};
\node[anchor=east] at (9.24,2.3) {trees};
\fill[ink!7] (9.30,2.195) rectangle (13,2.405);
\fill[jade] (9.30,2.195) rectangle (11.0102,2.405) node[anchor=west,text=jade,yshift=-3pt] {$0.462$};
\node[anchor=west,text=ink,font=\footnotesize\bfseries] at (-.08,1.4300) {Half shift};
\node[anchor=east,text=jade] at (1.65,0.85) {ordinary};
\draw[draw=jade,fill=jade!6,line width=.6pt] (1.74,0.66) rectangle (2.74,1.04);
\draw[draw=jade,fill=jade!6,line width=.6pt] (2.74,0.66) rectangle (3.74,1.04);
\draw[draw=jade,fill=jade!23,line width=.6pt] (3.74,0.66) rectangle (4.74,1.04);
\draw[draw=jade,fill=jade!6,line width=.6pt] (4.74,0.66) rectangle (5.74,1.04);
\draw[draw=jade,fill=jade!6,line width=.6pt] (5.74,0.66) rectangle (6.74,1.04);
\node[anchor=east,text=brick] at (1.65,0.25) {reflected};
\draw[draw=brick,fill=brick!6,line width=.6pt] (2.24,0.06) rectangle (3.24,0.44);
\draw[draw=brick,fill=brick!6,line width=.6pt] (3.24,0.06) rectangle (4.24,0.44);
\draw[draw=brick,fill=brick!23,line width=.6pt] (4.24,0.06) rectangle (5.24,0.44);
\draw[draw=brick,fill=brick!6,line width=.6pt] (5.24,0.06) rectangle (6.24,0.44);
\draw[draw=brick,fill=brick!6,line width=.6pt] (6.24,0.06) rectangle (7.24,0.44);
\draw[ink,densely dotted] (4.24,-0.01)--(4.24,1.1);
\draw[ink,densely dotted] (5.24,-0.01)--(5.24,1.1);
\node[anchor=east] at (9.24,0.85) {ranks};
\fill[ink!7] (9.30,0.745) rectangle (13,0.955);
\fill[ink] (9.30,0.745) rectangle (11.15,0.955) node[anchor=west,text=ink,yshift=-3pt] {$0.5$};
\node[anchor=east] at (9.24,0.25) {trees};
\fill[ink!7] (9.30,0.145) rectangle (13,0.355);
\fill[jade] (9.30,0.145) rectangle (9.97541,0.355) node[anchor=west,text=jade,yshift=-3pt] {$0.183$};
\end{tikzpicture}
\caption{A half shift leaves about $39.5\%$ of the
aligned tree information. The shaded reflected gap overlaps one ordinary
cell above and two below. At right both designs use the
aligned rank information $I_{\rm al}$ as unit. The bars summarize
the limits for many cells, with tree entries rounded.}\label{projection:mesh}
\end{figure}

\subsubsection*{Examples to keep in mind}
Aligned equal grids away from the seam satisfy $J/I\to1/2$,
so the two trees retain $\rho/2\simeq0.462214$.
Shift one grid by half a cell, ignoring a bounded number of
end cells. The two rankings then carry half the original
information. The two trees keep about $0.365088$ of this
\emph{new} amount. Divide each ordinary gap of the aligned
example into $k$ equal parts instead. In the successive limits
$n\to\infty$ then $k\to\infty$, the rank information relative
to the original is $k$, while that of the two trees relative to
the original rankings is $\rho((2/3)\log k+O(1))$.
Refining just the reflected gaps preserves both entries by
\eqref{projection:fine}. Section~\ref{projection:designs} gives the calculations.

The mechanisms are distinct. A reflected gap contributes through
an inverse square root of its early time. The tree sees that
singularity almost completely. An ordinary gap contributes
through an ordinary log-rate score, so the ordinary tree
emphasizes changes in overlap along the line. It can lose most
of the information on long constant runs. These effects concern
dependence between two lists at order $\sqrt{n/\log n}$.
The different fractions for dependence at a junction of a
\emph{single} list in \cite{resolution} concern a finer resolution.

For the effect of moving the grid, go directly to
Section~\ref{projection:designs}. We first prove the projection
formula. The ordinary factor comes from the covariances of the
conditional scores in Section~\ref{projection:ordinary}. The
folded factor comes from the contribution of early winners in
Section~\ref{projection:reflected}. Section~\ref{projection:likelihood}
explains why projecting the score suffices for optimal testing.

\subsection{The likelihood input and the score}\label{projection-s2}\label{projection:proxy}

Under the independent reference let $X_i,Y_j$ be independent
unit exponentials. Order the $X_i/a_i$ and $Y_j/d_j$
separately. Denote the chosen observations by $\cA,\cD$ and
their joint observation by $\cO$. Write
\[
 F_i=1-X_i,\qquad
 H_j=h_\alpha(Y_j),\qquad \alpha={\ell_b}^4/b .
\]
Use $h_\alpha$ of Section~\ref{mesh:coarseproof}, with an
independent unit exponential for centering. Then
\begin{equation}\label{projection:score}
 S=F^\top B H,\qquad
 S_\cO=\E[S\mid\cO]=
     \overline F^\top B\overline H,\qquad
 \overline F=\E[F\mid\cA],\quad\overline H=\E[H\mid\cD].
\end{equation}
In this projection argument all unmarked expectations and
projections use the independent reference.

\subsubsection*{The likelihood comparison needed for projection}

Use the centered $f_T$ of Section~\ref{mesh:coarseproof} for $T>2$.
It is bounded and Lipschitz and approaches $1-x$ in exponential
$L^2$. Our input for the Luce application is that the joint rankings
under the alternative are approximated in total variation by the
rankings under density
\begin{equation}\label{projection:row}
          \cL_T=\mathcal L_{B,T}
\end{equation}
of \eqref{mesh:rowlaw}, with error tending to zero as $n\to\infty$
then $T\to\infty$. This is Proposition~\ref{mesh:before}.

It uses the field, contact, void and tail estimates before
coarsening. The calibrated time maps preserve the orders except
on unfinished lists of vanishing probability. The projection
argument also applies to \eqref{projection:row} itself in these successive
limits.

The incidence bounds
$\sum_j r_{ij}\le a_i$, $\sum_i r_{ij}\le2d_j$ give
\begin{equation}\label{projection:norms}
 \|B\|_{\op}^2\le C/b,\quad
 \max_i\sum_j B_{ij}\le C/\sqrt b,\quad
 \|B\|_{\Fr}^2\le C\min(m_1,m_2)/b .
\end{equation}
For the first apply weighted Cauchy--Schwarz with weights
$r_{ij}/a_i$ and sum over $i$. In particular each row and
column has squared norm $O(1/b)$. The same bounds hold on
zeroing any entries. Each factor of \eqref{projection:row} differs from
one by $O_T({\ell_b}^{-2})$ and integrates to one conditionally on $Y$.
For two such products with perturbations $Z_i,\widetilde Z_i$
the squared Hellinger distance is at most
\begin{equation}\label{projection:hell}
                    C\sum_i\E(Z_i-\widetilde Z_i)^2
\end{equation}
for all large $n$, by conditioning on $Y$, using product
subadditivity and the lower bound on the factors.

The comparison in Appendix~\ref{proof:fragments} first trims $O(\log^2 n)$ sites
near the ends and seam. Only boundedly many rows and columns
change. Dropping their incidences in both products costs
$O_T({\ell_b}/b)$ in squared Hellinger distance by \eqref{projection:hell},
\eqref{projection:norms} and $\E H_j^2={\ell_b}+O(\log {\ell_b})$. Integrate out the
untouched standard variables of the dropped rows and columns
only after ordering. Those variables are independent of the
remaining tilt, so changing their priority rates costs at
most a constant times the sum of their relative changes,
$O((\log n)^2/b)$ in variation. This justifies the untrimmed
form \eqref{projection:row}. For the independent reference, changing
from nominal widths to site counts up to a common factor in
each list costs $O(N/b)=o(1)$ in variation by the same
exponential scaling estimate.

\subsubsection*{Rank projections}

For a list of weights $u_i$ and order $\pi$, conditional on
that order the successive waits are independent exponentials
of rates equal to the remaining weight sums. Thus the conditional
mean of the standardized priority at rank $k$ is
\begin{equation}\label{projection:rankmean}
  \widehat Z_{\pi(k)}=
   u_{\pi(k)}\sum_{t=1}^k
       \frac1{\sum_{l\ge t}u_{\pi(l)}}.
\end{equation}
For later use we give the error bounds. If $I$ stays bounded
below, both counts are comparable to $N$ by \eqref{projection:norms}.
Then
\begin{align}
 \sum_i\E|X_i-\widehat X_i|^2&=o(N),&
 \sum_j\E|H_j-h_\alpha(\widehat Y_j)|^2&=o(N {\ell_b}).             \label{projection:rankerror}
\end{align}
For $a_i\le K b$ sum conditional spacing variances using
remaining rate at least $\gamma b(m_1-t+1)$ to get
$O(K^2\log(m_1+1))$. The other coordinates cost $O(N/K)$
by contraction of the residual. For the second bound the first
$\lceil {\ell_b}^2\rceil$ ranks cost $O(b/{\ell_b}^2)$ by clipping.
From there to $m_2/2$ the remaining sums lie between constant
multiples of $n$. A sum of $k$ such independent waits has
relative error at most ${\ell_b}^{-1/4}$ except with probability
$2\exp(-c k/\sqrt {\ell_b})$, by applying
$-x-\log(1-x)\le Cx^2$ for $|x|\le1/2$ to the two exponential
moment bounds. Standardization preserves relative error and
$\widehat Y_{\pi(k)}\ge\gamma k/N$. Thus squared error off
the exceptional event is $O({\ell_b}^{-1/2}N/k)$, with clipping
only helping. Use $O(b/{\ell_b}^4)$ on the exception. For late
ranks use the first half of the waits to bound both arguments
below by a positive constant except with exponentially small
probability. The estimates give \eqref{projection:rankerror}. They also
hold for any larger clipping point and for $f_T$ in the first
bound at fixed $T$.

In a bilinear score a squared error on one list can be multiplied
by the squared operator norm of $B$ and the covariance norm
of the other centered vector. Those norms of the covariances
are at most one on the ordinary side and $O({\ell_b})$ on the reflected
side, also after conditional expectation. When using a
noncentered approximation, change one side only, leaving the
other side centered. In particular a ranked side has the same
leading score as a fully observed side. If $I\to0$ the original
score and its conditional means tend to zero in squared mean,
and \eqref{projection:hell} already gives vanishing distance.

\subsection{The ordinary side is a spatial energy}\label{projection-s3}\label{projection:ordinary}

Consider an exponential race with rates $a_i$ and keep the
ordered tree. For node $v$ write $I_v$ for its full subtree
interval and $A_v=\sum_{i\in I_v}a_i$.

Apply the independent race calculation of Theorem~\ref{mesh:probe}
to these rates, rescaling time by a common constant if needed.
Conditional on the tree the priority increments from parent to child
are independent exponentials of rates $A_v$, starting at zero for
the root. Thus
\begin{equation}\label{projection:mean}
 \overline F_i=1-a_i\sum_{v\succeq i}A_v^{-1},
\end{equation}
where $\succeq$ includes the node itself. The full rate score
for direction $u$ is $\sum u_i F_i$. Integration over a fixed
tree event gives the conditional score, hence
$\I_a(u)=u^\top G u$ for $G=\Cov(\overline F)$.

We derive the interval weights including the diagonal,
which controls the design bound. For a different use of the
same geometry in one list see \cite[Section~3.4]{resolution}.

\begin{lemma}\label{projection:prices}
For $i\le l$ put $a[i,l]=\sum_{i\le h\le l}a_h$.
With $A_I$ denoting the total weight in interval $I$,
\begin{align}
 G_{il}&=\ind_{\{i=l\}}-a_i a_l K_{il},&
 K_{il}&=\sum_{I\supset[i,l]}
 \frac{\PP(I\text{ is a subtree})}{A_I^2},
                 \qquad \tfrac13\le a[i,l]^2 K_{il}\le1 . \label{projection:price}
\end{align}
Here containment includes equality. The matrix $G$ has zero row
sums, absolute row sums at most two, and
\begin{equation}\label{projection:lap}
             \I_a(u)=\sum_{i<l} a_i a_l K_{il}(u_i-u_l)^2 .
\end{equation}
\end{lemma}
\begin{proof}
The residual covariance in $F$ given the tree uses exactly the
common waits of $i$ and $l$, which gives the formula. Scale
invariance gives zero row sums. Since $0\le G\le1$ in operator
order and the off-diagonals are nonpositive, the other matrix
claims follow.

For $I$ of mass $A$, let $u,v$ be the neighboring masses on
the two sides, using infinity for a missing neighbor.
The two neighbors must precede the minimum in $I$, so
\begin{equation}\label{projection:priceintegral}
 \PP(I\text{ is a subtree})
     =\int_0^\infty A e^{-At}(1-e^{-ut})(1-e^{-vt})\dd t.
\end{equation}
Write $a_*=a[i,l]$. On each side of $[i,l]$ round down to the
nearest cumulative exterior mass, starting at zero, by maps
$D_-,D_+$. For independent unit exponentials $X,Y,Z$, summing
\eqref{projection:priceintegral} over extensions and putting $X=a_* t$
gives
\[
 a_*^2 K_{il}=\E
 \frac{a_*}{a_*+D_-(a_*Y/X)+D_+(a_* Z/X)} .
\]
Indeed an extension of mass $q$ ending just before weight $u$
has conditional weight $e^{-qt}(1-e^{-ut})$.
Drop the two extensions for the upper bound and replace the
floors by their arguments for the lower bound
$\E[X/(X+Y+Z)]=1/3$.
\end{proof}

\begin{proof}[Proof of the inequalities in Theorem~\ref{projection:bounds}]
The diagonal entries of $G$ are at most $2/3$ and $B$ is
nonnegative. This gives the upper bound in \eqref{projection:sandwich}.

For the lower bound fix $K\ge1$. Partition the ordinary gaps
into consecutive blocks of mass at most $Kb$ and singleton
gaps heavier than this. A greedy partition has at most
$1+2N/K$ blocks since adjacent block masses sum to more
than $Kb$. The full tree determines the first winner in every
block. These root choices are independent. In a block of total
mass $A\le Kb$ the information in this single choice is
\[
   \min_z\sum_{i\text{ in block}}\frac{a_i}{A}(u_i-z)^2
      \ \ge\ \frac{\gamma}{K}\min_z
                           \sum_{i\text{ in block}}(u_i-z)^2 .
\]
Singletons contribute zero. Projecting away block constants
therefore gives
\[
 J\ge\frac{\gamma}{K}
  \left(I-{\ell_b}(1+2N/K)\|B\|_{\op}^2\right)
 \ge \frac{\gamma}{K}(I-C/N-C/K).
\]
Choose $K=2C/(I-C/N)$ when $I>C/N$, enlarging $C$ first
so $K\ge1$. For an empty list use $J=I=0$.

In the refinement case $BB^\top=\operatorname{diag}(1/a_i)/4$.
Thus the ordinary loss satisfies
\[
 \frac{4(I-J)}{{\ell_b}}=\sum_i a_i K_{ii}
        =\sum_I\frac{\PP(I\text{ is a subtree})}{A_I}.
\]
By \eqref{projection:priceintegral} an interval of mass $A$ contributes
$1/A-1/(A+u)-1/(A+v)+1/(A+u+v)$, omitting terms with
infinite denominators. Collect the coefficient of each reciprocal
interval mass. It is 1 for a singleton, $-1$ for two consecutive
gaps, and zero for every longer interval. This proves
\eqref{projection:fine} by $1/(x+y)\le(1/x+1/y)/4$.
The sharpness statements are proved in Section~\ref{projection:designs}.
\end{proof}

\subsection{The reflected side is a single constant}\label{projection-s4}\label{projection:reflected}

Set $D_{jl}=\E[\overline H_j\overline H_l]$ when the reflected
observation is a tree. The vector $Y'$ obtained by redrawing
all waits given the tree is conditionally independent of $Y$
with the same conditional law. Hence
\begin{equation}\label{projection:copy}
       D_{jl}=\E[h_\alpha(Y_j)h_\alpha(Y'_l)].
\end{equation}

\begin{lemma}[One final wait]\label{projection:off}
For any positive rates and $0<\alpha\le1$ we have
$|D_{jl}|\le C$ for $j\ne l$, with an absolute constant.
The subtree ratio $R_l=A_l/d_l$, using reflected masses, satisfies
$\PP(R_l\ge s)\le 4/s$ for $s\ge1$.
\end{lemma}
\begin{proof}
On the event $l\not\succeq j$, the subtree at $l$ excludes $j$.
If $A_l\ge s d_l$, one of the two subintervals from $l$ to a
subtree edge, including $l$, has mass at least $s d_l/2$.
On that side the shortest deterministic segment reaching this
mass must exist, exclude $j$, and have $l$ as its winner.
Conditional on $Y_j$ each such fixed segment has winning
probability at most $2/s$. This proves the conditional tail
bound on the indicated event. Without excluding $j$ it proves
the unconditional assertion.

Given the tree the last new wait alone gives
$\E[(Y'_l)^{-1/2}\mid\cD]\le\sqrt{\pi R_l}$. Thus the
expectation of $Y_j^{-1/2}(Y'_l)^{-1/2}$ on $l\not\succeq j$
is bounded by a constant using the conditional tail.
On the complementary event $j\not\succeq l$ since $j\ne l$.
Exchange the two draws and the two indices. The centering
constants are bounded by $\sqrt\pi$, which proves the claim.
\end{proof}

\begin{lemma}[Early reflected priorities]\label{projection:diagonal}
For the reflected lists in Section~\ref{projection:intro},
\begin{equation}\label{projection:diag}
           \sum_{j=1}^{m_2}|D_{jj}-\rho {\ell_b}|=o(N {\ell_b}).
\end{equation}
\end{lemma}
\begin{proof}
Each entry is $O({\ell_b})$ by contraction. It suffices by subsequences
to consider $m_2\asymp N$. Write $\nu_i=d_i/b\ge\gamma$,
so $\sum \nu_i\le N$. The priorities in scaled time are
$Y_i/\nu_i$. Conditional on $Y_j=y$, put $t=y/\nu_j$ and use
units making the original priority at $j$ equal to one. A
neighboring cell then has mass $t\nu_i$.

\emph{The local grid.}
Fix $0<\varepsilon<1/2$. Average over $j$ and
$z=-\log y/{\ell_b}\in[\varepsilon,1-\varepsilon]$ with uniform
measure. On every bounded mass interval on both sides of $j$
the mesh vanishes in probability and both ends of the list
recede. To see this, first restrict $\nu_j\le K$ at a cost
$O(1/K)$ in proportion. Only $C_K/y$ indices on either side
are needed for a fixed mass distance, so the end exceptions
are negligible. A cell of mass greater than $\eta$ must have
$\nu_i>\eta\gamma/y$. The integral in $z$ of the number of starts
spoiled by such cells, counting multiplicity, is at most
\[
    \frac{C_K}{{\ell_b}}\sum_i
      \int_{\eta\gamma/\nu_i}^{\infty}\frac{\dd y}{y^2}
       \le \frac{C_K N}{\eta\gamma {\ell_b}}.
\]
The central mass $y$ tends to zero. Let $K$ increase after the
limit. This averaging is essential for meshes with a few long
gaps.

\emph{The resampled priority.}
On any sequence with the stated local grid convergence,
the conditional ratio $Y'_j/y$ converges in law to the following
variable $U$. On each side use an independent unit intensity
Poisson process in distance and height, and locate the first
point below height one. Draw an exponential wait at the sum of
the two distances. Of the two points retain the one with
smaller height, take the larger height as the next level, and
extend on that side up to the first point below this new level.
Add the wait at the new total distance and repeat. All waits
are independent given the points.

This is the common-path construction of \cite{resolution} for
one vertex. For a direct coupling take a cell's height to be
the lowest Poisson point in its vertical strip. Nearest smaller
heights on each side limit the subtree, and the higher of
the two blockers is its parent. Thus the rules for finitely
many records stabilize almost surely on compact sets, since
there are finitely many points below one and each relevant
positive level has a blocker at finite distance. An ancestor
on one side with cell width $\Delta$ and far edge at distance
$r$ must win all cells from that side up to itself. Its
probability is at most $\Delta/r$ and its wait has mean at
most $1/r$. The sum beyond $M$ is at most $2/M$ per side by
integrating $r^{-2}$ and allowing one crossing cell. In the
Poisson limit the record intensity is at most
$\int_0^1 e^{-r u}\dd u\le 1/r$ per unit distance, giving
the same control. This proves the claimed convergence.

To pass to inverse moments, the expected scaled subtree mass
$t A_j/b$ given $Y_j=y$ is at most $y+2$. Indeed the two
outward masses of cells all exceeding height one are bounded
by the distances to the first points below one. Here $A_j$ is
in the original site units. Retaining the final wait and using
concavity gives for $1/2<q<1$
\[
 \E[(Y'_j/y)^{-q}\mid Y_j=y]\le
                 \Gamma(1-q)(y+2)^q .
\]
Consequently, on the above log band,
$\E[\max(\alpha/y,Y'_j/y)^{-1/2}\mid Y_j=y]$
tends in averaged absolute deviation to $\E U^{-1/2}$.
Indeed $\alpha/y\to0$ uniformly, and from any subsequence
we may extract almost sure local mesh convergence on all
integer boxes for the random index and $z$. Apply uniform
integrability, then bounded convergence in those variables.

In \eqref{projection:copy} the centering costs $O(1)$ on the diagonal.
The portion $y<\alpha$ costs at most one before centering.
For $y\ge\alpha$ the raw integrand against $\dd y/y$ is
$e^{-y}$ times the conditional expectation just discussed.
It is bounded by $C e^{-y}\sqrt{y+2}$. Thus the two
omitted ends cost $O(1+\varepsilon {\ell_b})$ per label. On the
band $e^{-y}=1+o(1)$ and $\dd y/y$ gives ${\ell_b}\dd z$ in
reverse order. Letting $\varepsilon\downarrow0$ proves
\eqref{projection:diag} with $\E U^{-1/2}$ in place of $\rho$.

\emph{Evaluation of the constant.}
For initial height $x>0$ the path has law $xU$ by scaling.
The first total mass $s$ has density $x^2s e^{-sx}$.
Given $s,x$ let $G(s,x)$ be the Laplace transform of the path
sum at $q'>0$. The new level $v$ is the maximum of two
independent uniforms on $[0,x]$. Conditional on $v$, the
retained height and the new one are independent uniforms on
$[0,v]$, and the mass increment is exponential of rate $v$.
The first two conditional mean waits are at most $1/s$ each.
At each later step the two most recent added masses dominate
a sum of two independent exponentials of the preceding level's
rate, conditionally on the levels. Their reciprocal has mean
at most that preceding level. Since each level contracts in
mean by $2/3$, the expected sum is bounded by $2/s+2x$.

Fix $p>0$ and put $H_*(s)=\int_0^\infty x^2 e^{-(s+p)x}
G(s,x)\dd x$. First-step conditioning gives
\[
 G(s,x)=\frac{s}{s+q'}\int_0^x\frac{2v}{x^2}
               \int_0^\infty v e^{-v y}G(s+y,v)\dd y\dd v.
\]
Integrating in $x$ first yields
\[
 H_*(s)=\frac{2s}{(s+p)(s+q')}\int_s^\infty H_*(r)\dd r ,
 \qquad s^3 H_*(s)\to2 .
\]
The limit follows by $x=z/s$ and the mean bound. Hence
$\int_s^\infty H_*(r)\dd r=M_{p,q'}(s)^{-2}$ where
\[
 \log M_{p,q'}(s)=
 \frac{p\log(s+p)-q'\log(s+q')}{p-q'}
\]
with the value at equality given by continuity. Indeed
$M'/M=s/((s+p)(s+q'))$ and $M(s)/s\to1$.
Integrate $\E e^{-q'x U}$ against $e^{-p x}\dd x$.
Using the density of the starting mass gives
\begin{equation}\label{projection:singlepath}
 \E\frac1{p+q'U}
  =\int_0^\infty s H_*(s)\dd s
  =\int_0^\infty M_{p,q'}(s)^{-2}\dd s
  =\frac{1-pq'/M_{p,q'}(0)^2}{p+q'} .
\end{equation}
The last primitive is $(s+p)(s+q')/((p+q')M_{p,q'}(s)^2)$.
Now use $u^{-1/2}=\pi^{-1}\int_0^\infty
p^{-1/2}(p+u)^{-1}\dd p$ at $q'=1$ and put $p=e^x$.
This proves \eqref{projection:rho} and the lemma.
\end{proof}

\begin{corollary}\label{projection:variance}
For the observations of Theorem~\ref{projection:main},
$\E S_\cO^2=V+o(1)$.
\end{corollary}
\begin{proof}
For ranked sides first retain the full exponential variables
using \eqref{projection:rankerror} or the small-information bound.
Write $G_0=G$ for an ordinary tree and $G_0$ equal to the
identity otherwise. For reflected full data the covariance
is $({\ell_b}+O(\log {\ell_b}))$ times the identity. For a reflected tree
the variance of the score is
$\tr(B^\top G_0 B D)$. The diagonal entries of
$B^\top G_0 B$ are $O(1/b)$, so Lemma~\ref{projection:diagonal} gives
the claimed leading term. By nonnegativity of $B$, its
row-sum bound and the absolute row sums of $G_0$,
\[
            \sum_{j,l}|(B^\top G_0 B)_{jl}|\le C N/b=o(1).
\]
Lemma~\ref{projection:off} controls the entire off-diagonal remainder.
\end{proof}

\subsection{Projecting the likelihood}\label{projection-s5}\label{projection:likelihood}

We show Theorem~\ref{projection:main} apart from the linear implementation.
A variance calculation would leave open additional information
in a nonlinear part of the likelihood. We show that the projected
score accounts for that part to the required order.

\subsubsection*{Localizing the contacts}

Fix $T$, a large $K$ and $0<\delta<1/4$. Remove incidences at
gaps of either type longer than $K b$, keeping all vertices in
the observations. There are $O(N/K)$ such gaps, so the loss
in summed squared row perturbations is $O(1/K)$ by
\eqref{projection:norms}. Replace $\alpha$ by $\alpha_\delta=b^{-1+\delta}$
in the centered weights. The additional squared cost is
$O(\delta)+o(1)$ by integrating the squared difference on
$[0,\alpha_\delta]$ and applying \eqref{projection:norms}. All these
costs bound mean-square changes of the linear score by row
orthogonality. They bound squared Hellinger changes of the
conditional products by \eqref{projection:hell}.

In the half interval of site indices make consecutive boxes
of width $b q$ with a final possible remainder, where
\[
          q=\lfloor b^{1-\delta/2}\rfloor,\qquad
          D_0=\lceil b^{1-3\delta/4}\rceil .
\]
Use their reflected copies on the second half of the ordinary
list. Make any gap crossing the seam or a box boundary a
singleton block with all incidences removed. The remaining
gaps wholly within each box on each side form a consecutive
block of their list. Remove incidences also at the first and
last $D_0$ gaps of each such block. At most
$O((1+N/q)(1+D_0))=o(N)$ gaps are affected. The squared
costs again vanish. Keeping the isolated vertices as blocks
ensures the entire list is covered. Each remaining group
consists of at most two ordinary blocks and the corresponding
reflected block. Different groups are independent under the
reference. Each group contains $O(q)$ gaps. A retained gap has
boundedly many contacts, depending on $K,\gamma$, since the
opposite intervals have length at least $\gamma b$.

Write $B'$ for the retained matrix, $F'_i=f_T(X_i)$,
$H'_j=h_{\alpha_\delta}(Y_j)$, and let
\[
 W_i=F'_i (B'H')_i,\quad Z=\sum_i W_i,\quad
 \mathcal L'=\prod_i(1+W_i).
\]
Use the terms \emph{fixed restrictions} and \emph{removing the
restrictions} for, respectively, fixing $T,K,\delta$ as
$n\to\infty$ and subsequently taking $T,K$ arbitrarily large
and $\delta$ arbitrarily small. In particular
\begin{equation}\label{projection:restrict}
 \|S-Z\|_2^2\le C(\|1-X-f_T(X)\|_2^2+K^{-1}+\delta)+o(1),
\end{equation}
with $X$ a unit exponential. The law on observations under
$\mathcal L'$ approaches the alternative in variation on
removing the restrictions.

\subsubsection*{How much can a boundary reveal?}

For now allow full priority data on every side that is to be
ranked. On each tree side let $\cF_0$ reveal the separate
block trees and let $\cF_+$ also reveal priority times on both
boundary paths of each block, the records from its two ends.
Include the full sides in both fields. If $\cF$ keeps the
whole tree on each tree side and the full data on other sides,
\[
                      \cF_0\subseteq\cF\subseteq\cF_+ .
\]
Indeed a crossing interval uses a suffix, a prefix and possibly
entire blocks. Redraw just the waits on the boundary paths, once
per distinct vertex, given the block trees. These paths contain
all their ancestors, so the new data conditional on $\cF_+$
have the distribution of the original data given $\cF_0$.

At a retained node the changed waits form an initial segment
of its path. In units $b$ times the priority, the last vertex
of that segment has time bounded by the minimum among the $D_0$
extreme vertices of one end. This is because its subtree reaches
that end and contains the retained vertex. The same statement
holds after resampling. All scaled rates are at least $\gamma$.
Thus except with probability $O(b^{-20})$ the change in each
retained standardized variable is bounded by
$\varepsilon=C_K {\ell_b}/D_0$. The two copies separately have the
original reference law, so a union bound suffices. In
particular $\varepsilon=o(\alpha_\delta)$.

Change one list at a time. The expected squared change of each
retained $F'_i$ is $O_T(\varepsilon^2)+O_T(b^{-20})$.
That of each $H'_j$ is
$O(\varepsilon^2/\alpha_\delta^2)+O(b^{-20}/\alpha_\delta)$
by the derivative bound
$C\max(\alpha_\delta,y)^{-3/2}$ and integration in the
original exponential variable. The unchanged list is always
independent of the coupling. Use its covariance bound and
$\|B'\|_{\op}^2=O(1/b)$ to see that the resampled $Z$ differs
in squared mean by $o(1)$ at fixed restrictions.

The row terms are centered and orthogonal, and
$\xi=\max_i\|W_i\|_\infty=O_T(b^{-\delta/2})$.
They have a dependency graph of bounded degree, joining rows
sharing a retained reflected gap. Hence $\sum_i W_i^2$
differs from its expectation by $o(1)$ in squared mean,
since the variance is at most $C_K\xi^2\sum_i\E W_i^2=o(1)$.
Taylor expansion gives
$\log\mathcal L'=Z-\E Z^2/2+o_{\Pr}(1)$.
Coloring the graph with a bounded number of colors and using
H\"older on the color classes gives $\E e^{pZ}\le
\exp(C_{p,K,T}\E Z^2)$ for any fixed $p>0$. Indeed within
each class the variables are independent and centered and
their size tends uniformly to zero. Thus the two likelihoods
differ in $L^1$ by $o(1)$. Conditioning the coupling yields
\begin{equation}\label{projection:sandwichcoupling}
 \|\E(Z\mid\cF)-\E(Z\mid\cF_0)\|_2=o(1),\qquad
 \|\E(\mathcal L'\mid\cF)-\E(\mathcal L'\mid\cF_0)\|_1=o(1).
\end{equation}

\subsubsection*{Independent groups}

Use subscript $g$ for the restrictions of $Z,\mathcal L'$ to
one group, $v_g=\E Z_g^2$ and $Q_g=\sum_{i\in g} W_i^2$.
Then $\sum v_g=O(1)$ and $\max v_g=O(q {\ell_b}/b)=o(1)$ by
\eqref{projection:norms}. The coloring argument on each group gives
\[
 \E Z_g^4+\E Q_g^2\le C(v_g^2+\xi^2 v_g),\qquad
 \E e^{3Z_g}\le \exp(C v_g).
\]
For the fourth moment sum the independent fourth-moment bound
over a fixed number of colors, using the fourth power of a sum
bound. For $Q_g$ use the variance estimate above.
Consequently
\begin{equation}\label{projection:linear}
                  \sum_g\E(\mathcal L'_g-1-Z_g)^2=o(1).
\end{equation}
For $Z_g\le M$ use $e^{Z_g-2Q_g}\le\mathcal L'_g\le e^{Z_g}$
to bound the squared error by $C_M(Z_g^4+Q_g^2)$.
For $Z_g>M>1$ use $C e^{-M}(e^{3Z_g}-1-3Z_g)$.
Sum and then send $M$ to infinity.

Put $P_g=\E[Z_g\mid\cF_0]$, $v_0=\sum_g \E P_g^2$.
The projected remainders in \eqref{projection:linear} are independent
and centered, so their sum tends to zero in squared mean and
the sum of their squares tends to zero in probability.
Also $\sum_g\E P_g^4=o(1)$ by Jensen. Each projected
likelihood factor is positive. Expanding the logarithm of
their product gives
\begin{equation}\label{projection:LAN}
      \log\E[\mathcal L'\mid\cF_0]
          =\sum_g P_g-v_0/2+o_{\Pr}(1).
\end{equation}
Along any subsequence with $v_0$ convergent, the sum has the
centered normal limit of that variance by Lyapunov's theorem
or tends to zero in squared mean when the variance vanishes.
The mean-one likelihoods have mean-one lognormal limits and
hence are uniformly integrable.

\subsubsection*{Returning to the actual observations}

On subsequences with $I$ staying positive, \eqref{projection:rankerror}
first applied to $F',H'$ gives
$\|\E[Z\mid\cF]-\E[Z\mid\cO]\|_2=o(1)$.
The two lists project independently. The covariance bound on
the opposite side applies also to a projection, with
\eqref{projection:norms} for $B'$. In conjunction with
\eqref{projection:sandwichcoupling}, the sum in \eqref{projection:LAN} is thus within
$o(1)$ in $L^2$ of the observable $P'=\E[Z\mid\cO]$.
If $I\to0$, the whole linear score has vanishing variance.

Here are details of the limiting likelihood argument. Let
$g_M(s,v)=\min(M,\exp(s-v/2))$ and let $\Lambda$ denote the
true alternative density on observations against the independent
reference. For fixed $M$ this function is bounded and Lipschitz.
At fixed restrictions, on a subsequence $v_0\to v_*$,
\eqref{projection:LAN} gives
\[
 \limsup_n \|\E[\mathcal L'\mid\cO]-g_M(P',v_0)\|_1
       \le \E(\exp(\sqrt{v_*}Z_0-v_*/2)-M)_+,
                    \qquad Z_0\sim\Normal(0,1).
\]
Indeed \eqref{projection:LAN} implies that the truncations at $M$ of
the projected likelihood and of $\exp(\sum_g P_g-v_0/2)$
differ by $o(1)$ in $L^1$. The discarded mass converges to the
right side by uniform integrability. Apply
\eqref{projection:sandwichcoupling} to go through $\cF$, then condition
on $\cO\subseteq\cF$. The bound on the right is $O(1/M)$
uniformly since $v_0$ is bounded independently of the
restrictions. The variance estimate in Corollary~\ref{projection:variance},
\eqref{projection:restrict} and the $L^2$ approximations show that
$\|P'-S_\cO\|_2+|v_0-V|$ vanishes on removing restrictions.
Thus for $V\to v$ the null law of $S_\cO$ tends to
$\Normal(0,v)$, by testing bounded Lipschitz functions and
taking further convergent subsequences at fixed restrictions.
Likewise the comparison in variation and the last display give
\begin{equation}\label{projection:trunc}
      \lim_{M\to\infty}\limsup_n
          \|\Lambda-g_M(S_\cO,V)\|_1=0 .
\end{equation}
In these arguments one may always pass to subsequences where
$I$ converges. This includes $I\to0$ by the small-information
bound.

Weighting the limiting normal by its exponential tilt proves
the stated alternative law. Using $(\Lambda-1)_+$ instead
proves \eqref{projection:profile}. Equation \eqref{projection:trunc} gives contiguity
of the alternative to the reference, and for $v>0$ the two
normal limits give the threshold assertion. This proves the
statistical part of Theorem~\ref{projection:main}.

\FloatBarrier
\section{Alignment, resolution and the cost of a test}\label{sec-7}

\subsection{How alignment changes the answer}\label{projection-s6}\label{projection:designs}

All the examples use an interval of length comparable to $n$
in one open half. Take a whole number of periods in it. Integer
endpoints can be used throughout. A grid of width asymptotic
to $b$ can, for example, have width $k\lceil b/k\rceil$
when it must divide into $k$ parts. Throughout, take $n$ to
infinity first at each fixed design, including each fixed $k$.

\subsubsection*{Translation and refinement}

For equal ordinary cells the limiting diagonal in the interior
is $1/2$ and the entry at distance $r\ge1$ is $-C_r$, where
\begin{equation}\label{projection:lag}
 C_r=\sum_{m>r}\frac{2(m-r)}{m^2(m+1)(m+2)},\quad
 C_1=\frac74-\frac{\pi^2}{6},\quad
 \sum_{r\ge1}C_r=\frac14.
\end{equation}
Indeed the floor representation of Lemma~\ref{projection:prices} gives
the infinite-list limit by bounded convergence as both ends
recede. Each interval of length $m$ has subtree probability
$2/((m+1)(m+2))$ by \eqref{projection:priceintegral} and there are
$m-r$ of them containing the pair. The diagonal follows also
by averaging, using \eqref{projection:fine}. The row sums vanish in
the limit by the summable bound $1/(1+r)^2$ in \eqref{projection:price}.
For $r=1$ the summand is $R(m)-R(m+1)-1/m^2$ with
$R(m)=5/(2m)-3/(2(m+1))$, including the zero term at one.
This gives \eqref{projection:lag}.

Start with the same grid of width asymptotic to $b$ in both
lists, and use the original rank information $I_{\rm al}$ as unit.
Shift one grid by a fraction $\theta\in[0,1]$ of a cell.
Apart from end effects each overlap column now has two
consecutive entries proportional to $\theta,1-\theta$.
By \eqref{projection:lag},
\[
 \frac I{I_{\rm al}}\to \theta^2+(1-\theta)^2,\qquad
 \frac J{I_{\rm al}}\to \frac{\theta^2+(1-\theta)^2}2
                         -2\theta(1-\theta)C_1.
\]
Rounding a shift to a whole site changes neither limit.
At half shift the fraction of the \emph{shifted} rank information
retained by two trees is $\rho(1/2-C_1)$. The fraction relative
to the original rankings is half as large.

Now keep the reflected gaps fixed and divide every ordinary
cell into $k$ equal parts. In each column the original entry
is repeated $k$ times. We get $I/I_{\rm al}=k$ and
\begin{align}
 \frac{J}{I_{\rm al}}\ \longrightarrow\ %
 H_k^*&=\frac{k}{2}-2\sum_{1\le r<k}(k-r)C_r
            =2\sum_{r\ge1}\min(k,r)C_r \label{projection:runslaw}\\
       &=\frac23\left(\log k+\gamma_{\rm E}-\frac5{12}\right)
                      +\frac1{2k}+O(k^{-2}),\nonumber
\end{align}
where $\gamma_{\rm E}$ is Euler's constant. In particular
each doubling eventually buys only $(2/3)\log 2$ units of
ordinary-tree information when reflected ranks are kept.

To see the constant, insert \eqref{projection:lag} in \eqref{projection:runslaw}
and sum first in $r$. With $p(t)=t^3-t$ this gives
\[
   H_k^*=\frac23\sum_{m\ge1}
        \frac{p(m)-p((m-k)_+)}{m^2(m+1)(m+2)} .
\]
Before the factor $2/3$, the first $k$ terms sum to
$\sum_{m\le k}1/m+3/(2(k+1))+3/(2(k+2))-9/4$.
For $m>k$ expand the rational summand in
$1/m^2,1/m,1/(m+1),1/(m+2)$. The first coefficient is
$(k^3-k)/2$, the last two are $k(k+1)(k+2)$ and
$-k(k^2+6k+11)/4$, and the three simple-pole coefficients
sum to zero. Telescoping gives
\begin{equation}\label{projection:exactrun}
 H_k^*=\frac23\left(\sum_{m=1}^k\frac1m-\frac{k^2}2+\frac{k}4+
   \frac{k^3-k}2\left(\frac{\pi^2}6-\sum_{m=1}^k\frac1{m^2}\right)
                 \right).
\end{equation}
Now use the harmonic sum expansion through $1/(2k)$
and $\sum_{m>k}m^{-2}=k^{-1}-(2k^2)^{-1}+(6k^3)^{-1}
+O(k^{-5})$ by Euler--Maclaurin. This proves the expansion.
The exact gains are positive and strictly decreasing since
$H_{k+1}^*-H_k^*=2\sum_{r>k}C_r$. Refining only the reflected side leaves $I,J$
unchanged by \eqref{projection:fine}. These statements take no joint
limit in $n,k$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\footnotesize,text=ink]
\begin{scope}[shift={(0cm,0cm)}]
\node[anchor=west,font=\small\bfseries] at (-.08,3.56) {Ordinary tree, reflected ranks};
\node[anchor=north] at (2.94,-.48) {Ordinary subdivisions $k$};
\begin{scope}[x=0.58700000cm,y=0.62000000cm,shift={(0,0)}]
\draw[ink!50](0,0)--++(0,-2pt) node[below,text=ink] {$1$};
\draw[ink!50](2,0)--++(0,-2pt) node[below,text=ink] {$4$};
\draw[ink!50](4,0)--++(0,-2pt) node[below,text=ink] {$16$};
\draw[ink!50](6,0)--++(0,-2pt) node[below,text=ink] {$64$};
\draw[ink!50](8,0)--++(0,-2pt) node[below,text=ink] {$256$};
\draw[ink!50](10,0)--++(0,-2pt) node[below,text=ink] {$1024$};
\draw[ink!15](0,0) node[left,text=ink] {$0$}--(10,0);
\draw[ink!15](0,1) node[left,text=ink] {$1$}--(10,1);
\draw[ink!15](0,2) node[left,text=ink] {$2$}--(10,2);
\draw[ink!15](0,3) node[left,text=ink] {$3$}--(10,3);
\draw[ink!15](0,4) node[left,text=ink] {$4$}--(10,4);
\draw[ink!15](0,5) node[left,text=ink] {$5$}--(10,5);
\draw[ink!70] (0,5)--(0,0)--(10,0);
\draw[jade,line width=.92pt,line join=round] plot[mark=*,mark size=1.15pt] coordinates {(0,0.5) (1,0.7898681) (2,1.148681) (3,1.553923) (4,1.986198) (5,2.433029) (6,2.887404) (7,3.345618) (8,3.805769) (9,4.266892) (10,4.728502)};\node[text=jade] at (2.4,2.75) {$H_k^*$};
\end{scope}
\end{scope}
\begin{scope}[shift={(7.65cm,0cm)}]
\node[anchor=west,font=\small\bfseries] at (-.08,3.56) {Gain from a doubling};
\node[anchor=north] at (2.94,-.48) {Initial subdivisions $k$};
\begin{scope}[x=0.65222222cm,y=12.40000000cm,shift={(0,-0.25)}]
\draw[ink!50](0,0.25)--++(0,-2pt) node[below,text=ink] {$1$};
\draw[ink!50](2,0.25)--++(0,-2pt) node[below,text=ink] {$4$};
\draw[ink!50](4,0.25)--++(0,-2pt) node[below,text=ink] {$16$};
\draw[ink!50](6,0.25)--++(0,-2pt) node[below,text=ink] {$64$};
\draw[ink!50](8,0.25)--++(0,-2pt) node[below,text=ink] {$256$};
\draw[ink!50](9,0.25)--++(0,-2pt) node[below,text=ink] {$512$};
\draw[ink!15](0,0.25) node[left,text=ink] {$0.25$}--(9,0.25);
\draw[ink!15](0,0.3) node[left,text=ink] {$0.3$}--(9,0.3);
\draw[ink!15](0,0.35) node[left,text=ink] {$0.35$}--(9,0.35);
\draw[ink!15](0,0.4) node[left,text=ink] {$0.4$}--(9,0.4);
\draw[ink!15](0,0.45) node[left,text=ink] {$0.45$}--(9,0.45);
\draw[ink!15](0,0.5) node[left,text=ink] {$0.5$}--(9,0.5);
\draw[ink!70] (0,0.5)--(0,0.25)--(9,0.25);
\draw[brick,dashed,line width=.92pt,line join=round] plot coordinates {(0,0.4620981) (9,0.4620981)};\node[text=brick] at (2.1,.48) {$(2/3)\log 2$};\draw[ink,line width=.92pt,line join=round] plot[mark=*,mark size=1.15pt] coordinates {(0,0.2898681) (1,0.3588132) (2,0.4052419) (3,0.4322749) (4,0.4468308) (5,0.4543751) (6,0.4582142) (7,0.4601506) (8,0.461123) (9,0.4616102)};\node[text=ink] at (5.65,.351) {$H_{2k}^*-H_k^*$};
\end{scope}
\end{scope}
\end{tikzpicture}
\caption{Leave each reflected gap whole and divide the ordinary
grid. Dots show the limiting energy in units of the original
rank information and its successive increments, from
\eqref{projection:exactrun}. The horizontal axes are logarithmic. Multiply
both vertical scales by $\rho$ for two trees.}\label{projection:runs}
\end{figure}

\subsubsection*{Two sharpness constructions}

\begin{proof}[Completion of the proof of Theorem~\ref{projection:bounds}]
Measure lengths in units of $b$ and contributions to $I,J$
in units of ${\ell_b}/(4b)$. First repeat $k$ ordinary cells of
length one followed by one of length $k$. Use two reflected
cells of length $k$ per period, aligned with the run and
the single large cell. Both lists meet a common spacing
condition with a constant independent of $k$. Each period
contributes $(k+1)/k$ to the rank sum. To the tree sum it
contributes $1/k$ times the sum of the energies of the two
indicators, one for the run and one for the large cell.

The large cell has energy at most one. For the run use
\eqref{projection:lap} and \eqref{projection:price}. A cell at distance $x$ from
one end, counting itself, sees across that end at most
\[
     \frac{k}{(x+k)^2}+\int_k^\infty\frac{\dd t}{(x+t)^2}
                 \le 2/k .
\]
Indeed the first outside cell has mass $k$ if present,
and the remaining terms are right sums. Sum over both ends
and the run. There are order $N/k$ periods, so in the
original units $I\asymp 1/k$ and $J=O(1/k^2)$ in the
successive limits. The reverse order follows from
\eqref{projection:sandwich}.

For the other extreme mark ordinary cells of length $k$.
Between successive marked cells put $k^2$ unit cells, one
cell of length $k^5$, and another $k^2$ unit cells. Start
and end with marked cells. Use exactly one reflected cell
per marked cell and one per intervening region. The spacing
constant can now depend on $k$. Each marked column contributes
$1/k$ to the rank sum and $G_{ii}/k$ to the tree sum.
Each intervening column contributes $(2k^2+1)/(2k^2+k^5)$
to the rank sum and a nonnegative amount to the tree sum.
The two end columns are negligible for fixed $k$.

For the interior marked cells, divide the floor representation
of $a_i^2 K_{ii}$ by the common length scale $a_i$ inside its
fraction. Each exterior floor now has mesh $1/k$ out to
distance $k$. At each fixed pair of finite arguments the
floors tend to the identity, uniformly in the location of the
interior marked cell. By bounded convergence $a_i^2 K_{ii}$
tends to $1/3$ and $G_{ii}$ tends to $2/3$. Thus the ratios
$J/I$ approach $2/3$ over this family. This example also
illustrates why the factor $1/2$ in \eqref{projection:fine} needs its
alignment hypothesis.
\end{proof}

\subsection{A test using linear work}\label{projection-s7}\label{projection:algorithm}

Here is a way to use the profile without computing a dense
Fisher matrix or even all the common-path integrals. We count
real arithmetic and elementary functions at unit cost. Work
bounds include the evaluation of the threshold. The trees and
probe lists are supplied, ordered from left to right. On a
vanishing-probability event the test may use any fixed decision.
We flag this event explicitly.

\subsubsection*{An observable threshold}

Use $I$ for an ordinary ranking. For an ordinary tree use
\begin{equation}\label{projection:plug}
                  \widehat J={\ell_b}\,\|B^\top\overline F\|^2 .
\end{equation}
Multiply the chosen quantity by $\rho$ for a reflected tree
and by one for a reflected ranking to obtain $\widehat V$.

\begin{lemma}\label{projection:concentration}
Under either hypothesis $\widehat V-V\to0$ in probability.
\end{lemma}
\begin{proof}
It suffices by contiguity to work under the reference. The
expectation of \eqref{projection:plug} is exactly $J$. Use the matrix
$B'$ of Section~\ref{projection:likelihood} for a fixed $\delta$.
The squared mean error in the vector
$\sqrt {\ell_b} B^\top\overline F$ on changing $B$ to $B'$ is at
most ${\ell_b}\|B-B'\|_{\Fr}^2=O(1/K)+o(1)$ by contraction.
Use the same boundary coupling on the ordinary side to
replace global by block projections on the retained indices.
The sum of squared errors in these coordinates is
$O(N\varepsilon^2)+o(1)$ in expectation. Indeed we can
condition the coupled difference on the whole tree, and
on the exceptional event use Cauchy--Schwarz and bounded
fourth moments of the original and redrawn variables.
Multiplication by ${\ell_b}\|B'\|_{\op}^2$ makes this cost $o(1)$.
Thus these replacements change the squared norm by a vanishing
amount in $L^1$ as $K$ increases after $n$.

For the block version the squared norm is a sum of independent
contributions. A group of $q_g$ ordinary vertices contributes
a variable with second moment at most $C {\ell_b}^2 q_g^2/b^2$ by
\eqref{projection:norms}, Jensen and $\E\|F_g\|^4=O(q_g^2)$.
Summing gives $O({\ell_b}^2 q N/b^2)=o(1)$. This proves the
concentration assertion.
\end{proof}

\subsubsection*{Replacing the singular conditional moment}

Use \eqref{projection:mean} or \eqref{projection:rankmean} for the ordinary component
and $\widehat Y_j^{-1/2}-\sqrt\pi$ for a reflected ranking.
For a finite example take $n=11{,}881$ with both probe lists
$200+334i$, $0\le i\le16$. Here $b=334$ and
$\alpha\simeq3.41428$ exceeds the largest spacing mean,
$\sum_{k=1}^{16}1/k\simeq3.38073$. Thus
$h_\alpha(\widehat Y_j)$ would be constant at every rank.
Since $B$ is a scalar multiple of the identity and
$\sum_i(1-\widehat X_i)=0$, that choice gives zero for
every pair of rankings. Conditioning $h_\alpha(Y_j)$ itself
as in \eqref{mesh:observable} avoids the tie, as does the fast
choice above. Their scores for identical orders are about
$0.00187$ and $0.24380$, respectively. For opposite orders
they are about $-0.00077$ and $-0.34170$. A finite test
requires its own null calibration.

For a reflected tree replace $h_\alpha(Y_j)$ before projection by
\[
     (Y_j+1/b)^{-1/2}-c_b,\qquad
     c_b=\sqrt\pi\,e^{1/b}\operatorname{erfc}(1/\sqrt b).
\]
The centering follows by integration. The squared cost per
coordinate is $O(1+\log {\ell_b})$, also after projection. Below
$\alpha$ integrate $2/(y+1/b)+2/\alpha$. Above $\alpha$
integrate $C b^{-2}y^{-3}$. All the following estimates
concern the centered vector.

Write $A_v$ for reflected subtree masses, $R_j=A_j/d_j$
as in Lemma~\ref{projection:off}, and $r=\lceil\sqrt {\ell_b}\rceil$. Retain
only nodes with $R_j\ge (r/4)^5$, setting the remaining
centered entries to zero. If the number retained exceeds
$512m_2/r^3$ flag the fallback and stop. By Lemma~\ref{projection:off}
and Markov's inequality its probability is $O(r^{-2})$ under
the reference. By contiguity it also vanishes under the
alternative. We first bound approximation errors when carrying
out the computation regardless of this cap.

For every node the conditional raw moment is at most
$\sqrt{\pi R_j}$ by its final wait. Thus the expected squared
cost per node, counting zero cost on retention,
is $O(1+\log r)$ by the tail bound. Also $\E R_j\le C {\ell_b}$
since $R_j\le N/\gamma$. At retained $j$ keep only the last
$r$ waits, including its own, in the conditional sum
$Y_j=\sum_{v\succeq j} d_j Z_v/A_v$ with independent unit
exponentials $Z_v$. Let $v\succeq_r j$ mean an ancestor at
distance \emph{at least} $r$. The squared error in the
conditional moment is at most
\begin{equation}\label{projection:omit}
             4R_j\sum_{v\succeq_r j} A_j/A_v .
\end{equation}
Indeed, given a missing sum $u$, integrate against the last
wait with density bounded by $R_j$. Positive common shifts
only reduce the difference. Use
$\int_0^\infty(x^{-1/2}-(x+u)^{-1/2})\dd x=2\sqrt u$
and Jensen, with $\E[u\mid\cD]=\sum_{v\succeq_r j}d_j/A_v$.

We show why \eqref{projection:omit} is small even for irregular meshes.
At a split of total mass $A$ draw a uniform point in the
interval of mass $A$ and remove its cell. This selects the
winner with the correct probability. The squared daughter
masses sum in expectation to at most
$A^2\int_0^1(x^2+(1-x)^2)\dd x=2A^2/3$.
Conditioning just as a subtree interval is formed, the
expected sum of squared descendant masses from distance $r$
onward is at most $3(2/3)^r A^2$. Interchange the two sums
in \eqref{projection:omit} and use $d_j\ge\gamma b$. The expected total
is bounded by
\[
   \frac Cb(2/3)^r\,\E\sum_v A_v
                   \le C(2/3)^r N {\ell_b} .
\]
Indeed at depth $l$ the expected total mass is bounded both
by $n$ and, by Cauchy--Schwarz, by
$n\sqrt{m_2(2/3)^l}$. Sum the smaller bound over depths.

\subsubsection*{A positive quadrature}

Let $P_j$ contain the retained waits on the path to $j$,
including intervening ancestors even if their own entries
are discarded. The truncated raw moment is
\begin{equation}\label{projection:quad}
 \sqrt{R_j/\pi}\int_\R
        e^{x/2-R_j e^x/b}
          \prod_{v\in P_j}(1+e^x A_j/A_v)^{-1}\dd x .
\end{equation}
Apply the Laplace integral for the inverse square root with
variable $R_j e^x$ and use the exponential transforms.
Use midpoints on $[-r,r]$ at mesh $1/r$. The integrand
inside the integral is log concave and bounded by
$e^{-|x|/2}$ from the factor $v=j$. Its total variation as
a function is at most two. Thus the absolute error is at most
\begin{equation}\label{projection:quadbound}
        \sqrt{R_j/\pi}\,(2/r+4e^{-r/2}).
\end{equation}
Subtract $c_b$ after quadrature. The expected total squared
quadrature error is $O(m_2 {\ell_b}/r^2)$.

Use these components in \eqref{projection:score}. Prior to the fallback
the expected squared score error for a reflected tree is bounded by
\[
    C\left(\frac{1+\log {\ell_b}}{{\ell_b}}+(2/3)^r+\frac1{r^2}\right).
\]
This follows from the summed errors using the independent
ordinary covariance bound, $\|B\|_{\op}^2\le C/b$ and
$N{\ell_b}/b=O(1)$. For a reflected ranking, use \eqref{projection:rankerror}
when $I$ stays positive and add the $O(N\log {\ell_b}/b)$ mean
square bound from Corollary~\ref{mesh:linear} for removing
the cutoff on the spacing means. These bounds suffice whenever
$V\to v>0$. By contiguity, under either hypothesis the
difference from the projected score tends to zero in
probability. Comparing with $\widehat V/2$ therefore gives
the same asymptotic testing advantage by Lemma~\ref{projection:concentration}
and continuity of the limiting CDFs. When $V\to0$ every
decision rule has vanishing advantage.

\subsubsection*{Work accounting}

Obtain the counts $r_{ij}$ by sweeping the two lists once on
the left, then reflecting the right ordinary sites and sweeping
again. Reflection sends $[u,v)$ to $[n-v+1,n-u+1)$ on integer
sites. Only the one ordinary gap straddling the fold could
require adding two contributions to the same pair. A scratch
array indexed by reflected gap suffices. Omit the central site
if present. Thus one can accumulate the column sums, the score
and threshold in linear work. Subtree sums and path sums of
reciprocals need two traversals. Rank means use running
remaining sums. Each retained integral costs at most
$2r^3$ denominator factors, giving at most $1024m_2$ such
factors over the whole computation under the cap.

One may supply $\rho$ as a real constant. Alternatively,
at $q'=1$ in \eqref{projection:singlepath} use $p=t^2$ and reciprocity
to write
\[
 \rho=\frac4\pi\int_0^1
   \frac{1-t^2\exp(-2t^2\log(t^2)/(t^2-1))}{1+t^2}\dd t .
\]
The integrand extends continuously to both ends. Using
$m_1+m_2$ midpoints gives $o(1)$ error whenever the total
count diverges, which it must for positive limiting information.
Similarly one may use $\sqrt\pi$ instead of either raw
centering constant since both converge to it and the ordinary
component is centered. An empty list requires no test. This
proves the last assertion of Theorem~\ref{projection:main}, with linear
storage as well. No floating point stability or bit complexity
bound is asserted.

\subsection{Bounds on the projection factors}\label{projection-s8}\label{projection:numeric}

The integral in \eqref{projection:rho} is the zeroth $c$ moment of
\cite{resolution} divided by $\pi$. Applying real ball arithmetic
at 192 bits to the interval for $c_0$ supplied there, and using
\eqref{projection:lag}, gives the following bounds, conditional on that
enclosure and the arithmetic library. For each row divide
both integers by $10^{12}$.
\[
 \begin{array}{lrr}
 &\text{lower}&\text{upper}\\ \hline
 \rho&924428320357&924428320360\\
 \rho/2&462214160178&462214160181\\
 \rho(1/4-C_1/2)&182544118033&182544118036\\
 \rho(1/2-C_1)&365088236067&365088236070\\
 2\rho/3&616285546904&616285546907
 \end{array}
\]
The same arithmetic applied to \eqref{projection:exactrun} yields
intervals of width $3\cdot10^{-12}$ at the eleven powers of
two in Figure~\ref{projection:runs}. For example $H_{1024}^*$ lies
between $4.728502033911$ and $4.728502033914$.
A separate floating calculation drops lengths above
$M=300000$ in \eqref{projection:lag}. In real arithmetic this increases
the estimate from the first sum in \eqref{projection:runslaw} by at
most $k(k-1)/M^2$ since $\sum_{m>M}2/m^3\le 1/M^2$.

\FloatBarrier
\section{Conditioning on a partial tree}\label{sec-8}

Projection answers how much of a common source can be detected
from two trees. Conditioning asks a related question for a single
race. If we reveal the internal edges as they grow, which
unobserved quantities are needed to sample the rest of the path?
We now work with the limiting exponential race of
Theorem~\ref{mesh:probe}, with any fixed number of probes.

\subsection{What an internal edge observation hides}\label{mesh-s12}\label{mesh:bridge}
In the limiting tree let $a_I$ be the distance from the first split
to node $I$, setting $a_O=0$. At time $t$ display the coordinates
\begin{equation}\label{mesh:path}
 L_I(t)=\min\{\ell_I,(t-R-a_{\mathrm{par}(I)})_+\}
\end{equation}
for proper internal blocks, with all other coordinates zero.
The full tree records the final lengths, not the time before the
first split. An edge grows at unit speed until its block splits,
then keeps its length. Pendant lengths are never displayed.
The probe convergence gives uniform path convergence in distribution
on compact horizons for this recording rule: at distinct finite
separation times the same orthant applies under small perturbations,
and the finitely many coordinate operations are Lipschitz there.
Each limit path lies in the closure of a single orthant and has
finite variation. The nondegenerate Brownian motion of \cite{WN}
has a different path law.

Conditioning on the fully grown tree is immediate. Draw just the
independent root wait and use \eqref{mesh:path}. At a finite observation
time $T>0$, a displayed edge may still be growing. We give the
conditional history starting from the unresolved tree. All
conditioning statements use a version valid almost surely under
the stated model.

\begin{theorem}[Endpoint sampler]\label{mesh:sampler}
If the observed tree is a star, the history up to $T$ is constant.
Otherwise let $b_I>0$ be its visible lengths, $d_I$ their sums
from the first split, $D=\max_I d_I$, and $M=\{I:d_I=D\}$.
Root the observation at the extra leaf. A terminal block has no
visible proper internal child. A cherry is a terminal block of
two probes.

If $|M|>1$ or the observed tree is nonbinary, every block in
$M$ is still growing, and $R=T-D$. Otherwise $M=\{v\}$ with
$v$ a cherry. Choose between a completed tree and one with $v$
still growing, with respective unnormalized weights
\begin{equation}\label{mesh:weights}
  1-e^{-G_O(T-D)},\qquad
  (G_O/G_v)e^{-G_O(T-D)}.
\end{equation}
For completion sample $R$ from $\Exp(G_O)$ restricted to
$(0,T-D)$. For growth take $R=T-D$. In all cases the past is
given by \eqref{mesh:path} with the visible lengths in place of final
lengths and the observed ancestral depths in place of $a$.
\end{theorem}
\begin{proof}
Separation times have a density, so none is $T$ and no two
distinct splits coincide. After the root splits at least one
child contains two or more probes, hence has positive visible
length at $T$ if $R<T$. This proves the star assertion.
Every nonsingleton child of a split before $T$ is visible.
An unsplit block therefore appears terminal, at depth $T-R$.
Every completed visible node lies strictly above it, at smaller
depth. In particular a vertex with more than two children
must be an unsplit block displayed with all its probes as leaves.
Two equal maximal depths cannot both be completed or consist of
one completed and one growing. This proves the first case,
including observations on lower-dimensional sets. Once $R$ is
known, each recorded coordinate can simply be capped at its
observed value to recover the entire past.

For a binary observation with unique deepest vertex $v$, the final
binary shape is already known, even if that cherry has not split.
The common density factor is \eqref{mesh:metric} at $b$. Completion
requires $R<T-D$ and integration gives the first weight. Otherwise
$b_v=T-R-d_{\mathrm{par}(v)}$, with absolute Jacobian one in $R$.
The survival $e^{-G_v b_v}$ replaces the density
$G_v e^{-G_v b_v}$, and the root density is evaluated at $T-D$.
This gives the second weight. The inequalities for all other
nodes are automatic from the choice of $v$.
\end{proof}

For a binary observation with unique deepest cherry $v$,
normalizing \eqref{mesh:weights} gives the prediction formula
\[
 \Pr(v\text{ still growing}\mid\text{visible tree at }T)
 =\frac{G_O}{G_v\bigl(e^{G_O(T-D)}-1\bigr)+G_O}.
\]
For prediction after $T$, each still-growing block restarts its
internal race independently. In the star case the entire race
restarts. These prescriptions follow from memorylessness at
deterministic $T$. They concern the limiting process, without a
claim that finite-sample conditional laws converge at exact observed
lengths.

\begin{corollary}\label{mesh-s12-2}
For three probes the visible tree process is not Markov, even
allowing time-dependent transition kernels.
\end{corollary}
\begin{proof}
The four-leaf tripod has two planar rays here. On either one,
at almost every observed length $0<b<T$, both terms in
\eqref{mesh:weights} are positive. The history reveals whether there
was a plateau in a left neighbourhood of $T$. On a plateau
future growth is impossible, whereas in the other case the
edge increases strictly over any further positive time almost
surely. The endpoint alone does not determine the conditional
probability of that increase.
\end{proof}

Retaining the current partition with the visible tree restores
the Markov property. The partition identifies exactly which
blocks are still running independent races.

\subsection{Bracketings over a fixed tiling}\label{mesh-s13}\label{mesh:tiling}
Let simplicial tiles have adjacency tree $D$ on $k$ vertices.
First suppose every edge cut in every remaining connected piece
is legal, in the sense that its shared face separates the two
pieces geometrically. The fan is an example. Put independent
exponential clocks of rates $g_e>0$ on the edges. For a connected
piece $I$ let $G_I$ be the sum of its internal edge rates.
The fixed tile tree and the random hierarchy now need not be paths
or planar histories in a prescribed order. Use the labelled BHV
orthants corresponding to connected hierarchies.

\begin{proposition}\label{mesh-s13-1}
Equations \eqref{mesh:shape} and \eqref{mesh:metric} and the sampler of
Theorem~\ref{mesh:sampler} hold with winning edge $e(I)$ in place
of winning gap. For two bracketings differing by a single
internal piece, the density limits on their common face agree.
If the respective differing pieces have total rates
$G_{\rm old}$ and $G_{\rm new}$, then
\[
 \frac{\Pr(H_{\rm new})}{\Pr(H_{\rm old})}
       =\frac{G_{\rm old}}{G_{\rm new}} .
\]
\end{proposition}
\begin{proof}
Every edge disconnects a tree and every split leaves two independent
races on the remaining internal edges. Thus the proofs apply with
the new rates. In \eqref{mesh:metric} the prefactor is independent of
the bracketing and the differing length vanishes on the face.
In \eqref{mesh:shape} every edge occurs once in the numerator and
the only differing denominator is the one displayed.
\end{proof}

Corollary~\ref{mesh:gibbs} also holds here. Index the depths by
edges of $D$, using the depth of the split cutting each edge.
Every containing piece contributes that edge's rate to its total,
so the same exchange of sums applies.

Matching densities on a common face do not prescribe how to
cross it. In this process the final shape can be sampled first
and the path never passes into the interior of another orthant.

If only some cuts are legal and legality depends on the piece
and chosen edge, put $Z=1$ on singletons and recursively compute
\[
 Z(I)=\sum_{e\text{ legal in }I}\frac{g_e}{G_I}
                    Z(I_{e,1})Z(I_{e,2}),
\]
where $I_{e,1},I_{e,2}$ are the two children. By conditioning on
the first winner this is the probability of legal completion.
Where positive, divide each summand by $Z(I)$ for the first-cut
law conditional on completion. Given a legal final shape, its
conditional lengths are unchanged. Consequently the integral
of $e^{-\mathcal E_g}$ over legal orthants is $Z_g Z(O)$. Renormalizing only the locally
legal rates can give the wrong shape law. For example take a
unit-rate four-tile path and forbid the left edge only in the
piece $\{1,2,3\}$. All first choices are legal but their conditional
weights from left to right are proportional to $1,1,1/2$.
This is an abstract constraint example. The calculation does
not assert that any prescribed legality pattern comes from a
geometric lift. Nor does it derive independent edge clocks on
branching tile trees from an original Luce permutation.

\FloatBarrier
\section{Which comparisons matter?}\label{sec-end}
The aligned experiment separates two losses. Shifting the
probes changes the overlap matrix even when all ranks are
observed. Erasing the order of disjoint splits changes the
quadratic form applied to that matrix. If the two lists share a
chronology, which additional comparisons between them suffice
to recover the information in their rankings? How much could
one learn by choosing the next probe from the splits already seen?

The refinement calculation takes the population limit first.
A joint limit with a growing refinement factor would have to
control the early reflected priorities uniformly. The discarded
range in \eqref{projection:rankerror} is also an obstacle to a
finite-sample error bound for the Gaussian profile.
For one list at a finer resolution, the first visible departures
from the ideal race are studied in \cite{resolution}.

There is also a different limit in which the observer keeps
groups of just two layers. Then adjacent comparisons in the
folded tree give predictions on \emph{both} arms of the line
\cite{prediction}. The sample size for that test follows from
finite bounds on changes of winners. It cannot be read from
the Gaussian profile here.

The conditioning formula gives a second geometric question.
Which measured bisections of a tiling induce the conditional
race in Section~\ref{mesh:tiling}? Prescribing an order by free
clock data leaves the induced measure undetermined. Likewise,
the nesting of clean cuts leaves open a process approximation
for positroid components that could allow short-lived extra splits.

\clearpage
\appendix
\section{Two windows on a single line}\label{proof:poisson}
For Theorem~\ref{mesh:poisson} use the positions and elapsed
coordinates of Section~\ref{mesh:windows}. We first control the
effects of clocks far from a gap, then compare counts in
small space and time cells.

\begin{proof}
We adapt the fixed-time estimate of \cite[Section 6]{Comp}.
The product formula with $v=(e^d-1)E$ for a unit exponential
$E$ gives continuity by locally uniform convergence at positive
$d$ and strict increase since every factor increases and the
product is positive. For small $d$,
$e^{-C/d}\le p(d)\le e^{-c/d}$. For the lower bound take
$v\ge1$ and sum $-\log(1-e^{-e^{dk}})$ by integral comparison.
For the upper bound take $v\le1$ and the first $\lfloor1/d\rfloor$
factors, bounding the remaining probability by $e^{-\lambda}$.
Set $\varepsilon=1/n$. Throughout $\varepsilon\le t\le T$
the inverse slopes $d_s(t)$ exist for large $n$, satisfy
$p(d_s(t))^s=st/n$, and are bounded above and below by constant
multiples of $1/\log n$, by these exponential bounds.

\emph{Truncation of whole marks.}
Test only $R=\lceil K\log^2 n\rceil$ labels on either side of
a gap. Retain $R\le j\le n-R$ and $R\le a\le n/2-2R$.
The two reflected tests at a retained site use disjoint windows.
An omitted inversion at any slope from $d_s(\varepsilon)$ onwards
was already present at $d=d_s(\varepsilon)$. With $q=e^{-d}$,
its existence at a specified boundary has probability at most
\[
 D_R(d)=\sum_{h>R}h q^h
   \le C(R/d+d^{-2})e^{-dR},
\]
since a pair at distance $h$ inverts with probability
$q^h/(1+q^h)$. Choose $K$ large enough for both bounds to be
at most $\eta=n^{-6}$. Outside this event the truncated and
full clean indicators agree throughout $[\varepsilon,T]$.

At one retained site extend each truncated window independently
to bilateral clocks. This comparison is marginal, with no demand
for independence of extensions across sites. The ideal mark,
the elapsed birth of a cut or of the later of two independent
cuts, has distribution function $st/n$ on $[0,T]$. Record absence
if it exceeds $T$. Except with probability at most
$s\varepsilon/n+s\eta$, this mark equals the truncated mark
exactly: exclude any ideal birth by $\varepsilon$ and any omitted
inversion at that time. For the actual finite sample, the chance that the
truncated mark has arrived by $\varepsilon$ is at most
$s\varepsilon/n+s\eta$ by that comparison. After excluding this
event, compare the finite and truncated tests directly by the same
inversion bound. In particular the chance of any finite versus
truncated discrepancy on retained sites is $O(\varepsilon+n\eta)$
by a union bound. The sum of variation norms of the truncated
mark measures minus $(s/n)\dd t$ on $[0,T]$ is likewise
$O(\varepsilon+n\eta)$. This estimate controls arbitrarily fine
time bins.

\emph{Two nearby gaps.} Given a bilateral cut at zero and
the left clocks, subtract the left maximum from the right clocks
in finishing times $\exp(y_i+i d)$, before taking logarithms.
By exponential memorylessness their conditional law is again
independent with the original rates (first take finite cylinders).
For the next test the first $h$ residual clocks form the left
block. In units of the rate at $h$ their rates are $e^{dk}$,
$0\le k<h$, and the minimum beyond them has rate $\lambda$.
Conditioning on this minimum gives joint probability $p u_h$
for cuts at lag $h$, where $u_h$
is the same integral as $p$ with product truncated to $0\le k<h$.
This is the regeneration calculation of \cite{PT,Comp}.
For $h\le m=\lfloor d^{-1/2}\rfloor$, $1-e^{-x}\le x$ gives
\[
 u_h\le A_h=e^{dh(h-1)/2} h!\lambda^{-h},\qquad
 \frac{A_{h+1}}{A_h}=e^{dh}(h+1)/\lambda=O(\sqrt d).
\]
Since $A_1=O(d)$, $u_h\le u_m$ for $h>m$, and $R=O(d^{-2})$
at either terminal slope, we obtain
\[
 \sum_{h\le2R}u_h=O(d)+O(R A_m)=O(d).
\]

\emph{Edges of the sample.} Monotonicity lets us discard boundary
sites using just terminal time $T$. For $j<R$ extend the right
clocks to infinity, changing the event with probability at most
$Cd^{-2}e^{-d(n-j)}$. The extended probability is $u_j$, so
the sum tends to zero. This also discards small reflected depths.
For a gap $n-j$ near the right end, require separation of the
nearest $a=\min(j,\lfloor1/d\rfloor)$ clocks on each side.
The rates there have ratio at most $e^2$. At each of the first
$a$ draws given previous left successes, the chance of another
is at most $\theta=e^2/(1+e^2)$. For fixed $j$ the probability
also tends to zero: require the last $M$ left labels to precede
the $j$ right labels, take $n\to\infty$ to obtain the upper bound
$\binom{M+j}{j}^{-1}$ and then let $M$ increase. Sum by domination
with $\theta^j$ up to $\lfloor1/d\rfloor$ and use
$R\theta^{\lfloor1/d\rfloor}=o(1)$ above it. At the reflected
midpoint even a single constituent cut costs $O(\sqrt{T/n})$,
enough for the discarded $O(R)$ depths.

\emph{Time marks and mixed pairs.} For each retained site use
one indicator per time bin for first appearance in the truncated
system, including zero in the first bin. Indicators within a site
exclude each other. Use all bins at all sites with overlapping clock windows,
including the site itself, as the dependency neighbourhood.
In the point-process bound of \cite[Theorem 2]{AGG} the outside
dependence term is zero. Sum over bins first. Each site has
total mean $O(T/n)$ and $O(R)$ neighbouring sites, so the
product-of-means sum is $O(RT^2/n)$. For distinct sites of one
type sum joint probabilities over bins using the terminal event.
At $d=d_s(T)$ the contribution is at most
\[
 2n\sum_{h\le2R}(p(d)u_h+2\eta)^s
       =O(Td^s+nR\eta)=o(1).
\]
Here each nearby pair of truncated cuts differs from a bilateral
pair by at most $2\eta$ in probability. For type two the two
halves are independent and $\sum u_h^2\le(\sum u_h)^2$.
A single window meets at most one constituent of a retained
reflected site. Drop that constituent. The two remaining events
are independent and cost $O(T/n)$ and $O(\sqrt{T/n})$, giving
a mixed contribution $O(RT^{3/2}/\sqrt n)=o(1)$.

These bounds are uniform in the number of bins. Replacing the
approximating Poisson means by $s/n$ times bin width costs
$O(\varepsilon+n\eta)$ by common-part coupling and the variation
estimate. For each $n$, refine dyadically, including $T$ in the
last bin. The increasing count fields generate the configuration
field on the finite grid. Every event can be approximated in
the sum of the two probability measures by an event in their
union, by the monotone class theorem. Thus the same variation
bound holds for actual times. The discarded sites cost $o(1)$
also in the Poisson model since $RT/n=o(1)$. Finally on a fixed
horizon the grid intensities converge weakly by Riemann sums,
giving the asserted Poisson limit by the Laplace functional.
\end{proof}

\section{Timing errors with and without a unit}\label{proof:time}
\subsection{Absolute time}\label{proof:clock}
We prove Theorem~\ref{mesh:threshold}. Keep $L=\log n$.
The null in this appendix is the ideal exponential race in
each list. The correction to its speed determines the error.

\begin{proof}
\emph{A common clock in each system.}

For the common approximation assume $m_1,m_2\le n^a$. Fix \(0<a<1/3\) and
\(a<b<1-2a\). Use \(B=\lfloor n^b\rfloor\), \(R=\lceil K L^2\rceil\),
\(\epsilon=1/n\), and a horizon \(1\le T\le C n^a L\). Constants can depend
on $a,b,C,c$. On \([\epsilon,T]\) the inverse slopes \(d_s(t)\) are
comparable with \(1/L\) by the exponential bounds of Appendix~\ref{proof:poisson}.
The same omitted-inversion estimate as there gives error \(\eta=n^{-6}\) per
constituent simultaneously over this interval for sufficiently large $K$. A
truncated cut uses the $R$ clocks on either side.

Discard ordinary and folded sites within \(4R\) in label units of either end
or the central seam. These cost \(o(1)\) at terminal time. Indeed, near the
left end the \(O(d)\) bound on the sum of regeneration
probabilities from Appendix~\ref{proof:poisson} still applies to this
wider strip. Near the right end the dominated geometric sum is
unchanged. At the seam even one constituent
costs \(O(\sqrt{T/n}+\eta)\) per site for folded tests, and ordinary cuts
there cost \(O(T/n+\eta)\). In the remainder the finite and truncated time
marks, censored after $T$, agree jointly except with probability
\(O(\epsilon+n\eta)\) by Appendix~\ref{proof:poisson}. For this comparison only,
exclude truncated arrivals by \(\epsilon\) using bilateral extensions at
each site. At any common slope above the cutoff the probability of the
truncated type-$s$ event at a single site is \(p(d)^s+O(\eta)\).

Index the two half-axes by \(j,n-j\), \(1\le j<n/2\). On the retained common
index interval take runs of $B$ consecutive indices separated by discarded
buffers of \(2R\) indices. Discard the final incomplete run. Delete any run
straddling a rounded gap endpoint in \emph{any} of the three lists of sites
(ordinary left, ordinary right, folded), including the probe-span
boundaries. There are \(O(nR/B+(1+m_1+m_2)B+R)\) additional discarded
indices. By the terminal marginal bound their total cost is
\[
 O(RT/B+(1+m_1+m_2)BT/n+RT/n)=o(1).
\]
Thus the three streams within each remaining run have constant gap
assignment, possibly outside the observed span. Runs use disjoint clock sets
and are independent.

In each run keep only the earliest truncated time in each stream by $T$.
Each stream has arrival probability \(O(BT/n)\). The two ordinary streams
are independent. For an ordinary and a reflected stream, nonoverlapping site
pairs cost \(O((T/n)^2)\) each. For the \(O(BR)\) overlapping pairs drop the
overlapping reflected constituent to get \(O((T/n)^{3/2})\). Summed over
runs, the chance of multiple streams arriving in a run is
\[
 O(BT^2/n+RT^{3/2}/\sqrt n)=o(1).
\]
Replace each run's vector by independent Poisson processes on its three
streams, with intensity measures equal to the respective first-mark
subprobability measures. To see the variation bound, discard configurations
with two or more points in either experiment. The difference in singleton
measures is bounded by the expected numbers of points on those discarded
events, since first moments match. Empty probabilities then follow by
subtraction. The actual count is at most three, and for Poisson the
discarded expectation per run is \(O((BT/n)^2)\). This proves joint
approximation by adding the bounds over independent runs.

Let \(F_s(t)\) be the CDF of the earliest truncated cut in a full run of
type $s$, identical for all runs by scale invariance of the exponential
race. The right ordinary stream is read in the opposite direction, which
leaves the minimum unchanged. Define
\[
 H_s(t)=\frac{n}{sB}F_s(t).
\]
After superposition in a gap the Poisson mean up to $t$ is \(w H_s(t)\),
where \(w=sB\) times its retained run count divided by $n$. Replacing each
$w$ by $g$ costs \(o(1)\) in total variation by common-part coupling. Indeed
\(H_s(T)=O(T)\) and the sum of absolute width errors is bounded by a
constant times the deleted fraction plus \(O((m_1+m_2+1)/n)\) for rounding.
In particular we now have independent gap times, censored at $T$, with
survival \(\exp(-g H_s(t))\) up to $T$.

\par\medskip\noindent\emph{Orders.}

Uniformly \(H_s(T)=T(1+o(1))\). The upper estimate follows by a union bound.
For the lower estimate subtract pairs. Write $u_h$ for the regeneration
probability at distance $h$ from Appendix~\ref{proof:poisson}. For lags \(h\le 2R\)
the pair probability is \((p u_h)^s+O(\eta)\) by bilateral comparison and
regeneration, with \(p=p(d_s(T))\). Summing uses \(\sum_{h\le
2R}u_h=O(1/L)\). Beyond that distance truncated sites are independent. The
resulting relative loss is \(O(L^{-s}+BT/n+n\eta/T)\).

Take \(T=C n^a L\) with $C$ sufficiently large. Then \(\sum_g \exp(-g
H_s(T))=o(1)\) for each present list. The possible total mass of zero births
costs \(O(\epsilon+n\eta)\) by comparison at \(\epsilon\). At positive times
\(F_s\) is continuous since a finite minimum or maximum of continuous-law
variables has no atoms. Thus apply the same generalized inverse of \(H_s\)
to independent exponentials of rates $g$ in each system. Except for zero and
censored events this preserves every within-list order, proving the ranking
assertion.

\par\medskip\noindent\emph{Smooth approximation for timing.}

First suppose \(m_s=O(L^{2s})\). Use \(T=L^5\), \(B=\lfloor n^{1/4}\rfloor\)
(take $a=1/8$). In a full run replace the $R$-window tests by a common
bilateral system, two independent bilateral systems for type two. The
mark-law error in variation per run is \(O(B(\epsilon/n+\eta))\), by the
cutoff coupling of the common-clock argument above. This is negligible even
after multiplication by \(n/B\).

In this bilateral run write \(A_j(t)\) for the increasing event at site $j$,
numbered in index order. Use the leftmost successful site \emph{at each $t$}
to count the union. For a fixed integer \(r=5\) keep only the previous $r$
sites in this exclusion. The resulting CDF error per $j$ is a probability of
\[
 A_j(t)\cap \{\text{some site before }j-r\text{ succeeds}\}
 \cap\{\text{none of the preceding }r\text{ sites succeeds}\}.
\]
As a function of $t$ the event indicator is supported on a single interval,
possibly empty. Its expected total variation, including the initial jump, is
at most twice the terminal probability of the first two conditions alone.
For lags from \(r+1\) through \(2R\), sum the same bilateral pair formula as
above. For greater lags use independent truncated indicators at $T$. Since
\(u_h\le A_h^*\) for \(h\le\lfloor d^{-1/2}\rfloor\) with
\(A_h^*=e^{dh(h-1)/2}h!\lambda^{-h}\), the successive ratio estimate and the
superpolynomially small remaining tail in Appendix~\ref{proof:poisson} give
\[
 \sum_{r<h\le 2R} u_h^s=O(L^{-s(r+1)}).
\]
Consequently the variation error after summing over $B$ sites and
multiplying by \(n/(sB)\) is \(O(TL^{-s(r+1)}+BT^2/n)=o(1)\). Replacing
boundary contributions by stationary ones at the first $r$ sites costs
\(O(rT/B)\), since each retained leftmost indicator also occupies at most
one interval and requires \(A_j(T)\).

Inclusion-exclusion over those $r$ predecessors therefore gives an
approximation to the \emph{measure} \(dH_s\) in total variation by the
differential of
\[
 J_s(t)=t f_s(d_s(t)),\qquad
 f_s(d)=\sum_{S\subseteq [r]}(-1)^{|S|}
 \prod_{i=1}^{|S|}u_{h_i-h_{i-1}}(d)^s ,
 \qquad 0=h_0<h_1<\cdots<h_{|S|}
\]
where the $h_i$ for $i>0$ enumerate $S$ in increasing order. Indeed, a
specified ordered set of cuts at a common slope has probability $p$ times
the product of the regeneration probabilities at consecutive distances, by
repeated exponential regeneration after the leftmost cut. The second half of
a folded run reverses these distances without changing their product.
Independence squares this probability. This also explains why one cannot
infer the measure estimate from uniform CDF error alone.

For fixed $h$, \(u_h\) is analytic at zero and \(O(d^h)\). One may expand
the integral over subsets of the $h$ factors to get terms
\[
 (-1)^{|S|}/(1+(e^d-1)\sum_{k\in S}e^{kd}),\quad
 S\subseteq\{0,\ldots,h-1\}.
\]
The terms with total distance one yield
\(f_s(d)=1-(1-e^{-d})^s+O(d^{2s})=1-d^s+O(d^{s+1})\) and
\(f_s'(d)=O(d^{s-1})\).

For clarity we bound the inverse derivative directly. Use \(x=\lambda v\) in
the bilateral integral. Its product factors become \(1-e^{-z_k}\),
\(z_k=x(e^d-1)e^{kd}\). Differentiation at positive $d$ is valid locally:
each factor derivative is bounded by \(C(1+k)\) on compact slope intervals,
and integrating \(z_k e^{-z_k}\) against the unit exponential gives
\(O(e^{-kd})\) there, uniformly using the lower endpoint for $d$. Thus the
factor derivatives of the products are summable in integrated norm. For
\(x\le C_0/d\) and \(k\le1/d\), \(z_k\) is bounded, so each such log
derivative
\[
 \frac{z_k}{e^{z_k}-1}\left(\frac{1}{1-e^{-d}}+k\right)
\]
is bounded below by a positive constant times \(1/d\). The omitted $x$-tail
has mass at most \(e^{-C_0/d}=o(p)\) for large fixed \(C_0\), and
derivatives are nonnegative. Hence \(p'/p\gtrsim d^{-2}\), giving \(t
d_s'(t)=O(d_s(t)^2)\). It follows that
\[
 J_s'(t)=1-d_s(t)^s+O(d_s(t)^{s+1}).
\]
This is positive for all \(0<t\le T\) for large $n$. Take \(J_s(0)=0\). On
\([L^{-1},L^5]\), the exponential rate limit gives
\(d_s(t)=(s\kappa/L)(1+o(1))\) uniformly. Thus \(J_s'\) differs from
\(\rho_s=1-(s\kappa/L)^s\) by \(o(L^{-s})\) there. The probability of any
time before \(1/L\) in the $J$ or constant-rate models is \(O(1/L)\) since
summed gap widths per type are at most one. Both finish by $T$ with
probability tending to one, since the smallest width is at least a constant
times \(L^{-4}\).

\par\medskip\noindent\emph{Statistical distance and obstruction.}

Replacing the gap Poisson intensity measures \(g\,dH_s\) by \(g\,dJ_s\)
costs \(o(1)\) in aggregate since the widths sum to at most one per type.
Compare \emph{first arrivals}, rather than full point processes, for
\(J_s'\) versus \(\rho_s\). Use identical hazards \(g\rho_s\) before \(1/L\)
and after $T$ at the negligible costs just given. For any one gap with
hazards \(g h(t),g\rho\), taking the expected log density ratio and
integrating the cumulative hazard difference gives relative entropy
\[
 \int_0^\infty \exp(-g\int_0^t h)\,g[h\log(h/\rho)-h+\rho]\,dt
 \le C\|h-\rho\|_\infty^2,
\]
for $h$ and \(\rho\) between 1/2 and 2. Summation over \(O(L^{2s})\) gaps of
type $s$ gives \(o(1)\), hence vanishing total variation by Pinsker. This
step avoids paying for points arriving after separation.

Under \(Q_n\), all width-multiplied times $X$ are independent unit
exponentials. The corrected product's log likelihood relative to \(Q_n\) is
the sum of
\[
 m_s\log(1-\delta_s)+\delta_s\sum_{i=1}^{m_s}X_{s,i},
 \qquad \delta_s=(s\kappa/L)^s.
\]
It converges by the ordinary central limit theorem and Taylor expansion to a
normal variable of mean \(-V/2\) and variance \(V=\sum_s
c_s(s\kappa)^{2s}\), allowing the degenerate case. Taking the expectation of
the bounded continuous function \((1-e^x)_+\) gives the stated distance.

If \(m_s/L^{2s}\to\infty\) for either type, keep only \(\lfloor A
L^{2s}\rfloor\) gaps by partitioning its original consecutive gaps into that
many groups of nearly equal counts. Retain the minimum time per group. This
is exactly the sublist of probe separations, and under the ideal product it
sums the rates. Each grouped gap is at least \(c/(2\lfloor A
L^{2s}\rfloor)\) eventually. For any fixed $A>0$, data processing gives the
corresponding finite crossover as a lower bound. Let $A$ tend to infinity.
This proves the remaining case. Subsequences in the compactified parameter
rectangle give the necessity statement without assuming convergence of the
ratios.
\end{proof}

\subsection{A separate or shared unit}\label{proof:units}
We prove Theorem~\ref{mesh:scale} with the pools and notation
of Section~\ref{mesh:directions}.

\begin{proof}
First suppose $U+W$ stays bounded, so $m_s=O(L^{2s+2})$.
We give the clock approximation at this precision before computing
the effect of the projection.

\emph{The logarithmic derivative.}
We need
\begin{equation}\label{mesh:sensitivity}
 d^2 p'(d)/p(d)\longrightarrow\kappa,\qquad
 t d_s'(t)\sim d_s(t)^2/(s\kappa).
\end{equation}
Here is a direct argument. With the integral in Appendix~\ref{proof:poisson}
write $p=\lambda\int_0^\infty e^{-H_d(v)}\dd v$,
\[
 H_d(v)=\lambda v+\sum_{k\ge0}F(ve^{kd}),\qquad
 F(y)=-\log(1-e^{-y}),\quad h(y)=-yF'(y)=y/(e^y-1).
\]
Both $dH_d(v)$ (here $d$ is a multiplier) and
\[
 -d^2\partial_d H_d(v)=-d^2\lambda'v+
 d^2\sum_{k\ge1} k h(ve^{kd})
\]
converge locally uniformly on $v>0$ to
$J(v)=v+\int_0^\infty F(ve^x)\dd x$. These are Riemann sums
with uniformly integrable tails on compact $v$-sets, using
$\int_0^\infty x h(ve^x)\dd x=\int_0^\infty F(ve^x)\dd x$.
The derivative display is at most $C dH_d(v)$ for small $d$:
integrate $x h(ve^x)$ over each interval $[(k-1)d,kd]$
and use monotonicity, then upper sums for $F$.
These bounds also justify differentiation at positive small $d$
by exponential domination at infinity and boundedness of
$H_d e^{-H_d}$ near zero.

For clarity, $dH_d(v)\ge v/2+\int_0^\infty F(ve^x)\dd x$,
which tends to infinity at both ends. Thus on $dH_d>A$ the
contribution of $1+dH_d$ against $\lambda e^{-H_d}\dd v$
is $O(e^{-A/(2d)})$, by retaining $e^{-\lambda v/4}$ for
integration. On the complementary compact set local convergence,
and a fixed neighborhood of a minimizer for a lower bound,
give $-d\log p\to\min J$ and concentration of $J(v)$ at this
minimum in the normalized integral. The stated derivative bound
permits taking the expectation there, and $d^2\lambda'/\lambda$
tends to zero. This proves \eqref{mesh:sensitivity}.

\emph{A small power distortion.}
Use the smooth approximation of Appendix~\ref{proof:clock} with
$T=L^8$, $r=10$, $B=\lfloor n^{1/4}\rfloor$. Its summed errors
$O(T L^{-s(r+1)}+BT^2/n+rT/B)$ still vanish, as do the truncation,
rounding and multiple-stream costs there. Put
$\lambda_s=\log f_s(d_s(m_s))=-\delta_s(1+o(1))$. On
$L^{-1}\le t\le L^8$, $d_s(t)\sim s\kappa/L$ uniformly.
Analyticity of $f_s$ and \eqref{mesh:sensitivity} give, uniformly,
\[
 \frac{\partial}{\partial\log t}\log f_s(d_s(t))
 =-e_s(1+o(1)).
\]
Consequently the derivative of $J_s$ differs from that of
\begin{equation}\label{mesh:powerlaw}
 \widetilde J_s(t)=t\exp(\lambda_s)(t/m_s)^{-e_s}
\end{equation}
by $o(e_s)(1+|\log(t/m_s)|)$. This follows by integrating from
$m_s$, then differentiating the product with $t$. Both models
have probability $o(1)$ of any observation before $L^{-1}$ or
after $T$, by summed widths at the lower endpoint and minimum
spacing at the upper. Outside these limits we can use identical
unit clock speeds, at these same negligible costs. Inside,
both speeds are bounded above and below. The entropy calculation
of Appendix~\ref{proof:clock}, now with two varying speeds, bounds the
summed relative entropy of the first arrivals by
\[
 o(e_s^2)\sum_i\int_0^\infty
     g_{s,i}e^{-g_{s,i}t/2}(1+\log^2(t/m_s))\dd t
   =o(m_s e_s^2).
\]
The substitution $x=g_{s,i}t$ and the empirical moment bounds
give the equality. Thus independent clocks of cumulative hazards
$g_{s,i}\widetilde J_s(t)$ suffice in total variation.

\emph{Choosing a representative.}
Within each pool multiply the distorted times, before projection,
by $\exp(A)$, choosing the unique $A$ such that
\[
 b_s=\lambda_s-(1-e_s)A,\qquad
 d_s^*=b_s-e_s(1-\gamma-\bar l_s),\qquad
 \sum_{s\ {\rm in\ pool}}m_s d_s^*=0 ,
\]
where $\gamma$ is Euler's constant. The projected data are
invariant. Here $A=O(L^{-1})$. For a one-list pool $d_s^*=0$.
For two lists $d_1^*-d_2^*=-(\delta_1-\delta_2)(1+o(1))$,
so $\sum_s m_s(d_s^*)^2=W+o(1)$ in either convention. In particular
$\sum_s m_s(b_s^2+e_s^2)=O(1)$.

Under the ideal law write $X_i=g_{s,i}\tau_i$ within a list and
abbreviate $a_i=a_{s,i}$. These $X_i$ are independent unit
exponentials. For one coordinate the log likelihood of the chosen
representative is exactly
\[
 \log(1-e_s)+u_i-X_i(\exp(u_i)-1),\qquad
 u_i=b_s-e_s\log(X_i/a_i).
\]
Its first order part is
$B_i=(1-X_i)u_i-e_s$. For $X\sim\Exp(1)$,
$Z=(X-1)\log X-1$ has mean zero,
$\E[(X-1)Z]=1-\gamma$ and
$\E Z^2=(1-\gamma)^2+\pi^2/6$. These follow by differentiating
$\E X^z=\Gamma(1+z)$ at $z=0,1,2$.
Thus $B_i$ is centered and the variance of the sum is
\[
 I_n=\sum_s m_s\left[(d_s^*)^2+
          e_s^2(\pi^2/6+v_s)\right]=U+W+o(1).
\]
The log likelihood sums to $\sum_{s,i} B_i-I_n/2+o_{\Pr}(1)$.
Indeed $\E(e_s^2+X_i u_i^2)=\E B_i^2$ by the same moments.
The quadratic fluctuation has variance $O(\sum_s m_s(|b_s|+e_s)^4)$.
The expected absolute cubic remainder and the sum of third absolute
moments of $B_i$ are $O(\sum_s m_s(|b_s|+e_s)^3)=o(1)$.
For the exponential remainder use $e_s\log m_s=o(1)$ and
$\exp(|u_i|)\le C(X_i^{1/2}+X_i^{-1/2})$.
This gives the normal limit of mean $-I/2$ and variance $I$ on
every subsequence with $I_n\to I$, including $I=0$.

\emph{The likelihood test is visible.}
We show that the preceding linear statistic is computable up
to $o_{\Pr}(1)$ under the ideal law from just the normalized
trees. In one pool of $M$ coordinates replace each $X_i$ by
\[
 Y_i=g_{s,i}\Delta_i,\qquad
 \widehat X_i=M Y_i\Big/\sum_{s,i\ {\rm in\ pool}}Y_i.
\]
Omit zero coordinates in the statistic and use zero for an empty
sum. Bounded pools may be ignored since their scores vanish.
For $M\to\infty$, the common log multiplier in this display
is $O_{\Pr}(M^{-1/2})$ by \eqref{mesh:size}. Removing the root in
each list decreases the sum by $O_{\Pr}(1)$. With probability
tending to one all the $X_i$ and all positive $Y_i$ lie between
$M^{-3}$ and $M^2$, by memorylessness conditional on the root
winner for the positive residuals. Also
\[
 \sum_{Y_i>0}|\log X_i-\log Y_i|=O_{\Pr}(1+\log M).
\]
To see this, given a different root winner, the increment in
one log is distributed as $\log(1+qX/Y)$ with $X,Y$ independent
unit exponentials and $q=g_{s,i}/G_O$. Its expectation is
$q\log(1/q)/(1-q)$ by integration, with value one at $q=1$.
Sum using $Cq(1+|\log q|)$ and the entropy bound for $q$.
These estimates and the derivative of $x\log x$ show that the
change from $X$ to $Y$ in the score, including omission of the
winners, costs $O_{\Pr}((1+\log M)\max_s(|b_s|+e_s))=o_{\Pr}(1)$.
The estimates hold uniformly also after a common multiplication
by any factor in $[1/2,2]$.

Finally differentiate the sum of $B_i$ at $X$ under a common
log multiplier. At zero the derivative is the sum of
$-X_i u_i+e_s(X_i-1)$. It has bounded variance and mean
$-\sum_s m_s d_s^*=0$ by the choice of $A$ in this pool.
On multipliers in $[1/2,2]$ the supremum of the absolute
second derivative is $O_{\Pr}(\sqrt M)$ by the same moment
bounds and Cauchy--Schwarz. Taylor expansion proves the claim.
This cancellation is why a shared unit leaves the contrast $W$.

Projection gives an upper bound by the full representative
distance. For a matching lower bound use the event that the
projected score minus $I_n/2$ is negative. For $I>0$ it agrees
in ideal probability up to $o(1)$ with the negative log likelihood
event. More explicitly, if $Z_n$ is the full likelihood ratio,
the expectation of $(1-Z_n)$ on this event converges to the
ideal expectation of $(1-Z_n)_+$ up to $o(1)$. The $Z_n$
are uniformly integrable since they have mean one and converge
in law to a lognormal variable of mean one. For $I=0$ the
upper bound alone suffices.

\emph{Unbounded discrepancies.}
A normalized tree gives every coarsening by consecutive groups
of gaps up to the same unknown scale. Take minima and renormalize.
If $m_s/L^{2s+2}\to\infty$, keep just that list and group down
to $\lfloor A_0 L^{2s+2}\rfloor$ gaps as in Theorem~\ref{mesh:threshold}.
The bounded case with one list gives a lower bound tending to one
as $A_0\to\infty$, since $v_s\ge0$. If the common-unit term
diverges, both lists have $m_s/L^2\to\infty$. Group each down to
$\lfloor A_0 L^2\rfloor$ gaps with the same shared unit.
Now $W\to A_0\kappa^2/2$. Subsequences give \eqref{mesh:normprofile}
also for oscillating counts.
\end{proof}

\section{When the orders reveal dependence}\label{proof:orders}
\subsection{The uniform upper bound}\label{proof:streams}
We prove the upper bound in Theorem~\ref{mesh:orderlimit}.
Keep the spacing hypothesis and $L=\log n$ of
Theorem~\ref{mesh:threshold}. We work below the uniform ranking
threshold.

\subsubsection*{Three streams}
Write $M=\max(L,m_1,m_2)$, $z=C M L/n$, with $C$ a sufficiently
large constant. As before trim the ends and central seam by
$4R$ in label units, $R=\lceil K L^2\rceil$. At index $j$ in
the remaining left half let $U_j,V_j$ be the truncated heights
$p(d)$ of the cuts at $j$ and $n-j$ respectively.
These underlying fields are independent of each other. The
three marks are
\[
           U_j,\qquad V_j,\qquad F_j=\max(U_j,V_j).
\]
For a deadline $1/n\le x\le z$ retain ordinary marks through
$x$ and reflected marks through $\sqrt{2x}$, recording infinity
otherwise. These deadlines all correspond to elapsed time $nx$.
Form the maximum \emph{before} applying these upper cutoffs.

Use a lower cutoff $v_0=n^{-14}$ and write $\eta=n^{-12}$.
Between $v_0$ and $\sqrt{2z}$ the inverse slopes are comparable
to $1/L$. Choose $K$ so the omitted-inversion probability
per site is at most $n^{-16}$ simultaneously throughout this
interval. The coupling and boundary estimates of
Appendix~\ref{proof:poisson} cost $o(1)$ in total, including a
union bound for births by $v_0$ and the trimmed ends at the
largest deadline. We make the following convenient modifications
to the ordinary heights before any maxima. Their total cost
is also $o(1)$.

Keep only heights in $[v_0,\sqrt{2z}]$. At a positive truncated
birth at slope $d$, in coordinates relative to this gap
let $s_0$ be the common value of the left maximum and right
minimum of $E_i e^{di}$, using indices $1-R,\ldots,0,1,\ldots,R$.
Require $c_0\le s_0\le C_0$, for sufficiently small and large
positive fixed bounds. Indeed if the value is below $c_0$,
the nearest $\lfloor L\rfloor$ left exponentials must all be
below $c_0 e^{O(1)}$. Above $C_0$, the nearest $\lfloor L\rfloor$
right ones must all exceed $C_0 e^{-O(1)}$. Choose the constants
so the sum of these probabilities is at most $n^{-15}$.

Finally thin the remaining height density from $f$ to
$\min(f,1)$, independently at each site given the marks, by
an extra uniform used also when forming the reflected mark.
A positive birth has a density by the finite choice of witness
pairs with continuous log-clock differences. Before modification
the height on the indicated interval is within $O(n^{-16})$
in variation of Lebesgue measure by bilateral coupling.
Thus the excess removed is at most $O(n^{-16})$.
Write infinity for discards. The modified fields still have
range $2R$ of dependence and the same marginal laws at every
site. Each finite height has density bounded by one and all
one- or two-site bilateral comparisons below incur at most
$O(\eta)$ error in variation. Such a comparison uses one
bilateral field per half for nearby sites and independent
extensions for disjoint windows.

\subsubsection*{A local bound at two different slopes}
For an ordinary field, conditional on a finite mark $U_j=u$,
we need both
\begin{align}
 \sum_{0<|h|\le 4R}\Pr(U_{j+h}\le v\mid U_j=u)&\le C_2,
 \label{mesh:massnear}\\
 \sum_{0<|h|\le 4R}\Pr(U_{j+h}\in\dd v\mid U_j=u)&\le C_2\,\dd v/v
 \label{mesh:markbound}
\end{align}
for $u\le v\le\sqrt{2z}$, using available sites.
Density assertions are almost everywhere. The same bounds
hold for $V$ with its reversed indexing. They concern the
larger slope at a neighboring site given an earlier birth,
which a common-slope pair estimate alone does not control.

We show the estimates. Translate the site to zero, write
$d=p^{-1}(u)$ and $D=p^{-1}(v)\ge d$. Condition further on
the witnessing left and right indices and the value $s_0$.
At slope $d$ these two clocks equal $s_0$. All remaining
clocks are independent. Inside the window the left ones
have their exponential laws truncated from above at $s_0$,
and the right ones are $s_0$ plus fresh exponentials of
their original rates. Outside the window nothing is imposed.
This is disintegration in the two witness clocks. Changing
them to $(d,s_0)$ has a Jacobian involving only these variables
and the two indices. The restrictions on the other clocks
are precisely the indicated inequalities. The extra thinning
depends only on the conditioned height.

For a second cut at positive offset $h$, a pair crossing the
original gap with both indices inside its window cannot tie
at a larger slope. In particular the two pinned clocks cannot
supply the new birth. Even at equality the same pair cannot
witness distinct cuts almost surely, since a label between
the cuts would have to tie those endpoints in both windows.
Distinct pair forms are linearly independent, so the diagonal
adds no mass. For $D>d$ the density in slope contributed by
one possible witnessing pair is bounded by $C_3 R$.
One endpoint is free, and its log-clock density is bounded
by a constant, uniformly under the conditioning. On the
left the truncation probability is at least $1-e^{-c_0}$.
On the right, after dividing by the exponential mean, the
shift is at most $C_0$. The slope Jacobian in log coordinates
is at most $2R$.

For a fixed integer $H$ and $1\le h<H$ we improve the sum
of these density bounds to $O_H(L^2)$. Pairs with a left
index at most zero and right index beyond $R$ number at most
$O_H(R)$, but one can sharpen this count directly. For each of
the at most $h$ such right indices $j'>R$, solve the tie for
its free exponential. Given a left clock at $i\le0$, with
value $X_i$ at slope $d$, the derivative cost at $D$ is at most
\[
       (j'-i)\E X_i\, e^{-d j'} e^{-(D-d)(j'-i)} .
\]
Since $d R\gtrsim L$, even the sum over all such pairs is
$O(1)$ for large enough $K$. For the remaining contributing
pairs $1\le i\le h<j'$, this same bound holds whenever $j'$
is free, including a shifted exponential since its density
in slope-$d$ units is at most $e^{-d j'}$. Now
$\E X_i\le C_0+e^{dH}$, and $\sum_{j'>0}j'e^{-d j'}=O(L^2)$.
A pinned $j'$ costs $O_H(R)$ in all.

For a cut at $-h$, $1\le h<H$, a left index $i<1-R$ is
outside the original conditioning. There are at most $h$ such
indices. Solve the tie for the right endpoint $j'$ if free.
Its density in slope-$d$ units is at most $C e^{-d j'}$
for $j'\ge 1-h$, including indices on the right side.
Thus the expected derivative cost is at most
$C(j'-i)e^{d i}e^{-d j'}$. If $j'$ is pinned use the
$O(R)$ bound for this pair. For all remaining contributing
pairs $i\le-h<j'\le0$ use the free $j'$ bound and
$\E X_i\le e^{di}$ for a free left endpoint, so summing costs
$O_H(L^2)$. Pairs with a pinned endpoint inside this last
range cost $O_H(R)$ if it is the left one. A pinned right
endpoint at the left maximum $s_0$ cannot tie an earlier
conditioned clock at $D>d$. This covers both directions.
Dividing by $p'(D)\gtrsim vL^2$ gives \eqref{mesh:markbound}
for these bounded lags. The probability bound there is immediate.

For all $H\le |h|\le4R$ a short necessary order test makes even
the rough per-pair estimate summable. At a positive offset
require the last $H$ clocks on its left to precede the first
$J=\lfloor\sqrt L\rfloor$ on its right. At a negative offset
reverse the counts, using $J$ on the left and $H$ on the right.
Omit the two original pins and the two prospective witness
indices. This test is independent of the new witness clocks.
At a positive offset all remaining test indices are positive.
In units centered at the offset at slope $d$, their unshifted
exponential means are $1+O(L^{-1/2})$. The added shift is
constant up to the original right boundary and zero thereafter.
For an upper bound use the shift of the earlier group if it
is constant there, or zero if it ends there. More explicitly,
replace every shift by its value at the last index on the
left of the new cut. This decreases left values and increases
right values before applying the factors $e^{(D-d)(i-h)}$,
which are $1+O(L^{-1/2})$. The common shift is bounded.
Except with probability $e^{-c_3 L^{1/4}}$ the minimum of
the $J-O(1)$ right residuals is at most $L^{-1/4}$. Each
of the $H-O(1)$ left residuals must then be at most
$C_4 L^{-1/4}$.

At a negative offset all test indices are nonpositive.
In corresponding centered units the upper truncation level
decreases from infinity to a constant level at least $c_0$
as the original left boundary is crossed. By stochastic
ordering use a common cap equal to that at the last index
on the left of the new cut, possibly infinity. This can only
increase the test probability. For a unit exponential subject
to that cap, take $y$ with upper-tail probability $L^{-1/4}$,
so $y\le C_5\log L$. For means $1+O(L^{-1/2})$ the change
of tail probability at any threshold is $O(L^{-1/2})$, by
integrating the absolute derivative of the exponential density
in its mean and using the lower bound on truncation probability.
The truncated densities are uniformly bounded as well.
Except with probability $e^{-c_4 L^{1/4}}$ the left maximum
before changing slope exceeds $y$. Thus each remaining right
clock must exceed $y-O(L^{-1/2}\log L)$ before changing slope,
an event of probability $O(L^{-1/4})$ per clock.

In either direction the test costs at most
$C_H L^{-(H-4)/4}+e^{-c_5 L^{1/4}}$. For the probability
estimate use the test without prospective witnesses. For
the density multiply by the rough $O(R)$ derivative cost
and sum over $O(R^2)$ pairs and $O(R)$ offsets. Taking,
for example, $H=80$ proves \eqref{mesh:massnear}--\eqref{mesh:markbound}.
The same bounds on conditional densities remain valid after
thinning a second site, as thinning only reduces its measure.

\subsubsection*{Where one block ends}
In the following estimates the deadline $x$ can be anywhere in
$[1/n,z]$. At this deadline we can split a run of consecutive
indices into two independent runs on either side of a junction
with total variation cost
\begin{equation}\label{mesh:join}
 O(x/L).
\end{equation}
This holds for the entire censored vectors of three streams,
and also for a single stream. To prove it designate the $2R$
sites on either side as boundary bands, intersected with the
two runs. If either band is forgotten the joint law and the
independent replacement agree, since the other run uses
disjoint clocks from the remaining far sites. Hence the
variation is bounded by a constant times the summed probabilities,
in both laws, of nonempty bands on both sides. Indeed subtract
from any bounded test its values with either band set to all
infinities and add back the value with both set to infinities.

For one stream sum pair probabilities across the junction.
There are at most $h$ pairs per lag $h$. The renewal estimate
of Appendix~\ref{proof:poisson} gives $\sum_{h\le 2R} h u_h^s=O(L^{-s})$
by the same ratio and tail bound. The cost for a type-$s$ pair
sum is $O(x/L^s+R^2(x^2+\eta))$. For different streams use
independence of the ordinary halves. An ordinary and a reflected
hit require an ordinary hit and an opposite-half height at most
$\sqrt{2x}$. The extra cost $O(R^2 x^{3/2})$ is $o(x/L)$.
This proves \eqref{mesh:join} uniformly.

\subsubsection*{A lower bound for comparison measures}
Fix the deadline $x$ and put $v_*=\sqrt{2x}$. For a block of length
$1\le b\le B_x=\lfloor1/(64x)\rfloor$, let $\mu_s$ be the law of the
censored minimum in one stream of type $s$. Its atom at
infinity is at least $1/2$ by the union bound. Up to changes
of total variation $O(b^2\eta)$ we may require the following
lower bound on its finite part throughout the retained interval.
\begin{equation}\label{mesh:minimumlower}
                      \tfrac b2 s v^{s-1}\dd v .
\end{equation}
To see this, start with the sum of the $b$ individual densities
and subtract, for each unordered pair, the measure of the
\emph{later} of its two marks when both are finite. Each nonwinner
was counted in at least one such pair. On the interval, individual
laws agree with the corresponding bilateral laws to $O(\eta)$.
For the subtractions we may remove the lower cutoff on the earlier
mark. The required pair maximum then has measure on this
interval within $O(\eta)$ of its bilateral counterpart, since
the tests agree at all slopes from the lower endpoint. At
lags $h\le 2R$ take a common bilateral field per half. At
greater lags use independent extensions of disjoint windows.
The respective CDFs are
\[
 (v u_h(p^{-1}(v)))^s,\qquad v^{2s}.
\]
We claim that the sum of the first derivatives over $h\le 2R$
is $O(L^{-1}) s v^{s-1}$. In fact the log derivative in $d$
of the finite product integral $u_h$ is between zero and
$C(h/d+h^2)$ by the factor bound of Appendix~\ref{proof:clock} with
$0\le k<h$. Hence the derivative ratio is bounded by
$C u_h^s(1+hd+h^2d^2)$. Sum using the successive ratio estimate
up to $d^{-1/2}$ in Appendix~\ref{proof:poisson}. Beyond it the tail
beats every fixed power of $L$. Distant pairs together cost
at most a fraction $b v^s\le 1/32$ of the summed individual
density. This proves the claim about the deficit in
\eqref{mesh:minimumlower}. Fill any deficit from the atom at infinity,
which remains bounded below by $1/3$.

\subsubsection*{The three-stream comparison}
For each such block we compare its three minima with the
product of their actual marginal laws. We will show that the
squared Hellinger distance is $O(xL)$.

Write $P$ for the actual triple law, $Q$ for the product of
its marginals (use independent copies for the folded field)
and $Q'$ for the product with the preceding lower corrections.
Use squared Hellinger distance
$H^2(P,Q')=\int(\sqrt{\dd P}-\sqrt{\dd Q'})^2$.
It is subadditive on products and bounds the square of total
variation. On each of the eight patterns of finite coordinates
use as measure $\nu$ the product of
\[
 b\dd u\ \text{per ordinary finite coordinate},\qquad
 b v\dd v\ \text{for a finite reflected coordinate}.
\]
Absent coordinates are fixed at infinity. Then $Q'\ge c_6\nu$
for an absolute $c_6>0$. Each factor has bounded mass.
If $|P-Q'|\le f\nu+\xi$ as measures, then
\begin{equation}\label{mesh:spliterror}
 H^2(P,Q')\le 4 c_6^{-1}\int f^2\dd\nu+2\|\xi\|.
\end{equation}
Indeed on the part where the discrepancy exceeds twice the
density of $\xi$ use division by the density of $Q'$,
and elsewhere use the absolute discrepancy. This argument
with a common dominating measure covers singular errors.

Charge the correction from $Q$ to $Q'$ to $\xi$. In both
experiments also charge to $\xi$ a reflected winner of height
$\le x$, at cost $O(bx^2)$.

\emph{Local coincidences.}
We shall use the following two consequences of
\eqref{mesh:massnear}--\eqref{mesh:markbound}. The estimates extend to
any fixed multiple of $R$ in place of $4R$, by independence
at lags beyond $2R$ and $R v_*=o(1)$. First, for fixed $k$
\[
 \sum_{|i-k|\le 50R}\Pr(U_i\le x,\ U_k\le v_*)=O(x).
\]
Indeed condition on $U_i=u\le x$ and sum by lag, using
translation invariance and adding the same-site term.
Second, for fixed $i$ and $u\le x<v\le v_*$,
\begin{equation}\label{mesh:crossdensity}
 \sum_{|k-i|\le 50R}\Pr(U_i\in\dd u,F_k\in\dd v)
              \le C_7\dd u\dd v .
\end{equation}
If $V_k$ triggers the maximum, use its density bound
and \eqref{mesh:massnear} with the same-site term added.
If $U_k$ triggers it, the sites must differ and
\eqref{mesh:markbound} is multiplied by $\Pr(V_k\le v)\le v$.
Translation invariance gives the same bound summing in $i$
with $k$ fixed. Both estimates hold on interchanging the halves,
and \eqref{mesh:crossdensity} holds also in $Q$ by $R v_*=o(1)$.

In particular the probability that a folded site reports and
both ordinary streams report within $50R$ of it is $O(bx^2)$:
sum over its location, using the first estimate independently
on the two halves. In $Q$ use $O(bR^2 x^3)$ instead. The
bound also applies if the reported marks are not winners.

Now sum over proposed sites of the active winners. Site indices
are \emph{not} retained in the observation. If a reflected
winner is within $12R$ of one ordinary winner, charge to $\xi$
the case of another ordinary winner within $50R$ of the reflected
one, using the preceding triple estimate. Otherwise any other
ordinary winner is far enough to use independence of raw marks.
Drop the survival tests here. By \eqref{mesh:crossdensity} and
summing over $b$ sites the discrepancy relative to $\nu$ in
this part has density at most $C_8/(bv)$. Its squared integral
is at most
\begin{equation}\label{mesh:closecost}
 C_9\int_0^x b\dd u\int_x^{v_*}\frac{b v\dd v}{b^2v^2}
                     \le C_{10}x L.
\end{equation}

\emph{Separated reflected winner or no reflected winner.}
Fix proposed sites and heights of all finite winners. Any
reflected center is now farther than $12R$ from each ordinary
center. The ordinary centers need not be separated. The
test for a winner requires absence of earlier retained marks
in that stream. An infinite coordinate requires absence up
to its censoring height. First keep, at each center, just
the proposed raw mark and the tests within $2R$ in its own
stream. Also keep all required absence tests in all streams
farther than $4R$ from every center. The center data are
mutually independent by disjoint windows or opposite halves
and are independent of these far tests. Their laws are
identical under $P,Q$.

We claim that the far absence probability differs by at most
$C_{11} b x^{3/2}$ between $P,Q$, uniformly in the proposed
heights. Replace underlying variables for use by the reflected
tests alone by independent copies, one group at a time. Work on
one half at a time, including the thinning uniforms. At a
replacement condition on everything except the variables in
the group and their copies. For the ordinary absence indicator
$A$ and reflected absence indicator $B'$ the change in product
expectation is a conditional covariance, equal to half the
conditional expectation of
\[
             (A(y)-A(y'))(B'(y)-B'(y')) .
\]
A nonzero term requires an affected ordinary hit and an
affected reflected hit in one or other of the realizations.
The opposite half at the reflected site always costs at most
$v_*$ independently.

Here are the group sizes and the summation. If $b\le R^3$,
exchange the whole half on the support of the block at once.
Otherwise group the underlying variables in consecutive pieces
of length $R^3$, with a possible shorter last piece.
Per group there are $O(R^3)$ affected indices. For pairs at
distance greater than $2R$ the cost per pair is $O(x^2)$
by disjointness. Over all groups these cost at most
$O(bR^3 x^2)=o(b x^{3/2})$. For closer pairs away from
piece boundaries the two fields in this half use either
identical or independent variables throughout the windows.
In the identical case sum the first local coincidence bound
and multiply by $v_*$. In the independent case the sum
is smaller in order, by $R v_*=o(1)$. These contributions
are $O(b x^{3/2})$. Near a piece boundary there are $O(R^2)$
close pairs per replacement. Drop the same-half reflected test
for those pairs. Their total cost is $O((b/R^3)R^2 x^{3/2})$
in the multiple-piece case, and there is no such boundary
for the whole-half exchange. This proves the claim without
assuming any conditional estimate for a partially copied window.

\emph{Restoring comparisons.}
For each skipped absence test drop all other tests but retain
the raw winner marks. In a stream with a center, a competitor
farther than $2R$ from its own center is independent of that
mark. The following bounds include the case of an infinite
coordinate by omitting its mark factor.

An ordinary test near an ordinary center and far from a
reflected one costs at most $x$ relative to the raw density
bounds, by independence of halves and separation from its own
mark. There are $O(R)$ such tests. Ordinary tests within $4R$
of a reflected center of height $v>x$ cost at most $C x/v$
in all, by integrating \eqref{mesh:crossdensity} in $u$.
A reflected test near its own center but beyond $2R$ costs
at most $2x$ per test by disjointness. Finally consider a
reflected competitor within $4R$ of an ordinary center. If
both ordinary winners are within $50R$ of the competitor,
charge this error to $\xi$ by the triple estimate. In doing
so each proposed center is just required to report, with
any reflected winner farther than $12R$ from the ordinary
centers. Summing over its possible sites multiplies the cost
by at most a constant: the far reflected winner is independent
of the competitor and ordinary marks and $b v_*^2\le 1/32$.
More explicitly, when using this bound require that the
competitor be within $4R$ of at least one of the proposed
ordinary sites, hence farther than $8R$ from the reflected
winner. Otherwise, if there is at most one nearby ordinary
mark, condition on it and sum \eqref{mesh:massnear} including the
same-site case, with the independent opposite-half factor $v_*$.
The cost is $O(\sqrt x)$ relative to the raw density bounds.
These estimates hold under $Q$ as well.

Summing over at most $b$ choices per center, each raw ordinary
mark contributes at most $\dd u$ and a raw reflected mark at most
$2v\dd v$. Hence the latter comparison relative to $\nu$ has
discrepancy bounded, apart from the charges to $\xi$, by
\[
 C_{12}\big(bx^{3/2}+Rx+\sqrt x+x/v\big)
       \le C_{13}(\sqrt x+x/v),
\]
omitting the last term if there is no reflected winner.
This covers the all-infinite pattern by the far comparison alone.
The squared integral is $O(xL)$ since $bx\le1$ and
$\int_x^{v_*} b v(x/v)^2\dd v\le b x^2 L$.
Combining \eqref{mesh:spliterror} and \eqref{mesh:closecost} with
$\|\xi\|=O(bx^2+b^2\eta)$, then removing the lower corrections
by the Hellinger triangle inequality, proves the squared
distance bound $O(xL)$ for one short block.

\subsubsection*{Comparing the first hits}
Return to the whole trimmed half interval. Partition at every
change of gap assignment in any stream, including entry into
and exit from the probe spans. Call each resulting interval
a piece and bisect it into two runs whose lengths differ by
at most one. Color the first run white, the second black.
There are $O(M)$ runs. By \eqref{mesh:join} we may replace them
by independent runs at cost $O(Mz/L)=o(1)$ in variation.
The three streams inside a run still share their clocks.

For one such run of length $b$ at a fixed deadline $x$, split
it further into blocks of length $B_x$ and a possible remainder.
Apply \eqref{mesh:join} both in the shared experiment and in the
product of the three marginal experiments. Comparing the
independent blocks as above, using the minimum as a function
of their minima and $H^2\le2d_{\rm TV}$ for the junctions,
gives the bound
\begin{equation}\label{mesh:runhell}
 H^2(\text{run minima},\text{independent stream minima})
                  \le C_{14}(1+b x)xL .
\end{equation}

First condition on the black runs. For a white run set the
deadline to the largest of $1/n$ and the following at most
three numbers, one per assigned gap. Take its earliest black
mark in that gap, converting a reflected height $v$ to $v^2/2$
and leaving an ordinary height unchanged. Use $z$ if absent.
Only assigned streams matter. This cap suffices to recover
all combined gap minima censored through $z$, because each
white mark above its corresponding black minimum loses.
An absent black minimum imposes only the global deadline.
We make this assertion up to null positive-height ties.

Each gap of either type has at least $c_{15}n/M$ sites of
each color. Indeed its rounded width in sites before trimming
is at least $cn/(2M)-O(1)$, trimming costs $O(R)$, and
rounding all half lengths costs $O(M)=o(n/M)$. This counts
ordinary sites on both sides if necessary. For an assigned
gap the probability of no black hit by deadline $x$ is bounded
by $\exp(-c_{16} n x/M)$. Within each run choose independent
tests on subblocks of sizes at most $B_x$ covering at least
a fixed fraction of its sites. For example take consecutive
blocks of that size, including a remainder, and use the
heavier parity. Nonadjacent blocks are independent since
$B_x>2R$. In a block of length $b'$ the hit probability is
at least $c_{17}b'x$ by \eqref{mesh:minimumlower} and the negligible
correction. The relevant ordinary halves are independent
when both occur in a single gap. This proves the tail bound
and also applies to the product experiment.

Thus for every white run its random cap $X$ satisfies
$\E X^j=O((M/n)^j)$, $j=1,2$. Conditional on black, apply
\eqref{mesh:runhell} to each white run and sum squared Hellinger
distances. Integration over the common black law gives an
upper bound on squared Hellinger distance for the combined
minima of
\[
        O\left(L\sum_{\rm white}
              (\E X+b\E X^2)\right)=O(M^2 L/n)=o(1).
\]
Repeat with colors reversed, now conditioning on the replaced
white runs. This completes the replacement by independent
streams. The random caps are used only for the comparison,
not as extra information in the observed orders.

\subsubsection*{A single time change per list}
We still have runs of very different lengths. Use the global
deadline $z$ and put $B=B_z$. Split long runs into independent
blocks of length $B$ and a remainder. There are $O(M L)$
blocks and the cost by \eqref{mesh:join} is $O(M L z/L)=o(1)$.
For type $s$ write $\Lambda_b(v)$ for minus the log survival
of the minimum on $b\le B$ consecutive sites through retained
height $v$, with $\Lambda_0=0$. The right ordinary stream
has the same run minimum law as the left. For $b+c\le B$,
\begin{equation}\label{mesh:additive}
 \|\mathrm d\Lambda_{b+c}-\mathrm d\Lambda_b-
                       \mathrm d\Lambda_c\|\le C_{18} z/L .
\end{equation}
Indeed \eqref{mesh:join} applies to the minimum. All survivals
are at least $1/2$, and dividing each finite arrival measure
by its survival transfers the variation bound to the continuous
hazard measures. The minimum of independent runs adds hazards.

Set $E_b=\|\mathrm d\Lambda_b-(b/B)\mathrm d\Lambda_B\|$.
Writing $B=qb+r$, $0\le r<b$, and iterating \eqref{mesh:additive}
gives $E_b\le C_{18} z/L+E_r/q$. In this recursion $q=1$
can occur only at the first step, so $E_b=O(z/L)$ uniformly.
Represent each minimum by the first event of a Poisson process
of its hazard measure. Replacing each by $(b/B)\mathrm
d\Lambda_B$ costs $O(M L z/L)=o(1)$ in aggregate.

In a gap, superposition now gives cumulative hazard $w H_s(v)$,
with $w$ the retained site count times $s/n$ and
$H_s=n\Lambda_B/(sB)$. The terminal $H_s$ is comparable
to $nz$ by \eqref{mesh:minimumlower} and the union bound. The sum
of absolute errors $|w-g|$ is $O((R+M)/n)$ by trimming and
rounding. Replacing by nominal widths costs $O((R+M)z)=o(1)$.
All gaps finish with probability tending to one for $C$
sufficiently large by the minimum spacing. The common
continuous cumulative hazard per list preserves the rankings,
completing the upper bound in Theorem~\ref{mesh:orderlimit}.

\subsection{The aligned lower bound}\label{proof:lower}
Use the equal cells of Section~\ref{mesh:alignment}. We prove
Theorem~\ref{mesh:matchtest}.

\begin{proof}
First suppose $q_n=m/\sqrt n$ stays bounded and
$q_n\sqrt L$ stays bounded below by a positive constant.
Use the same truncated fields as in Appendix~\ref{proof:streams},
but retain raw heights including zero. They agree with the
finite observations throughout the span with probability
$1-o(1)$ above the lower cutoff $v_0$ and the probability
of any mark below it is $o(1)$. All heights of interest lie
in the range of the inversion comparison. We take an ordinary
height threshold $t_0=m/n$.

\emph{An observable rank threshold.}
Let $r_n$ be the probability of at least one ordinary hit
by $t_0$ in a contiguous truncated run of $\lfloor wn/m\rfloor$
sites. It is bounded away from zero and one. The expected
count is $w+o(1)$ and the expected number of unordered pairs
is at most $O(1/L)+w^2/2+o(1)$ by the near-pair sum and
distant independence. Use a union bound and its first
Bonferroni correction. Each actual rounded cell has success
probability $r_n+O(m/n)$ since its length differs by at most
one. Only adjacent cell indicators can depend on one another,
so the variance of their sum is $O(m)$. With probability
tending to one every successful ordinary cell has ordinary
rank at most
\[
                 h_n=\lfloor m(r_n+n^{-1/8})\rfloor .
\]
This threshold is deterministic and requires no time observation.

\emph{Independent trials within a cell.}
Partition each cell into blocks of lengths between $D$ and $2D$,
$D=\lfloor n^{1/4}\rfloor$, then trim $2R$ on either side.
The retained blocks are independent. A block of retained
length $b$ reports its smallest reflected mark $Y$ if
$Y\le z_*=C\sqrt{K/n}$, and reports absence otherwise.
The probability of any reflected hit in the trimmed part is
$O(K R/D)+o(1)=o(1)$. The probability of two reporting blocks
in any one cell is $O(K^2/m)=o(1)$ by independence and
the union bound within blocks.

For a reporting block we need the following one-sided bound.
For $v_0\le v\le z_*$, in the sense of measures up to positive
errors of total mass $O(b^2\eta)$ per block,
\begin{align}
 \Pr(Y\in\dd v)&\le 2b v\dd v,\label{mesh:firstdensity}\\
 \Pr(Y\in\dd v,\ \text{ordinary hit in this block by }t_0)
   &\ge \tfrac12 b\min(t_0,v)\dd v.\label{mesh:signaldensity}
\end{align}
The first line is the sum of the individual upper bounds.
For the second, require $V_j$ to be the smallest \emph{right}
height in the block, equal to $v$, and $U_j\le\min(t_0,v)$.
Then $j$ wins the reflected block. Independently of every
right mark, the left test has probability at least $\min(t_0,v)$
by bilateral comparison, since truncation only removes constraints.
The sum over $j$ of the right minimum densities is at least
$b/2$ up to the indicated errors, by the proof of
\eqref{mesh:minimumlower} for ordinary marks. That argument applies
up to $z_*$ since $b z_*=o(1)$ and includes earlier competitors
below $v_0$. Thus even after selecting the first mark in a
block, the probability of an ordinary hit there is at least
$\tfrac14\min(1,t_0/v)$, with negligible integrated deficit.
More precisely the expectation of the sum over reporting
blocks of the positive parts of these conditional probability
shortfalls is $O(nD\eta)+o(1)$ by the two measure bounds and
the cost below $v_0$. Coupling Bernoulli indicators by uniforms
allows all such deficits to be charged to probability $o(1)$.

Choose $C$ sufficiently large. With probability tending to one,
for each $\lceil L\rceil\le k\le K$ the $k$th reported height
is at most $C\sqrt{k/n}$. Indeed at that height the expected
number of reporting blocks is at least $2k$ by the
type-two bound \eqref{mesh:minimumlower}, since the total retained
length is $(w+o(1))n$ and $b z_*^2=o(1)$. Apply the exponential
lower tail bound for independent indicators and sum over $k$.
The first $K$ reflected \emph{cells} are therefore recovered
from the reports except with probability tending to zero.

\emph{Background and matching.}
Condition on the vector of reports and consider the distinct
cells thus selected. The ordinary-hit indicators using just
retained sites are conditionally independent across these cells.
Outside the reporting block of any selected cell the retained
sites have ordinary success probability at least
\[
             r_n-O(R/D+D m/n+K/m).
\]
Indeed removing the trimmed sites and the reporting block costs
$O(R/D+D m/n)$ by their expected ordinary count. Conditioning
all the other blocks in the cell to have no report costs
$O(K/m)$ in variation by their unconditional report probability.
This background is conditionally independent of the successful
block. All these bounds use only the reports. Events concerning
trimmed marks and the empirical rank threshold are charged
unconditionally to the error, not imposed as extra conditioning.

Write $I_k$ for the indicator that the cell in reflected
position $k$ has ordinary rank at most $h_n$, and $p_n=h_n/m$.
Since $1-r_n$ is bounded below, the preceding estimates give
a coupling, except with probability tending to zero, in which
for all $\lceil L\rceil\le k\le K$,
\[
 I_k\ \ge\ B_k,\qquad
 B_k\text{ independent Bernoulli with means }
 p_n+c_1 q_n/\sqrt k-C_1 n^{-1/8}.
\]
Here $c_1>0$ can be chosen fixed, the displayed means are in
$(0,1)$ eventually, and the other error terms are $o(n^{-1/8})$.
To construct the coupling use independent uniforms for the
conditional hits, then sample the remaining data conditionally.
Use arbitrary independent uniforms on exceptional report vectors.

Under independent uniform rankings the $I_k$ are draws without
replacement from a population of success fraction $p_n$. They
can be replaced by independent indicators of that mean at cost
$O(K^2/m)$. Consider the observable
\[
 Z_n=\sum_{k=\lceil L\rceil}^{K}\frac{I_k-p_n}{\sqrt k},
       \qquad H=\sum_{k=\lceil L\rceil}^{K}1/k\sim L/12 .
\]
Its independent comparison has mean zero and variance
$p_n(1-p_n)H$. The lower comparison from $B_k$ has mean
$c_1 q_n H-O(n^{-1/8}\sqrt K)$ and variance
$(p_n(1-p_n)+o(1))H$. If $q_n\sqrt L\to\infty$, thresholding
halfway between these means gives vanishing error. For a
positive lower bound on $q_n\sqrt L$, the central limit theorem
for these bounded weighted summands gives a positive asymptotic
difference in the probabilities of $Z_n>0$. This also follows
by passing to subsequences on which $p_n$ and $q_n\sqrt L$
converge in the extended sense.

Finally if $q_n\to\infty$, the first reflected cell has height
$O_{\Pr}(n^{-1/2})$ by Theorem~\ref{mesh:poisson} on its fixed span.
At that height the matching ordinary cell has already been hit.
The number of ordinary hits by any fixed multiple of
$n^{-1/2}$ is $O_{\Pr}(\sqrt n)$ by the marginal bound.
Thus the ordinary rank divided by $m$ tends to zero, whereas
under independent rankings it is asymptotically uniform.
Testing at arbitrarily small fixed fractions proves distance
one in the limit. Subsequences complete the argument and the
lower bound of Theorem~\ref{mesh:orderlimit}.
\end{proof}

\section{The aligned experiment}\label{proof:aligned}
Use the intervals and ranks of Section~\ref{mesh:alignedlaw}.
We prove Theorem~\ref{mesh:profile} for
$m\sqrt{L/n}\to c\in(0,\infty)$ with $b=\lfloor wn/m\rfloor$.
Here $b$ is the shorter of the two possible integer lengths
after rounding.

\subsubsection*{Identical cells}
Now $\log b\sim L/2$ and $m\log b/b\to c^2/(2w)$.
Use the modifications of Appendix~\ref{proof:streams} with largest
deadline $z=C L/b$. The estimates are unchanged up to constants.
The two marks for a cell are its first $U$ and first $F$.
By \eqref{mesh:join} we can separate all cells at cost
$O(m z/L)=O(m/b)=o(1)$. Any cell with $b+1$ sites can lose
one end site at cost $O(1/b)$, for either kind of minimum.
Indeed, given its mark, the sites farther than $2R$ are
independent of it. The probability that none wins by deadline
$x$ is at most $e^{-c_1 b x}$ for $1/n\le x\le z$, using
the independent subblocks of Appendix~\ref{proof:streams}. Integrate
against the end-site measure, bounded by $\dd x$ or $2\dd x$
in deadline units. The part below $1/n$ is negligible too.
The probability that any cell is unfinished by $z$ tends to
zero for large $C$. Thus we can use $m$ independent identically
distributed pairs. Both marginal lists have the same respective
laws as in this approximation up to $o(1)$ in variation. This
proves the individual ranking assertion.

Let $P$ denote the law of one such pair $(u,v)$ of ordinary
and reflected minimum heights, and $Q$ the product of its
marginals. Under $Q$ transform them to independent unit
exponentials $X,Y$ by their respective cumulative hazards.
Randomize within any atom using fresh independent uniforms,
using the same rule under $P$. Original data can be recovered
by quantiles. Atom randomization affects no ranks except on
an event of probability $o(1)$ over all cells. On the
positive interior $u<v$ write $p_2,q_2$ for the two densities.
There is no singular part there, since either distinct ordinary
site marks are required or marks in independent halves.
The diagonal will be charged directly in probability.

\subsubsection*{A refinement of the local comparison}
For fixed $T>2$ take $x=T/b$, $v_*=\sqrt{2x}$.
For a finite $U_i=u$ uniformly for $u\le v\le v_*$,
\begin{equation}\label{mesh:minorlocal}
 \sum_{0<|k-i|\le 50R}\Pr(U_k\le v\mid U_i=u)=o(1).
\end{equation}
Only finitely many offsets still need work in the proof of
\eqref{mesh:massnear}. Given the original slope $d$ and contact
value $s_0$, the witness $(-r,l)$, $0\le r<R$, $1\le l\le R$,
has weights proportional to
\begin{equation}\label{mesh:pinweight}
        (r+l)e^{-dl}\frac{e^{dr}}{\exp(s_0 e^{dr})-1}.
\end{equation}
Take the common product of the left CDFs and right survivals
at $s_0$ out of the contact density. The Jacobian supplies
$s_0(r+l)$. Neither height thinning nor the contact restriction
changes the relative weights. The normalizer is at least a
constant times $L^3$ by restricting $r,l$ to $[L,2L]$.
Either index in a fixed end strip near zero contributes
$O_H(L^2)$ by geometric summation and the lower bound on $s_0$.
Thus for a fixed positive offset one can require at least
one free left clock in the short order test of
Appendix~\ref{proof:streams}, except with probability $O_H(1/L)$.
For a fixed negative offset one has a free right clock in
that test with the same exception. There is no need to omit
prospective witnesses for a probability bound. The same
minimum or quantile argument gives $O_H(L^{-1/4}+1/L)$
per fixed offset, proving \eqref{mesh:minorlocal}.

Let $A(u,v)$ sum the joint densities of $U_i=u,F_k=v$
over $0<|k-i|\le 50R$, extending the block stationarily.
For $v_0\le u\le x<v\le v_*$,
\begin{equation}\label{mesh:littleoff}
 A(u,v)\le C_2,\qquad
 \sup_{u}\int_x^{v_*} A(u,v)^2\,\frac{\dd v}{v}
                            =o(\log b).
\end{equation}
The supremum can be taken in the essential sense.
The opposite-half trigger contributes $o(1)$ by
\eqref{mesh:minorlocal}. The same-half trigger contributes at
most $v$ times the sum of the neighboring ordinary joint
densities. This is bounded by \eqref{mesh:markbound}. Its integral
against $\dd v/v$ is bounded by \eqref{mesh:massnear} since each
ordinary density integrates to the corresponding probability.
This step avoids needing a pointwise little-oh estimate
for a derivative.

\subsubsection*{The one-cell calculation}
On the rectangle
\[
             \mathcal D_T=\{v_0\le u\le T/b,\ T/b<v\le\sqrt{2T/b}\}
\]
we claim the following three estimates for fixed $T$:
\begin{align}
 X&=bu+o_T(1),\qquad Y=bv^2(1+o_T(1)),\label{mesh:quantile}\\
 q_2&=2 b^2 v e^{-bu-bv^2}(1+o_T(1)),\label{mesh:basejoint}\\
 p_2-q_2&=b e^{-bu}(1-bu)+ b\,E_b(u,v),\quad
 \int_{\mathcal D_T} E_b^2\, b\dd u\,\frac{\dd v}{v}
                           =o_T(\log b).\label{mesh:signed}
\end{align}
Here $o_T$ denotes a limit as $b\to\infty$ with $T$ fixed.
In the density displays we allow additive signed errors
of total mass in absolute value $o(1/b)$.

First consider one stream through height $t$ with $bt^s\le 2T$
on the retained interval. Its void probability is
$e^{-b t^s}+o_T(1)$ uniformly, also after omitting $O(R)$
sites. Partition into runs of length $\lfloor\sqrt b\rfloor$
and a remainder. Apply \eqref{mesh:join} through these heights.
The summed error vanishes. In a run of length $a'$ inclusion
and subtraction of pairs give hit probability
\[
 a't^s\big(1+O(L^{-s}+a't^s)\big)+O((a')^2\eta).
\]
Omitted sites cost $O(R t^s+R\eta)$. Multiplying the no-hit
probabilities gives the assertion. When $bt^s=o(1)$ directly
subtract pairs in the entire block to get the corresponding
relative estimate for the hit probability if $b\eta/t^s=o(1)$.
This suffices for \eqref{mesh:quantile} including $v$ just above $T/b$.

For the density of a winning mark at a given site, its raw
density is $s t^{s-1}$ up to $O(\eta)$ in variation. Keeping
only the far no-hit tests beyond $2R$ multiplies by the
preceding void probability, by independence. Restoring
competitors at distances at most $2R$ costs in density at
most $O(L^{-1})s t^{s-1}$ up to $O(R\eta)$ in variation,
by the derivative sum in \eqref{mesh:minimumlower}. This proves
\eqref{mesh:basejoint} by summing over sites and multiplying.

For \eqref{mesh:signed} keep the locations $i,j$ of the ordinary
and reflected winners only until summing the densities.
We detail the terms because the negative part of the leading
coefficient matters as much as the positive one.

\emph{Coincident winners.}
For $i=j$, the opposite half must trigger the maximum.
The raw density in $P$ is one up to the marginal errors.
The local competitors through distance $2R$ can be removed
at cost $O(1/L)$ in density up to the preceding small errors.
Indeed the ordinary competitors require $U_k\le u$ and
the reflected ones require $V_k\le v$, and we can apply
the one-stream derivative estimate on the appropriate half,
independently of the other pinned mark. Beyond $2R$ we
are independent of the two raw marks. The ordinary survival
there is $e^{-bu}+o_T(1)$ and any reflected hit costs
$O(bv^2)$. In $Q$ the contribution per site is at most $2v$.
The sum is therefore
\[
                b\{e^{-bu}+o_T(1)+O_T(bv^2)\}
\]
up to the stated small measure errors. Throughout this proof
$bv^2$ has bounded squared integral against $b\dd u\,\dd v/v$
on $\mathcal D_T$. For $0<|i-j|\le 12R$ use \eqref{mesh:littleoff}
for $P$ and the bound $O(Rv)$ per $i$ for $Q$.
After dividing by $b$ these contributions also meet the
error estimate in \eqref{mesh:signed}.

\emph{Separated winners.}
For $|i-j|>12R$ use the center tests and far tests from
Appendix~\ref{proof:streams}. Both local laws initially coincide.
The far absence probability changes by at most $O_T(1/\sqrt b)$
by the replacement in pieces of length $R^3$.
That proof uses the uniform marginal bounds and $x=T/b$,
without a smallness requirement on $bx$.
The raw density is at most $2v$, so after summing and dividing
by $b$ the error is $O_T(\sqrt b\,v)$, of bounded squared
integral. Restoring own-stream comparisons at distances in
$(2R,4R]$ costs $O_T(R/b)$ relative to the raw bounds.
Restoring the reflected tests near $i$ costs $O_T(1/\sqrt b)$
relative to the raw bounds by \eqref{mesh:massnear} and the
opposite-half height. In $Q$ restoring the ordinary tests
near $j$ costs $O_T(R/b)$ on this relative scale as well.

In $P$ first subtract the part with $U_j\le u$. Since
$v>u$, the mark at $j$ is then triggered by $V_j=v$.
Before restoring the other skipped tests this subtraction
has density per pair
\[
              u\{e^{-bu}+o_T(1)+O_T(bv^2)\}.
\]
Indeed $U_j\le u$ costs $u$ up to the one-site error.
The density of $V_j$ is one up to that error in variation.
Earlier local competitors of the reflected winner are
bounded using only the right half conditional on $V_j=v$,
so their integrated local density loss retains the factor $u$.
The local ordinary winner at $i$ has the same one-stream
estimate, independently. The far ordinary survival contributes
$e^{-bu}+o_T(1)$ and dropping the far reflected tests costs
$O_T(bv^2)$. The remaining ordinary competitors near $j$
at sites different from $j$ contribute per pair at most
$\int_{v_0}^u A(t,v)\dd t$, by independence of the raw mark
at $i$. After summing and dividing by $b$, the square of
this last bound integrates to $o_T(\log b)$ by
Cauchy--Schwarz and \eqref{mesh:littleoff} since $bu\le T$.
There are $b^2+O(bR)$ separated ordered pairs. The subtracted
leading term is thus $b^2 u e^{-bu}$.

All uses of the small one-site and pair errors in these density
comparisons are additions of measures, multiplication by bounded
probabilities or independent mark measures, or restriction
and integration. There are at most $O(b^2 R^2)$ such terms,
hence their total variation is $o(1/b)$. This proves
\eqref{mesh:signed}. In particular replacing the negative term by
zero would give the wrong centered function of the ordinary rank.

\subsubsection*{A product experiment with explicit density}
We pass from the local calculation to a comparison on the
whole range. For $A=T+1$ and $\alpha_b=(\log b)^4/b$ put
\[
 f_T(x)=\begin{cases}
    1-x,&x\le A,\\
    1-A-\min(x-A,1)/(1-e^{-1}),&x>A,
 \end{cases}
 \qquad
 h_b(y)=y^{-1/2}\mathbf 1_{\{\alpha_b\le y\le1\}} .
\]
For a unit exponential $X$, $\E f_T(X)=0$ by memorylessness.
For an independent copy $Y$ write $\bar h_b=\E h_b(Y)=O(1)$.
Consider a law $P_T$ with density relative to $Q$ given by
\begin{equation}\label{mesh:proxyratio}
 1+\Delta_b,\qquad
 \Delta_b=\frac{f_T(X)(h_b(Y)-\bar h_b)}{2\sqrt b}.
\end{equation}
This is positive for large $b$, with the same two marginals.
In the randomized description take the underlying space to
include the two auxiliary uniforms. We claim
\begin{equation}\label{mesh:proxybound}
 \lim_{T\to\infty}\limsup_{b\to\infty}
                \frac b{\log b}H^2(P,P_T)=0 .
\end{equation}

First, the contribution from $v\le T/b$ is $O_T(1/b)$
by the marginal bound for either law. On $\mathcal D_T$
insert \eqref{mesh:quantile}--\eqref{mesh:basejoint} into $q_2\Delta_b$.
The centering of $h_b$ contributes only $O_T(1/b)$ in
squared Hellinger distance. On the support of $h_b$ the
remaining density difference is
\[
 b e^{-bu-bv^2}\{1-bu+o_T(1)\}
\]
up to the small measure errors. Replacing $e^{-bv^2}$
by one adds $O_T(bv^2)$ inside the braces.
The part where $h_b=0$ has $\dd v/v$ measure
$O_T(1+\log\log b)$, by \eqref{mesh:quantile} and the choice of
$\alpha_b$. Consequently \eqref{mesh:signed} gives a discrepancy
of $b$ times a function of squared integral $o_T(\log b)$
against $b\dd u\,\dd v/v$, apart from measure errors.
Squaring and dividing by $b^2 v$ gives $o_T(\log b/b)$.
This use of the denominator is justified by \eqref{mesh:basejoint}
and \eqref{mesh:proxyratio}, since on the rectangle the smooth
lower bound is $c_T b^2 v$. If needed one can fill the
deficit of the $P_T$ density from that lower bound at
$L^1$ cost $o(1/b)$ and use \eqref{mesh:spliterror} on finite
measures. The same cost bounds the resulting squared
Hellinger error.

For the tails we need a bound on the discrepancy, not just
on the mass. Let $E$ be the event $u>T/b$ or $v>\sqrt{2T/b}$,
including unfinished marks. We show
\begin{equation}\label{mesh:taildist}
 \int_E(\sqrt{\dd P}-\sqrt{\dd Q})^2
  \le O(1/b)+C_3(1+T^2)e^{-c_3 T}\frac{\log b}{b}.
\end{equation}
Split the cell into two independent half cells by \eqref{mesh:join}
through $z$ with variation cost $O(1/b)$ for each law.
Replace by independent streams in one half at a time.
Conditional on the other half the comparison only needs
its random cap $Z$ in deadline units, as for \eqref{mesh:runhell}.
The restricted squared distance contracts under taking minima.
For this restricted comparison we can also require $Z>T/b$,
because otherwise $E$ is impossible. The subblock argument gives
$\Pr(Z>t)\le2e^{-c_4 bt}$ for $1/n\le t<z$. Thus the cost is
at most a constant times
\[
 L\,\E[(1+b Z)Z\,\mathbf 1_{\{Z>T/b\}}]
  \le C_5(1+T^2)e^{-c_5 T}L/b .
\]
Apply the triangle inequality for the restricted square-root
norm. This proves \eqref{mesh:taildist} with adjusted constants.
Under $Q$, the same event implies $X>T/2$ or $Y>T$
for large $b$, by the marginal void estimates. For $P_T$
versus $Q$ integrate $\Delta_b^2$ on this set. Use
$|f_T|\le T+3$, $\E h_b^2=O(\log b)$, and $h_b=0$ for $Y>T$.
The resulting $O((T+3)^2e^{-T/2}\log b/b)$ bound finishes
\eqref{mesh:proxybound}.

\subsubsection*{The score can be read from ranks}
For fixed $T$, under $Q^{\otimes m}$ the log likelihood for
$P_T^{\otimes m}$ is the sum of $\log(1+\Delta_b)$ over
the cells. The increments $\Delta_b$ have mean zero, maximum
absolute value $O_T((\log b)^{-2})$ and
\[
 m\E\Delta_b^2\longrightarrow I_T
     =\frac{c^2}{8w}\E f_T(X)^2,
 \qquad
 \operatorname{Var} h_b(Y)=\log b+O(\log\log b).
\]
The variance follows by integrating $e^{-y}/y$ between
$\alpha_b$ and one. Taylor expansion and the bounded triangular
array central limit theorem give
\begin{equation}\label{mesh:ranklan}
 \log\frac{\dd P_T^{\otimes m}}{\dd Q^{\otimes m}}
  =\sum_{i=1}^m\Delta_{b,i}-I_T/2+o_{\Pr}(1)
  \ \Longrightarrow\ N(-I_T/2,I_T).
\end{equation}
Indeed the expected sum of absolute cubic terms and the
variance of the quadratic sum tend to zero.

Set $x_k=-\log(1-k/(m+1))$. For $1\le k\le m$ let
$F_k,H_k$ be $f_T(x_k),h_b(x_k)$ respectively, each centered
by its own arithmetic mean over $k$. We claim
\begin{equation}\label{mesh:rankeffective}
 \sum_{i=1}^m\Delta_{b,i}
       -\frac{1}{2\sqrt b}\sum_{i=1}^m F_{R_i}H_{S_i}
                  \longrightarrow0
        \quad\text{in ideal probability.}
\end{equation}
Under the product null, the sorted samples and the uniform
permutation matching them are independent. Replacing the
population means by the two sample means costs
$O_{\Pr}(\sqrt{\log b/b})$ in the statistic, by their variances.
Write $X_{(k)},Y_{(k)}$ for the order statistics. We have
\begin{align*}
 m^{-1}\sum_k(f_T(X_{(k)})-f_T(x_k))^2&=o_{\Pr}(1),\\
 m^{-1}\sum_k(h_b(Y_{(k)})-h_b(x_k))^2&=o_{\Pr}(\log b).
\end{align*}
For the first use uniform convergence of uniform order
statistics and continuity of the bounded function of the
uniform quantile, constant near one. For the second,
$m\alpha_b$ is of order $(\log b)^3$. With probability
tending to one, uniformly for $m\alpha_b/2\le k\le 0.8m$,
the uniform order statistics $1-e^{-Y_{(k)}}$ are within
a relative $(\log b)^{-1/2}$ of $k/(m+1)$. This follows by
binomial tail bounds and a union bound, with error
$O(m e^{-c_6(\log b)^2})$. By monotonicity ranks outside
this range cannot enter the support. Inside the range the
exponential quantiles therefore have relative error
$O((\log b)^{-1/2})$. Away from crossings of the two truncation
endpoints this gives squared error at most $O(1/\log b)$
times the deterministic squared weight. Its grid average
is $O(\log b)$ by harmonic summation. Crossings occur only
in relative strips of that width about $\alpha_b$ and one,
contributing $O((\log b)^{-1/2}+1/(m\alpha_b))$ in grid average.

Centering only decreases each squared-error sum.
For centered arrays $a,d$ and a uniform permutation $\pi$,
\[
 \E\Big(\sum_k a_k d_{\pi(k)}\Big)^2
            =\frac{\sum_k a_k^2\sum_k d_k^2}{m-1}.
\]
Insert the two array errors one at a time, conditioning on
the sorted data. Since $m\log b/b$ is bounded, conditional
Chebyshev proves \eqref{mesh:rankeffective}.

The likelihood test from \eqref{mesh:ranklan} can therefore be
implemented to vanishing error by comparing the rank score
in \eqref{mesh:rankeffective} with $I_T/2$. This follows as in
Theorem~\ref{mesh:scale}, since the limiting likelihood has mean
one. Both the full and rank distances for the proxy tend to
$2\Phi(\sqrt{I_T}/2)-1$. Finally $I_T\to I$ by convergence
of $f_T$ to $1-X$ in mean square. The product error from
\eqref{mesh:proxybound} tends to zero in the successive limits
since $m\log b/b$ stays bounded. The triangle inequality
gives \eqref{mesh:rankdistance} for the original experiments,
with a single limit in $n$. This proves Theorem~\ref{mesh:profile}.

\subsubsection*{Replacing the ordinary array}
For Corollary~\ref{mesh:singletest} keep the cutoff in $H_k$
and use the centered values of $1-x_k$ in $F_k$.

\begin{proof}
The deterministic grid mean squared difference between the
untruncated and truncated first arrays has limit bounded by
$\E[(1-X-f_T(X))^2]$.
This follows by Riemann summation, bounding the last strip
by integration of $C(1+|\log(1-r)|^2)$.
The permutation variance formula therefore makes the change
negligible in the successive limits under the null.
For fixed $T$, \eqref{mesh:ranklan} and the mean-one limiting
likelihood shift the limiting score by $I_T$ under the proxy.
Indeed multiply bounded test functions by the likelihood
and use uniform integrability. Errors from changing the
first array also vanish there as $T$ increases, since the
second moment of the product likelihood under the null tends
to $e^{I_T}$, bounded in $T$. Now use \eqref{mesh:proxybound}.
Comparing the two normal tails at $I/2$ gives the claim.
\end{proof}

\section{The joint law for two meshes}\label{proof:overlap}
\subsection{Comparing fragments of the two lists}\label{proof:fragments}
We prove Theorem~\ref{mesh:meshprofile}, with $L=\log n$ and
$b=\lceil\sqrt{n\log n}\rceil$. The trimming and calibration
below let us use the comparison of Section~\ref{mesh:coarseproof}
before passing to the final observations.

\subsubsection*{Common clocks and basic bounds}
Throughout the proof constants may depend on the spacing
bound and on a fixed upper bound for $m_s/N$. Absent lists
are allowed. Every nonempty gap has at least $\gamma b$
sites for some $\gamma>0$. Use the fields in
Appendix~\ref{proof:streams} with the maximal deadline $z=C L/b$,
enlarging constants as necessary. Trim the ends and seam
as there. We use actual retained site counts provisionally,
so the minimum length bound holds with a smaller $\gamma$.
At the end the omitted $O(R)$ sites make no difference.

Put $B_*=\lfloor1/(64z)\rfloor$. For type $s$ let $H_s(v)$
be the cumulative hazard for the minimum in a run of length
$B_*$, divided by $B_*$, in height $v$ up to the maximal deadline.
Its terminal value is at least $c_0 z$ by \eqref{mesh:minimumlower}.
A comparison gap of length $a$ has survival $\exp(-a H_s(v))$.
Equivalently, invert $H_s$ on a unit exponential divided by
$a$, censoring if necessary. This prescription commutes with
joining gaps by taking minima and adding lengths. Uniformly
on a fixed deadline $T/b$, its hazard density per site is
\begin{equation}\label{mesh:calibration}
 \mathrm dH_s(v)=(1+o_T(1))s v^{s-1}\dd v
\end{equation}
on the retained interval up to $O(B_*\eta)$ in variation.
Indeed use both the upper sum of individual densities and
the pair subtraction of \eqref{mesh:minimumlower}. The relative
loss is $O(L^{-1}+B_*T/b)=o_T(1)$ and the survival is
$1-o_T(1)$.

For $\gamma b\le a\le C_0 b$ the one-gap law differs from
the prescription by $O(1/b)$ in total variation. This remains
true if the gap already consists of a bounded number of
independent fragments. To see the improvement over a direct
junction sum, split the gap into independent blocks of length
$B_*$ and a remainder in each fragment. In \eqref{mesh:join} a
test of the gap minimum has a nonzero mixed difference only
if \emph{both} boundary bands hit before the minimum outside
the bands. Use as deadline $Z$ the first hit farther than
$4R$ from the junction in the current run or in any other
independent run of the gap, capped at $z$ and raised to
at least $1/n$. These far tests are independent of both
bands, in both experiments. They cover at least $\gamma b/2$
sites at every split. Thus $\Pr(Z>x)\le e^{-c_1 b x}$ for
$1/n\le x<z$ by the independent subblock argument, and
$\E Z=O(1/b)$. The boundary-pair sum in \eqref{mesh:join}
now costs $O(1/(b L))$ per junction. There are $O(L)$
junctions. For the bounded number of remainders apply
\eqref{mesh:additive} and its remainder recursion at deadline $z$,
paying $O(z/L)=O(1/b)$ per remainder. This proves the claim
without dividing by a small terminal survival.

The matrix in \eqref{mesh:information} satisfies
\begin{equation}\label{mesh:opbounds}
 \|B\|_{\rm op}^2=O(1/b),\qquad
 \|B\|_{\rm F}^2=O(N/b),\qquad
 \max_i\sum_j B_{ij}=O(1/\sqrt b).
\end{equation}
For the first, apply weighted Cauchy--Schwarz in each row
with weights $r_{ij}/a_i$, then use the column count bound.
The second follows by summing squared row norms. In particular
$I_n$ is bounded. These estimates also hold if some overlaps
are reduced or removed.

\subsubsection*{The comparison law}
With independent unit exponentials $X_i,Y_j$ use the calibrated
clocks with $X_i/a_i,Y_j/d_j$ as inputs. Use the scores and
density in \eqref{mesh:rowlaw}. For a positive integer $k$ we
also use the same centered score $h_{k\alpha}$ at cutoff
$k\alpha$. For $k=1$ the change from the centered $h_b$ in
Appendix~\ref{proof:aligned} at the same reference length has
bounded mean square.

Each factor differs from one by $O_T((\log b)^{-2})$
by \eqref{mesh:opbounds}. The density integrates to one by
conditioning on $Y$. We show that the actual joint clock law
is approximated in total variation by its pushforward under
the calibrated clocks, with error tending to zero as $n\to\infty$
then $T\to\infty$. We first do this for gaps between
$\gamma b$ and $C_0 b$, with no restriction on intersection sizes.

\subsubsection*{From a fragment to a group of cells}
Cut the common half interval wherever the assignments of the
three streams change. We may impose independence at these
$O(N)$ junctions by \eqref{mesh:join}, at total cost $O(N/b)=o(1)$.
Each resulting fragment has fixed assignments and some streams
may be unused. A fragment with an observed stream has length
at most $C_0 b$ under the present bounds. We compute the
discrepancy for any bounded number of cells made from a bounded
number of such fragments. All constants in the next comparison
can depend on these bounds and on $T$.

Censor at deadline $x=T/b$. In this calculation set any
reflected hit of height at most $x$ to infinity at cost
$O_T(1/b)$ per fragment. On each ordinary coordinate use the
reference measure $b\dd u$ on $[0,x]$ plus a unit atom
at infinity, and on a reflected coordinate use $b v\dd v$
on $(x,\sqrt{2x}]$ plus a unit atom at infinity. Write $\nu$
for their product in the dimension being used. Say an error
is negligible here if it is the sum of a signed measure of
variation $o_T(\log b/b)$ and a density of $L^2(\nu)$ norm
$o_T(\sqrt{\log b/b})$. All reference measures have bounded
total mass. Harmless changes on $[0,v_0)$ cost $O_T(bv_0)$
per coordinate.

For a fragment of $l$ sites write $M_l$ for the ordinary
comparison measure of survival $e^{-l u}$ up to $x$ and
$D_l$ for the signed measure with cumulative function
$u e^{-lu}$ there and total mass zero. Thus
\[
 D_l(\dd u)=(1-lu)e^{-lu}\dd u \quad(0<u<x),\qquad
 D_l(\{\infty\})=-x e^{-lx}.
\]
The joint law of the three censored minima minus the product
of its actual marginals, up to negligible error, is
\begin{equation}\label{mesh:fragment}
 l(D_l\otimes M_l+M_l\otimes D_l)\otimes
                  \mathbf 1_{\{x<v\le\sqrt{2x}\}}\dd v .
\end{equation}
This estimate uses the reference $b$ in the error norm, even
for $l$ much smaller than $b$.

To prove \eqref{mesh:fragment}, first keep one ordinary coordinate
and the reflected one. The calculation of \eqref{mesh:signed}
applies on the finite rectangle with $l$ choices per site
instead of $b$. The remaining void factor is $e^{-lu}+o_T(1)$
by the same subblock proof, uniformly for $l\le C_0 b$.
The coincidence count is $l$, the separated count is
$l^2+O(lR)$, and the subtraction per separated pair still
carries the factor $u$. All discarded terms in the squared
integral bound are uniform since the counts are at most
constant multiples of the old ones, the cutoff is still $T/b$
and no small $l$ appears in a denominator. We obtain
$l D_l(\dd u)\dd v$ on the finite rectangle.

Here are details for two ordinary winners at heights $u,w\le x$
and a reflected winner at $v>x$. We work relative to the three
finite reference factors. By the local coincidence estimate of
Appendix~\ref{proof:streams}, configurations in which both ordinary
winners are within $50R$ of the reflected site cost
$O_T(l x^2)=O_T(1/b)$ in probability, in either law.
If one ordinary winner coincides with the reflected site,
the other far ordinary winner contributes its raw density,
and the far survival becomes $e^{-l(u+w)}+o_T(1)$, up to
$O_T(bv^2)$ from the reflected tests. The local losses have the
same $O(L^{-1})$ bound as in \eqref{mesh:signed}. At the coincident
site the opposite height equals $v$, so any neighboring
competitor in its ordinary stream must also beat $v$.
At the distant ordinary center one uses the one-stream estimate.
Thus the two coincident cases contribute
$2l^2 e^{-l(u+w)}$ in Lebesgue density at leading order.
The $O(lR)$ count error is negligible. Noncoincident close
pairs use \eqref{mesh:littleoff} with at most $l$ choices for
the other, independent raw mark.

For a reflected site separated from both ordinary sites
by more than $12R$ the two center tests of the ordinary
streams are independent even if those centers are close.
The far absence comparison of Appendix~\ref{proof:streams} costs
$O_T(b^{-1/2})$ relative to the raw bounds. At the reflected
site first subtract a competing hit in either ordinary
stream. The two tests are disjoint since $v>x$. Their
summed density per triple, at leading order, is
$(u+w)e^{-l(u+w)}$. For the first of these terms the
opposite mark equals $v$ and the ordinary hit costs $u$.
The other term reverses the roles. Local losses retain those
factors exactly as in the separated calculation of
\eqref{mesh:signed}. There are $l^3+O(l^2R)$ choices.
For clarity the remaining restoration errors are as follows.
\begin{itemize}
\item Own-stream tests farther than $2R$ from the corresponding
winner and away from cross interactions cost $O_T(R/b)$
relative to raw bounds.
\item A reflected competitor near just one ordinary center
costs $O_T(1/\sqrt b)$ by \eqref{mesh:massnear}. When both ordinary
centers are within $50R$ of the competitor, the triple estimate
costs $O_T(1/b)$ in variation. A separate far reflected
winner multiplies this by at most $2lx$ as before.
\item Ordinary competitors near the reflected center at distinct
sites have summed density at most
$\int_0^u A(t,v)\dd t+\int_0^w A(t,v)\dd t$ per triple,
with the other raw densities bounded by one. The same bound
in the independent experiment can be replaced by $O_T(Rv/b)$.
\end{itemize}
After summing, relative errors $O_T(b^{-1/2}+R/b)$ against
the raw bounds have squared integral $O_T(1/b)$.
The near terms after normalization are bounded by constants
times $A(u,v)/(bv)$ or
$b\int_0^u A(t,v)\dd t/(bv)$ and their reversed versions.
Their squared integrals are $o_T(\log b/b)$ by
\eqref{mesh:littleoff}. The same conclusion holds for
$(o_T(1)+O_T(bv^2))/(bv)$ from the void estimates.
The small one-site and pair measure errors summed over even
$O(b^3 R^2)$ terms are negligible. Thus the finite density
at leading order is
\[
           l^2 e^{-l(u+w)}(2-lu-lw),
\]
as required.

Patterns with an ordinary absence follow by subtraction
from the lower dimensional marginals. Integrating out a
coordinate preserves negligible errors by Cauchy--Schwarz.
For reflected absence subtract all the finite reflected
terms from the ordinary law, which is exactly independent.
The leading integral removed is bounded in density relative
to the ordinary reference by $O_T(b^{-1/2})$. This is
negligible as well. This proves \eqref{mesh:fragment}.

Take minima over fragments.
Each discrepancy has variation $o_T(\sqrt{\log b/b})$,
since the leading measure in \eqref{mesh:fragment} has variation
$O_T(1/\sqrt b)$. In expanding the product of fragment laws,
all terms with two or more discrepancies therefore cost
$o_T(\log b/b)$. A single negligible error remains negligible
after taking minima with the other independent marginal
coordinates. Indeed each marginal is bounded by a constant
times its reference by the union bound on raw densities,
and the product reference pushes to at most a bounded multiple
of the new reference. Apply Cauchy--Schwarz on the fibers.
In terms with a single leading discrepancy we may use the
smooth marginal densities of survival $e^{-lu}$ and $e^{-lv^2}$
in the other fragments. Their density errors are $o_T(1)$
relative to the references apart from negligible variation
by the one-stream argument for \eqref{mesh:basejoint}, uniform for
$l\le C_0 b$. Multiplying by a leading term of norm
$O_T(\sqrt{\log b/b})$ is sufficient here.

Taking the minimum of $D_l$ with an independent $M_r$
gives $D_{l+r}$ because the signed survival multiplies.
This also handles a single ordinary gap present in both halves.
Taking the minimum of the last factor $\dd v$ in
\eqref{mesh:fragment} with another reflected minimum changes its
finite density by $O_T(bv^2+\sqrt b\,v)$, since the mass of
that factor is $O_T(b^{-1/2})$ and the other density is
$O_T(bv)$. This costs only $O_T(1/b)$ in squared norm after
the other normalizations. Thus fragment lengths add
\emph{before} squaring. For each incident pair the leading
term is
\[
                    r_{ij}D_{a_i}(\dd u_i)\dd v_j
\]
times the other marginal factors. If only a subset of
fragments shares noise, count only those overlaps.

Dividing by the exponential marginal densities of that
pair gives
\[
 \frac{r_{ij}}{2a_i d_j v_j}(1-a_i u_i)e^{d_j v_j^2}
\]
for finite $u_i$, with the following convention at ordinary absence. The ratio of $D_{a_i}$
to $M_{a_i}$ is $-x$ there, hence use $-a_i x$ instead of
$1-a_i u_i$. The factor $e^{d_j v_j^2}$ can be dropped
at squared cost $O_T(1/b)$. This gives the desired coefficient
$B_{ij}$ times $1-a_i u_i$ and $(d_j v_j^2)^{-1/2}$.

On the rectangle where all group clocks are present by
$T/b$, the preceding calculation and \eqref{mesh:calibration}
give precisely the linear terms of \eqref{mesh:rowlaw} with
$f_{C_0 T}$, taking $C_0\ge1$. Here are the error details.
The independent reference laws for entire gaps may first
be replaced by the calibrated ones at variation cost $O_T(1/b)$.
Their densities on this rectangle are bounded below by a
positive constant times the product reference, apart from
negligible deficits, since all whole lengths are between
$\gamma b$ and $C_0 b$. The leading terms use
$X_i=a_i u_i+o_T(1)$ and $Y_j=d_jv_j^2(1+o_T(1))$
for $v_j>x$, by \eqref{mesh:calibration}. The centering of $h_\alpha$
costs $O_T(1/b)$ in squared norm including coefficients,
and clipping at $\alpha$ affects a range of $\dd v/v$ measure
$O_T(1+\log\log b)$ at the bottom. The additional factor
from allowing $Y_j>1$ is bounded in mean square there.
Terms with two or more distinct rows in the density expansion
of \eqref{mesh:rowlaw} are negligible since the group is bounded,
all individual perturbations are uniformly $o_T(1)$, and
each squared norm is $O_T(\log b/b)$. Use \eqref{mesh:spliterror}
with the filled lower bound on the comparison density, as
in \eqref{mesh:proxybound}. This proves a group squared Hellinger
error $o_T(\log b/b)$ on the rectangle. The removed very early
reflected marks have probability $O_T(1/b)$ for either law.

The complement with a late clock has discrepancy bounded
as in \eqref{mesh:taildist}. For detail, bisect the bounded number
of fragments and impose independence by \eqref{mesh:join} at cost
$O(1/b)$. Use the largest cap from the opposite color over
all cells of the group. Each has at least $\gamma b/3$ sites
of that color. On the event of a late clock this cap exceeds
$T/b$. The argument of \eqref{mesh:runhell} summed over the
bounded group gives the tail bound
$O(1/b)+C(1+T^2)e^{-c T}(\log b)/b$ for the actual law
versus independent streams. For the density \eqref{mesh:rowlaw}
against the independent calibrated law, lateness requires
some exponential above $cT$. Apply the second moment of
each perturbation on this event as in \eqref{mesh:taildist},
using independence, $|f_{C_0 T}|=O(1+T)$ and bounded $h_\alpha$
at large arguments. Summing these bounds proves vanishing
total product error over $O(N)$ independent bounded groups
as $n\to\infty$ then $T\to\infty$.

\subsubsection*{Where the groups end}
To justify the bounded-group reduction cut the common half
interval into boxes of length $\lfloor K b\rfloor$, with a
possible last remainder, for fixed large $K$. A gap crossing
a box boundary is exceptional. If an ordinary gap crosses the
fold its mirror indices are still in an interval of length
at most $C_0 b+O(R)$. There are $O(N/K+1)$ exceptional gaps.
Replace the three streams by independent streams in every
fragment incident to any exceptional gap. All these fragments
lie within $O(C_0 b)$ of a box boundary. There are only a
bounded number per boundary by lower spacing on each half.
This replacement costs $O(1/K)+o(1)$ in squared Hellinger
distance. Indeed bisect fragments and use the conditional
two-color argument of Appendix~\ref{proof:streams}, now replacing
only the indicated runs. The caps have first two moments
$O(1/b),O(1/b^2)$ and the cost from \eqref{mesh:runhell} is
$O(L/b)$ per replaced fragment. The splitting costs at
$z$ sum to $O(N/b)$. The same comparison works when some
streams were independent already.

Exceptional gaps are now independent singletons and the
remaining dependencies are inside boxes. For fixed $K$
there are only boundedly many cells and fragments per group.
The previous calculation therefore applies with $B'$ formed
from the retained overlaps. Restoring $B$ in \eqref{mesh:rowlaw}
costs $O(1/K)+o(1)$ in squared Hellinger distance. Conditional
on $Y$, compare the independent row likelihoods, which are
bounded below by $1/2$ for large $n$. On integration the
bound is $C\log b\|B-B'\|_{\rm F}^2$, by centering and
$\sup_T\E f_T^2<\infty$. Only $O(N/K+1)$ rows are affected
and each has squared norm $O(1/b)$. Let $K$ increase after
the preceding limits. This proves the claimed approximation
for all comparable lengths.

\subsection{Merging gaps and reading the score}\label{proof:merge}
Take minima as in Section~\ref{mesh:coarseproof}. We can merge
the reflected gaps after interchanging the roles of rows
and columns in the product.

\subsubsection*{Changing the conditioning direction}
We give an elementary fact about \eqref{mesh:rowlaw}. Allow column
$j$ to use $h_{k_j\alpha}$ with positive integers $k_j$ satisfying
$\sum_j k_j=O(N)$ and
$\sum_i B_{ij}\le C\sqrt{k_j/b}$. The latter holds for
comparable gaps with $k_j=1$, and for a column obtained by
joining $k_j$ comparable reflected gaps. Keep
\eqref{mesh:opbounds}. Put $F_i=f_T(X_i)$, $J_j=h_{k_j\alpha}(Y_j)$.
The two densities
\begin{equation}\label{mesh:twoforms}
   \prod_i(1+F_i(BJ)_i),\qquad
   \prod_j(1+J_j(B^\top F)_j)
\end{equation}
are asymptotically equivalent in variation for fixed $T$.
To see this let $S=F^\top B J$, $\sigma_T^2=\E f_T(X)^2$.
The maximum size of a factor perturbation in either product
is $O_T((\log b)^{-2})$. Also
\[
 \E J_j^2=\log b+O(1+\log\log b+\log k_j),\qquad
 \E J_j^4\le C b/(\log b)^4 .
\]
These follow by splitting the exponential integral at
$k_j\alpha$, using the same bounds if that exceeds one.
Thus $\E S^2=\sigma_T^2 I_n+o(1)$ since each column has
squared norm $O(1/b)$ and $\sum_j\log k_j=O(N)$.

Both sums of squared perturbations concentrate about
$\E S^2$. For rows, condition on $J$. The expected conditional
variance of the sum is $o(1)$ by the maximum bound and bounded
second moment of $S$. Its conditional expectation is
$\sigma_T^2\|BJ\|^2$. The variance of this quadratic form
is bounded by
\[
 C_T (\max_j\E J_j^4)\|B\|_{\rm op}^2\|B\|_{\rm F}^2=o(1),
\]
by expanding and pairing independent centered indices.
For columns condition instead on $F$. The conditional
expectation uses $B\,\mathrm{diag}(\E J_j^2) B^\top$, and
the corresponding variance bound is
$C_T(\log b)^2\|B\|_{\rm op}^2\|B\|_{\rm F}^2=o(1)$.
The same maximum bound controls the conditional variation.

Consequently the log of either density is
$S-\sigma_T^2 I_n/2+o_{\Pr}(1)$. Along a subsequence with
$I_n\to I$, $S\Rightarrow N(0,\sigma_T^2 I)$ by conditioning
on $J$, since the conditional variance concentrates and the
summands are uniformly small. Equivalently one can expand
the conditional characteristic functions to second order.
Both likelihoods have a common mean-one lognormal limit,
allowing the constant one. They are therefore uniformly
integrable and differ by $o(1)$ in $L^1$. This proves
the assertion on every subsequence.

\subsubsection*{Joining reflected gaps}
Start with the refinement into cells of comparable size.
Write a capital index for a merged gap and use
$D_J=\sum_{j\in J}d_j$, $q_j=d_j/D_J$ and $k_J=|J|$.
For now keep all ordinary cells fine. Conditional on their
exponentials use the column form of \eqref{mesh:twoforms} with
$\mu_j=(B^\top F)_j$. Thus $|\mu_j|\le C_T/\sqrt b$.
Under the null the merged reflected variable
$Y_J=D_J\min_{j\in J} Y_j/d_j$ is unit exponential.
Given $Y_J=y$, the winner has probabilities $q_j$,
its input is $q_j y$, and every other input is its own
$q_i y$ plus a fresh unit exponential. Hence the exact
conditional likelihood of this merged variable is
\begin{equation}\label{mesh:columnmerge}
 \sum_{j\in J}q_j(1+\mu_j h_\alpha(q_j y))
              \prod_{l\in J\setminus\{j\}}
                         (1+\mu_l H(q_l y)),\qquad
 H(t)=\E h_\alpha(t+Y).
\end{equation}

The centered survival average satisfies
$|H(t)|\le C\min(\sqrt t,1)$. For $t\le1$ shift the exponential
integral, bounding the removed part by $\int_0^t u^{-1/2}\dd u$.
For larger $t$ use boundedness there. Thus
$\sum_l |\mu_l H(q_l y)|\le C_T\sqrt{k_J y/b}$.
The product in \eqref{mesh:columnmerge} differs from one by at
most $r e^r$ with $r=C_T\sqrt{k_J y/b}$. Its omission has
integrated squared cost $O_T(k_J/b)$ since
$k_J/b=O(N/b)=o(1)$, $Y_J$ is exponential, and the
winning factor is bounded. The sum of these costs tends to zero.

Replace the remaining linear combination of functions by
\[
       h_{k_J\alpha}(y)\sum_{j\in J}\sqrt{q_j}\,\mu_j .
\]
Indeed the squared $L^2(\Exp(1))$ error for
$q_jh_\alpha(q_j y)-\sqrt{q_j}h_{k_J\alpha}(y)$ is $O(q_j)$.
Before centering these are $\sqrt{q_j}$ times inverse
square roots clipped at $\alpha/q_j$ and $k_J\alpha$,
two comparable levels by the fine-length bounds.
Integrating the squared difference below the larger cutoff
gives the stated estimate. The covariance operator of
$\mu=B^\top F$ has norm $O(1/b)$ by \eqref{mesh:opbounds}.
Averaging the squared replacement error over $X$ thus costs
$O(1/b)$ per merged column. The replacement density per
column is bounded below by $1/2$ by
$\sum_j\sqrt{q_j}\le\sqrt{k_J}$ within that column and
the new cutoff. The integrated conditional squared Hellinger
cost over all columns vanishes by product subadditivity.
The coefficient at the new column is exactly
\begin{equation}\label{mesh:mergecoef}
          B_{iJ}=\sum_{j\in J}\sqrt{q_j}B_{ij}
                   =\frac{\sum_{j\in J}r_{ij}}{2a_i\sqrt{D_J}} .
\end{equation}
In particular its column sum is $O(\sqrt{k_J/b})$.
This proves the column approximation for fixed $T$.
We may now change back to the row form of \eqref{mesh:twoforms}.

\subsubsection*{Joining ordinary gaps}
Write $A_I=\sum_{i\in I}a_i$, $p_i=a_i/A_I$ and
$X_I=A_I\min_{i\in I}X_i/a_i$. Conditional on the coarse
reflected inputs, put $\theta_i=\sum_J B_{iJ}h_{k_J\alpha}(Y_J)$.
Then
\[
 \max_i|\theta_i|=O((\log b)^{-2}),\qquad
 \sum_i\E\theta_i^2=O(1),\qquad
 \|\mathrm{Cov}(\theta)\|_{\rm op}=O((\log b)/b).
\]
The conditional likelihood has the form \eqref{mesh:columnmerge}
with $p_i,\theta_i,f_T$ in place of $q_j,\mu_j,h_\alpha$.
Keep its linear term
\[
         1+\sum_{i\in I}\theta_i
                        \E[f_T(X_i)\mid X_I=x].
\]
To see that the higher terms are negligible put
$\zeta_I=\sum_{i\in I}p_i|\theta_i|$. The survival average
$|\E f_T(t+X)|$ is at most $C t$ by centering and the
uniform Lipschitz bound. Thus the absolute remainder is at
most $C_T \zeta_I^2 (1+x)^2\exp(C x\zeta_I)$, by expanding
the nonwinner product and then including the winner.
Its squared integral summed over groups is $o_T(1)$ since
$\max\zeta_I=o(1)$ and $\sum_I\E\zeta_I^2=O(1)$.

For $f(x)=1-x$ the conditional expectation is exactly
$p_i f(X_I)$. We may therefore replace the linear expression
by $1+ f_T(X_I)\sum_{i\in I}p_i\theta_i$, up to a total
squared error tending to zero as $T\to\infty$ after $n$.
Indeed the sum of the mean squared errors of the coefficient
functions is bounded by $4m_{\rm fine}\|f-f_T\|_2^2$
by conditional contraction, where $m_{\rm fine}=O(N)$ is
the fine ordinary count. Multiply by the covariance operator
bound for $\theta$, independent of the ordinary data. The
replacement densities again are at least $1/2$ for fixed $T$
and sufficiently large $n$, so these squared estimates suffice
for conditional products. The resulting coefficient
$\sum_{i\in I}p_i B_{iJ}$ equals \eqref{mesh:information} on the
merged gaps. Finally replace $h_{k_J\alpha}$ by $h_\alpha$ in the
row form. The squared centered difference is $O(1+\log k_J)$
in exponential mean by integration between the two clipping
levels. Multiplying by the column squared norms and summing
gives $O(N/b)=o(1)$, and conditional Hellinger comparison
applies as before. This proves the approximation by
\eqref{mesh:rowlaw} for general lengths. Refinements of the retained
lists can be made simply by splitting a long contiguous
run of sites into nearly equal pieces, keeping all lengths
between two fixed multiples of $b$. The calibrated minimum
identity shows why their intermediate locations are immaterial.

\subsubsection*{How to compute the test from the rankings}
We finish the proof by showing that the likelihood information
survives the last projection. Return to small indices for
the final gaps. Under the calibrated product comparison use
the orders of $X_i/a_i$ and $Y_j/d_j$. These differ from the
observed calibrated orders only on unfinished lists, of
vanishing probability, also under \eqref{mesh:rowlaw} by uniform
integrability for fixed $T$. The same argument shows that
likelihood tests based on the ranks provide lower bounds for
the times, while the full exponential experiment gives upper
bounds. By the calibration and minimum argument the product
of the two actual timing marginals is within $o(1)$ of the
independent calibrated clock law: split the lists at their
own boundaries using \eqref{mesh:join}, refine long gaps, apply
the one-gap bound and take minima. Here each list separately
is considered. If a gap straddles the seam, use one fragment
on each side. The calibration is in height, with the original
elapsed time an increasing function of height within each list.

Use the conditional means and score in \eqref{mesh:observable}.
We show that conditioning on the two orders preserves the leading
term of the log likelihood.

More precisely, replace $1-\widehat X_i$ temporarily by the
conditional mean of $f_T(X_i)$. For fixed $T$ the difference
from $F^\top BJ$ tends to zero in mean square under the null
whenever $I_n$ has a positive limit. Such a limit requires
both counts of order $N$ by \eqref{mesh:opbounds}. If the limit
is zero, the score and its conditional expectation tend to
zero directly. To verify the assertion for a positive limit,
the summed conditional mean squared errors of the first array
are $o_T(N)$. Indeed for entries with $a_i\le K b$ the
Lipschitz estimate and the spacing variances give a total
bound
\[
 C K^2\sum_{k=1}^{m_1}\sum_{r=m_1-k+1}^{m_1}r^{-2}
                      =O(K^2\log(m_1+1)).
\]
At most $N/K$ other entries each cost bounded unconditional
variance. Take $K$ arbitrarily large. The same argument
applies to $1-X_i$.

For the second array we require a summed error $o(N\log b)$.
It suffices to estimate by $h_\alpha(\widehat Y_j)$, since the
conditional mean minimizes squared error. The first
$\lceil(\log b)^2\rceil$ ranks together cost at most
$O(b/(\log b)^2)$ by clipping. From there to rank
$m_2/2$, the ratios of the remaining rate sums are bounded,
since they are between $\gamma b m_2/2$ and $n$.
Conditionally on the order the time at rank $k$ before
multiplying by $d_j$ is within relative error
$\epsilon=(\log b)^{-1/4}$ of its mean except with
probability at most $2\exp(-c_1\epsilon^2 k)$.
This follows by multiplying the exponential moment generating
functions using $-t-\log(1-t)\le C t^2$ for $|t|\le1/2$.
The factor $d_j$ does not change this relative error.
The squared change of the clipped weight off the exceptional
event is at most $C\epsilon^2 N/k$ since
$\widehat Y_j\ge \gamma b k/n$. On the exceptional event
use the maximum squared weight $O(b/(\log b)^4)$.
For ranks after $m_2/2$ even the first half of the waits
gives a fixed positive lower bound after multiplication by
$d_j$, except with exponentially small probability by the
same argument. Their total cost is $O(N)$. Together these
give the required estimate.

When replacing the first array, multiply its summed error
by $\|B\|_{\rm op}^2\operatorname{Var}(h_\alpha)$, by independence
of the two lists. For the second replacement multiply by
$\|B\|_{\rm op}^2\E f_T^2$, since conditional expectation
decreases the covariance matrix in quadratic form order.
Both products tend to zero. Finally the change to the
untruncated first array costs at most
$C\|f_T-f\|_2^2$ in squared mean by the Frobenius estimate
and contraction, uniformly as $T$ increases.

All estimates were for retained counts. Restoring the
$O(R)$ trimmed sites changes the joint ranks under the
independent model by $o(1)$, since the sum of relative
rate changes is $O(R/b)$ and the variation distance of
exponential laws is bounded by a constant times their
relative rate change. The same argument for ordinary
rounding gives $O(N/b)$ to the nominal rates, allowing
different common factors in the two lists. The information
in \eqref{mesh:information} changes by $o(1)$ on restoring the
trimmed counts. Only boundedly many cells meet those strips,
and a row or column contributes $O((\log b)/b)$. The test
itself may use the known retained counts.

Now take a subsequence with $I_n\to I$. For fixed $T$,
\eqref{mesh:twoforms} gives the normal log likelihood limit.
Under the null, \eqref{mesh:observable} tends to $N(0,I)$ by
the mean square comparisons as $T$ increases.
Under the proxy the corresponding truncated score has
limit $N(\sigma_T^2 I,\sigma_T^2 I)$ by likelihood weighting.
The replacement by \eqref{mesh:observable} still costs vanishing
probability in the successive limits. Indeed the limiting
likelihood ratios have uniformly bounded second moments
as $T$ varies, and for each fixed $T$ their means converge
to the mean of the limit. Truncate the likelihood at a
fixed large value first to transfer any null error bound,
then let the truncation increase. Thus the actual rank
statistic has limit $N(I,I)$ under the joint law. Testing
at $I_n/2$ attains the distance of the full comparison
experiment for $I>0$. For $I=0$ its upper bound already
suffices. This proves Theorem~\ref{mesh:meshprofile} by subsequences.

\subsection{A formula using only ranks}\label{proof:direct}
We prove Corollary~\ref{mesh:linear}.

\begin{proof}
The estimate of the second array just proved used this
very predictor. The first array has mean zero and covariance
operator at most one under the null. Thus its pairing with
the difference of predictors has mean square $o(1)$ there.
Transfer the error under the alternative by the same likelihood
truncation. The constant subtracted in $h_\alpha$ is
\[
       (1-e^{-\alpha})/\sqrt\alpha
              +2\int_{\sqrt\alpha}^{\infty}e^{-t^2}\dd t .
\]
For the second version set ${\ell_b}=\log b$. At rank $k$,
$\widehat Y_j\ge\gamma k/N$. Only $O(\alpha N)=O({\ell_b}^3)$
ranks can be below $\alpha$, and at these ranks the squared
difference of the raw predictors is at most $N/(\gamma k)$.
The two centers differ by $O(\sqrt\alpha)$ by integration.
Thus on every order the squared norm of the difference
is $O(N\log {\ell_b})$ for large $b$. Since the ordinary predictor
is independent and has covariance at most the identity under
the reference, \eqref{mesh:opbounds} bounds the extra mean
square cost by $O(N\log {\ell_b}/b)=o(1)$. The argument applies also
when the ordinary predictor is projected onto its tree, by
conditional contraction. Only the observable has changed.
The likelihood \eqref{mesh:rowlaw} still uses a truncated factor.

Each order needs one backward sum of rates and one forward
sum of reciprocals. Sweep the folded interval once against
each half, reversing the right ordinary indices, and add
overlaps belonging to the same pair. A gap spanning the seam
is the only ordinary gap that can occur on both sides.
Both sweeps together advance at most $O(m_1+m_2)$ endpoints.
\end{proof}

The direct calculation can also use all rounded counts without
trimming. Indeed the largest relative rate change is
$\epsilon=O(R/b)$, and each estimated standardized time changes
by a relative $O(\epsilon)$, by the positive sum formula.
The inverse square roots, even with clipping, obey the same
relative bound before centering. Under the independent
retained-count order law the ordinary vector of conditional
means has expected squared norm $O(N)$ by contraction.
The uncentered predicted reflected weights have expected
squared norm $O(N\log b)$ by the estimation bounds above when
$I_n$ stays positive. The change of the coefficient matrix
has operator norm $O(\epsilon/\sqrt b)$ by the row and column
argument, or directly by separating diagonal rescaling from
the $O(R)$ site changes. Cauchy--Schwarz bounds the change
of score by $O_{\Pr}(\epsilon N\sqrt{(\log b)/b})=o_{\Pr}(1)$.
The likelihood transfer gives the same conclusion under
the alternative.

\subsection{The law before further observation}\label{proof:joint}
We verify Proposition~\ref{mesh:before}.

\begin{proof}
For retained counts first split long runs into pieces of lengths
between fixed multiples of $b$. On this refined mesh the
bounded groups of Appendix~\ref{proof:fragments} give the product
comparison before ordering, in calibrated clocks. For clarity,
fix the box multiple $K$ first. Take $n\to\infty$ with the
truncations fixed, then the tail cutoff tending to infinity
with the ordinary truncation a fixed sufficiently large multiple
of it, and finally $K\to\infty$. The squared Hellinger charge
for discarded incidences is $O(1/K)$ in these limits.
The truncation multiple can depend on the fixed box size.
For each such size it ranges over all sufficiently large
ordinary truncations as the cutoff increases.

For each original gap take the minimum of its refined priorities.
The common calibration commutes with this operation.
The two products in \eqref{mesh:twoforms}, the reflected minimum
in \eqref{mesh:columnmerge} and then the ordinary minimum give
\eqref{mesh:rowlaw} for the retained coarse counts, with the
errors just estimated. On completed lists the calibrated times
give precisely $\mathsf{Ord}$, and incompletion has probability
$o(1)$ for each fixed truncation. Total variation contracts
under both maps.

For the passage to all rounded counts delete the incidences of
the bounded number of affected rows and columns on each side
of the comparison. The cost and the change of priority rates
are bounded just after \eqref{projection:hell}. That
argument uses only the matrix bounds and centering. Finally
the marginal assertion follows from
Theorem~\ref{mesh:meshprofile} and the rounding bound.
\end{proof}

\par\medskip\noindent\textbf{A note on process.}\enspace
Learned Response Labs is a research collaboration between the author
and AI systems. The author directed this work. OpenAI ChatGPT contributed
ideas about permanent cuts. OpenAI Codex developed the arguments,
drafted this article and wrote the computational checks. A separate
Codex session checked the article against its source material. These
reviews used the same model family. The results are proof candidates
pending external mathematical review.\par

\end{document}